\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={An inverse theorem for affine correlations of multiplicative functions},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathbb D}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb T}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cD}{\mathcal D}
\newcommand{\cM}{\mathcal M}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}

\newcommand{\cW}{\mathcal W}

\newcommand{\cS}{\mathcal S}
\newcommand{\bZ}{\widehat{\Z}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\conj}{\mathcal C}

\begin{document}
\begin{center}
{\LARGE\bfseries An inverse theorem for affine correlations\\[3pt]
of multiplicative functions\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Assuming Dirichlet GRH, we propose a proof of the corrected
Elliott conjecture at every fixed order. A large correlation of $k$ multiplicative
functions on fixed affine forms forces each function to approximate
a twisted Dirichlet character. We bound the first $k$ moments of the
twisting frequencies against the roots of the forms. This gives
the height $X^{k-1}$ proposed by Matom\"aki, Radziwi\l\l\ and Tao
for functions varying with $X$. For a large local Gowers norm
of order $s$ on average, the sharp height is $X^{k-1}(X/H)^s$.
Here $H$ can tend to infinity at any rate, and the intervals of
length at least $H$ may be chosen separately at each point.
We also allow a separate arbitrary weight on the entire part of each
integer supported on primes above $\exp((\log X)^\alpha)$, for any
fixed $0<\alpha\le1$. In the global results one threshold may
tend to infinity arbitrarily slowly. These parts have a product law against separate tests, jointly with
independent fair Liouville signs. For affine forms in several
variables the height is determined separately in each parallel class.
When the linear parts are pairwise independent, this last result
and the product law hold without GRH at all divergent thresholds.
The proof extends Vojdanovski's argument for ordinary Chowla correlations.
We subtract a model which keeps the small prime dilation identities
exact and gains a fixed power of $\log X$ in the twisted means of
the remainder.
\end{abstract}
\section{How large a twisting frequency is needed?}\label{sec:opening}

When can a product of multiplicative functions evaluated at nearby
integers have a large ordinary mean? Consider the example of
Matom\"aki, Radziwi\l\l\ and Tao \cite[Remark 1.9]{MRT},
\begin{equation}\label{eq:example}
 n^{it}(n+1)^{-2it}(n+2)^{it}
   =\left(1-\frac{1}{(n+1)^2}\right)^{it}.
\end{equation}
On $[X,2X]$ its mean tends to one if $t=o(X^2)$.
Even the choice $t=cX^2$ gives a large mean for small fixed $c>0$.
Looking for an individual twist of height at most $X$ can miss all
three functions. The coefficients $1,-2,1$ cancel both the constant
and the linear terms in the shift. We show that these cancellations,
up to the precision visible on the interval, are necessary for
arbitrary multiplicative functions. We also ask how much of each
integer can be revealed to an observer who chooses its weight.

We assume the generalized Riemann hypothesis for Dirichlet
$L$-functions (GRH) unless we specify that a result is unconditional.
The estimate we use is Lemma~\ref{lem:primes}, including its use in
the adaptation of Vojdanovski's method \cite{V}.

\subsection{The inverse theorem}

Write $\D=\{z\in\C:|z|\le 1\}$, $\T=\{z\in\C:|z|=1\}$. A multiplicative
function has value $1$ at $1$ and is multiplicative on coprime
arguments. Allowing an identically zero factor gives the trivial case.
Put
\[
 R_y(m)=\prod_{p>y}p^{v_p(m)},\qquad S_y(m)=m/R_y(m),\qquad
 \cD(f,g;y)^2=\sum_{p\le y}\frac{1-\Re(f(p)\overline{g(p)})}{p}.
\]
Thus $R_y$ retains the full part of $m$ supported on primes above $y$,
including all multiplicities. Letters $p,q$ used as prime indices
always denote positive rational primes. We specify separately when
$q$ denotes a modulus.

Fix $k\ge 1$, a positive integer $M$, $0<\alpha\le 1$ and integer forms
\[
 L_j(n)=a_jn+b_j,\qquad a_j>0,\qquad
 \beta_j=b_j/a_j\quad(1\le j\le k)
\]
with distinct $\beta_j$. We omit terms with nonpositive arguments.
Set $L=\log X$, $R=\log L$, and take
\begin{equation}\label{eq:range}
 I\subset [X,2X]\ \text{an interval},\quad
 \exp(L^\alpha)\le y_j\le X,\quad w:\Z\to\D\quad\text{$M$-periodic}.
\end{equation}
At site $j$ take an arbitrary multiplicative $f_j:\N\to\D$
and an arbitrary function $B_j:\N\to\D$. Write
\begin{equation}\label{eq:corr}
 F_j(m)= f_j(S_{y_j}(m))\,B_j(R_{y_j}(m)),\qquad
 C_X=\frac1X\sum_{n\in I\cap\Z} w(n)\prod_{j=1}^k F_j(L_j(n)).
\end{equation}
This includes $f_j(m)$ times any function of $R_{y_j}(m)$, by
absorbing $f_j(R_{y_j}(m))$ into $B_j$. All choices in
\eqref{eq:range}--\eqref{eq:corr} may vary with $X$.

\begin{thm}[Simultaneous inverse theorem]\label{thm:main}
For every $\delta>0$ there are $K,X_0$ depending only on
$\delta,\alpha,M$ and the forms with the following property.
If $X\ge X_0$ and $|C_X|\ge\delta$, there are primitive Dirichlet
characters $\chi_j$ of conductors at most $K$ and real numbers $t_j$
such that
\begin{equation}\label{eq:sim}
 \max_j\cD(f_j,\chi_j n^{it_j};y_j)^2\le K,\qquad
 \max_{0\le \ell< k}X^{-\ell}
       \left|\sum_j \beta_j^\ell t_j\right|\le K .
\end{equation}
In particular $\max_j |t_j|\ll K X^{k-1}$, with an implied constant
depending only on the forms.
\end{thm}

The last assertion follows by inverting the Vandermonde matrix. The
height $X^{k-1}$ is best possible even for unweighted means of
completely multiplicative phases (Section~\ref{sec:sharp}).
Condition~\eqref{eq:sim} alone cannot guarantee a large correlation.
For instance a mean may vanish on averaging over one small prime.
Theorem~\ref{thm:formula} gives a formula that retains this information.
Section~\ref{sec:gowers} shows that the same bounds hold when a
global Gowers norm is large. It also gives a local version. For
intervals of length at least $H\to\infty$ the right side of the
moment bound in \eqref{eq:sim} acquires a factor $(X/H)^s$ at
Gowers order $s$, and we describe the norms even when they do
not vanish. Section~\ref{sec:slow} allows a single
exception to the lower bound on $y_j$, requiring only $y_j\to\infty$.
In several variables this exception is available once per parallel
class of linear parts (Section~\ref{sec:directions}).

\begin{cor}[Varying functions]\label{cor:vary}
Fix the forms and let $k\ge 2$. For every $\eta>0$ there is $A_0$
such that, for every fixed $A\ge A_0$ and all sufficiently large $X$,
\[
 \left|\sum_{1\le n\le X}\prod_j f_j(L_j(n))\right|\le\eta X
\]
whenever, at some site $j$,
\[
 \inf_{\substack{\chi\bmod q,\ q\le A\\ |t|\le AX^{k-1}}}
 \cD(f_j,\chi n^{it};AX^{k-1})^2\ \ge A .
\]
\end{cor}

This is the estimate proposed in \cite[Remark 1.9]{MRT}.
Indeed, discard $n\le\eta X/2$ and select a dyadic interval of scale
$Y\asymp_\eta X$ with a large normalized mean if the conclusion fails.
Use Theorem~\ref{thm:main} at $Y$ with $y_j=Y$.
By Mertens' theorem the cost of increasing the prime cutoff to
$AX^{k-1}$ is at most $2\log(k-1)+o_{A,\eta}(1)$. Choose $A_0$
larger than the resulting bounds for the distances squared, the
conductors and the heights divided by $X^{k-1}$.

There is also a version with the distance measured at $X$ and
with no restriction on the dependence of $A$ on $X$. If the
absolute mean exceeds $\eta$, the same argument gives at \emph{each}
site a character of conductor at most $C_\eta$ and a height
$|t|\le C_\eta X^{k-1}$ with
$\cD(f_j,\chi n^{it};X)\le C_\eta$, for all $X$ sufficiently large
in terms of $\eta$ and the forms. This holds also for $k=1$.
This yields the estimate in \cite[Conjecture 1]{Tao15} for distinct
shifts and functions bounded by one, and
\cite[Conjecture 2.12]{KMT}, where the distance itself
is compared with $A$. In particular the implications already proved
in \cite[Propositions 2.9 and 2.13]{KMT} apply, including their
conclusions about scales of full upper logarithmic density.

\begin{cor}[Corrected Elliott conjecture]\label{cor:fixed}
Suppose that one $f_j$ is fixed and for each fixed Dirichlet
character $\chi$ satisfies
\begin{equation}\label{eq:strong}
 \inf_{|t|\le T}\cD(f_j,\chi n^{it};T)\longrightarrow\infty .
\end{equation}
Then $X^{-1}\sum_{n\le X} w(n)\prod_i f_i(L_i(n))=o(1)$,
where the other multiplicative functions and $w$ may vary with $X$.
For fixed functions the same conclusion holds on every interval
$(U,V]$, $1\le U<V$, with weights $1/n$ normalized by their sum,
as that sum tends to infinity.
\end{cor}

Indeed a large mean would give a fixed character on a subsequence
and bounded distance at $T=X^{k+1}$, again by Mertens' theorem.
For the last assertion write $A(m)$ for the ordinary mean up to $m$,
and $A(0)=0$. With $a=\lfloor U\rfloor$, $b=\lfloor V\rfloor$, the
unscaled harmonic sum is
$A(b)-A(a)+\sum_{a<n\le b} A(n-1)/n$.
This proves both parts of \cite[Conjecture 1.3]{TT} under our
hypothesis. Condition~\eqref{eq:strong} cannot be replaced by divergence
for each fixed height separately \cite[Appendix B]{MRT}.
For $y_j$ substantially below a power of $X$, the cutoff in
\eqref{eq:sim} matters. The preceding extension by Mertens' theorem
can then cost an unbounded amount.

\subsection{Revealing the large factors}

The inverse theorem concerns cancellation. Its proof also describes
the part of a correlation that survives. In particular it separates
the following observations. Let $\lambda(n)=(-1)^{\Omega(n)}$ with
prime factors counted with multiplicity. For a test
$A:\N\times\{-1,1\}\to\D$ write
\[
 \cA_{X,y}(A)=\frac{1}{2X}\sum_{m\le X}\sum_{\sigma=\pm1} A(R_y(m),\sigma),
 \qquad [w]=\frac1M\sum_{n=1}^M w(n).
\]
\begin{thm}[Separate observations]\label{thm:rough}
Under \eqref{eq:range}, uniformly in all tests $A_j$,
\begin{align}
 &\frac1X\sum_{n\in I\cap\Z} w(n)
       \prod_j A_j\big(R_{y_j}(L_j(n)),\lambda(L_j(n))\big)\notag\\
 &\hspace{35mm}=\frac{|I|}{X}[w]\prod_j\cA_{X,y_j}(A_j)+o(1).
 \label{eq:rough}
\end{align}
Here $|I|$ is real length. One of the $y_j$ may even tend to infinity
arbitrarily slowly, subject to $y_j\le X$. This exception cannot in
general be made for two sites.
\end{thm}

For example, choose $n$ subject to a prime factor exceeding $\sqrt X$
at each of $n+1,3n+1,3n+2$. In a dyadic interval the condition has
asymptotic density $(\log 2)^3$. After selection the sixteen possible
Liouville words at $n,n+1,3n+1,3n+2$ have equal limiting frequencies.
The individual prime factors can also be marked in arbitrary subsets
that vary with $X$. Formula~\eqref{eq:rough} always gives an absolute
error. There is no relative error assertion on sets of vanishing
density.

Even for consecutive integers, two large cofactor labels read together
can identify $n$. In Section~\ref{sec:observation} we give an example
where the joint law has total variation distance tending to one from
the product law while \eqref{eq:rough} holds. We also obtain independence
of the limiting Poisson--Dirichlet sequences at all sites, and local
cancellation against families of words of subexponential covering size.

\subsection{Inputs and strategy}\label{sec:strategy}

The corrected Elliott conjecture has several established special cases.
For work at almost all scales, including higher-order results with
extra hypotheses, see \cite[Theorems 1.2, 1.6 and 1.7]{KMT}.
For ordinary autocorrelations of a non-pretentious $f$
with $f(p)=1$ outside a set of relative density zero among
the primes, see \cite[Theorem 1.2]{Renard}.
The binary ordinary theorem for fixed functions is in
\cite[Theorem 1.2 and Corollary 1.3]{OAI7}. Quantitative binary
estimates with parameters varying at each scale are given in
\cite[Theorem 1.1]{Anon} and \cite[Theorem 1.1]{ZL}. Their distance
tests allow a growing modulus and height $X^2$. For $n,n+h$,
$h$ fixed, \cite[Theorem 1]{WP} already gives bounded conductor
and height $O(X)$ at fixed correlation threshold, even with a
polynomial twist. Indeed, take their $R$ large and fixed, so that
$Q_R$ is bounded and $T_R=X\exp(R^{1/50})$. We obtain simultaneous
relations at all fixed orders and allow cofactor weights. We do not
obtain rates or uniformity in the forms. The factorization of means
of pretentious functions has a substantial history, in particular
\cite[Theorems 1.3 and 1.5]{Klu}. We need a formula that also
allows varying functions, growing heights, and arbitrary cofactor
tests.

For the largest primes at $n,n+1$, the ordinary joint Dickman law
and the two ordering probabilities are in
\cite[Theorem 1.1 and Corollary 1.2]{OAI12}. The method there
already separates two vectors of prime counts in fixed bins.
For quantitative results on two cofactor signs with separate large
prime labels in specific windows, see \cite[Theorem 1.1]{Pouly}.
Theorem~\ref{thm:rough} addresses the entire cofactor at each of
any fixed number of sites.

Our main input is Vojdanovski's proof of ordinary Chowla correlations
\cite{V}. We use both its passage to larger intervals and its recovery
of a common predictor on many prime progressions. A direct application
of the Chowla theorem does not give the requisite statement for
complex-valued arrays. We isolate the precise extension in
Proposition~\ref{prop:analytic}. Sections~\ref{sec:blocks}
and~\ref{sec:laws} give its proof, with references to the steps of
\cite{V} used unchanged.

Here is how that input enters the arithmetic argument.
\begin{enumerate}
\item A function with exact phase dilations at small primes and
a uniform logarithmic saving in twisted means has vanishing mixed
moments at distinct translates. An entropy estimate in
Section~\ref{sec:sampling} lets us put such a function at just
\emph{one} site, with arbitrary functions obeying dilation identities
at the other sites.
\item A function may fail the logarithmic saving while its distance
from all twists tends to infinity. In Section~\ref{sec:subtraction}
we subtract a scalar multiple of a phase model. The remainder
retains exact dilations, and now has the required saving. The scalar
is an ordinary one-variable mean. It incorporates \emph{all} the
large primes at its site.
\item Section~\ref{sec:formula} separates off the continuous integral
and the finite-prime average of the models. The former detects
precisely the cancellations illustrated by \eqref{eq:example}.
The latter detects the conductors. In Section~\ref{sec:necessity}
we use both factors and the one-variable means to prove
Theorem~\ref{thm:main}.
\end{enumerate}
Unless indicated otherwise limits are taken through real $X\to\infty$.
Uniform little-oh assertions can equivalently be tested on every
sequence of choices. We shall sometimes pass to a subsequence and
prove the asserted bound on a further subsequence.

All dyadic results and the formulas below hold on $[cX,CX]$ for
fixed $0<c<C$, retaining $X$ in all cutoffs, scalars and normalizations
by a length. Here and below a Gowers norm is normalized by the number
of cubes in its own interval. In the sampling argument one enlarges
the fixed range of possible dilates and in the analytic estimates one
uses locations comparable with $X$. The sums over short periodic
classes, the Taylor estimates and the arguments with cubes use only
that the rescaled interval is fixed, compact and bounded away from
zero. We will use the common normalization when comparing different
intervals. A prefix can also be treated by first discarding $n<cX$
and finally letting $c$ tend to zero.

\section{Sampling the other sites}\label{sec:sampling}

The analytic part of the proof concerns a single array. We state
it now to make clear what is needed from the argument in \cite{V}.

\begin{prop}[One array]\label{prop:analytic}
Let $r_X:\N\to\D$ be any function and let $\omega_X:\N\to\T$
be completely multiplicative. Suppose that for some $c,\gamma>0$
\begin{equation}\label{eq:dilation}
 r_X(pn)=\omega_X(p)r_X(n)\qquad
 (p\le \exp(L^\gamma),\ n\ge1)
\end{equation}
and that for every fixed $A\ge1$,
\begin{equation}\label{eq:twist}
 \left|\frac1x\sum_{n\le x}r_X(n)\psi(n)n^{is}\right|
 \ll_A L^{-c}
 \quad\left(
 \begin{array}{c}
 |\log(x/X)|\le A R^2,\quad |s|\le X^A,\\
 \psi\bmod b,\quad b\le L^A
 \end{array}\right).
\end{equation}
Characters need not be primitive.
For each fixed $0\le u<v<\infty$, fixed modulus $b$ and class $a$,
distinct integers $h_1,\ldots,h_m$, $m\ge1$, and $e_i\in\{0,1\}$, one has
\begin{equation}\label{eq:moment}
 \frac1X\sum_{\substack{uX<n\le vX\\ n\equiv a\bmod b}}
   \prod_{i=1}^m \conj^{e_i}r_X(n+h_i)=o(1).
\end{equation}
Here $\conj$ denotes complex conjugation. The assertion holds along
arbitrary sequences $X\to\infty$.
\end{prop}

We prove the proposition in Sections~\ref{sec:blocks}
and~\ref{sec:laws}. In passing from one array to several, we only
need the conclusion \eqref{eq:moment} and exact dilations by fixed
integers. This is useful even when there is no control of the
twisted means at the other sites.

\begin{prop}[One distinguished site]\label{prop:sampling}
Suppose that $r_X$ satisfies \eqref{eq:moment} and that for every
fixed $d\ge1$, $r_X(dn)=\omega_X(d)r_X(n)$ for all $n$ and all
sufficiently large $X$, with $|\omega_X(d)|=1$. At each other site
let $F_{j,X}:\N\to\D$ have the same dilation property with its own
phases. For fixed forms $L_0,L_1,\ldots,L_s$ as above,
\begin{equation}\label{eq:sampling}
 \frac1X\sum_{n\in I\cap\Z} w(n)r_X(L_0(n))
              \prod_{j=1}^s F_{j,X}(L_j(n))=o(1).
\end{equation}
It suffices that $a_0b_j-a_jb_0\ne0$ for each $j\ge1$.
\end{prop}

The argument uses the concentration and sampling method of
\cite[Theorem 7 and Lemma 8]{V}. Because we start with all
distinct-shift moments at site zero, a single, unbiased estimate
from sampled letters suffices. We give the details to keep track of
the cost for complex-valued letters.

\subsection{Divisors in one dyadic interval}

Let $u\to\infty$, $m=\lfloor e^u\rfloor$, and let $\cS$ be the primes
in $[\exp(e^u),\exp(e^{2u})]$. Write $A=\sum_{\cS}1/p=u+o(1)$.
Products of $m$ distinct primes of $\cS$ have total reciprocal mass
$(1+o(1))A^m/m!$. Indeed, in $m$ independent draws with probabilities
$1/(pA)$ the chance of a repetition is at most
$m^2/(A\exp(e^u))$. The log of any product is at most $e^{3u}$.
Choosing a dyadic interval of largest mass gives a family
$\cD_0\subset[Q,2Q)$ of these products with
\begin{equation}\label{eq:mass}
 \mu=\sum_{d\in\cD_0}1/d\ge e^{-O(u)}A^m/m!.
\end{equation}
Here $Q$ is a power of two. Put $D_0=\prod_{\cS}p$ and
$W(z)=\sum_{d\in\cD_0}\ind_{d\mid z}$ on $\Z/D_0\Z$.
Choose $0<\xi<1$ and put
\[
 U=\exp((1-\xi)u^2),\qquad V=\exp((1+\xi)u^2).
\]
Draw $d$ with probabilities $1/(d\mu)$ and $z'$ uniformly modulo
$D_0$, independently. Then
\begin{equation}\label{eq:count}
 \Pp\big(U\le W(dz')\le V\big)=1-o(1).
\end{equation}
The same holds for $d(az'+b)$ for each fixed $a\ne0$, $b$,
by invertibility of $a$.

To prove this, the law of $z=dz'$ has density $W(z)/\mu$ relative
to the uniform law. Given $d$, the number $N$ of primes of $\cS$
dividing $z$ is $m+u+O(u^{3/4})$ with probability $1-o(1)$, by the
Chinese remainder theorem and Chebyshev's inequality. Indeed the
sum of reciprocals removed by $d$ is negligible. On this event
$W(z)\le\binom Nm=\exp((1+o(1))u^2)$.
For $j=\lfloor u-u^{3/4}\rfloor$, the \emph{uniform} probability
of $N\ge m+j$ is at most $A^{m+j}/(m+j)!$ by a factorial moment.
Hence the probability of $N\ge m+j$ and $W<U$ under the density
$W/\mu$ is bounded by
\[
 \frac{U}{\mu}\frac{A^{m+j}}{(m+j)!}
 \le \exp(-\xi u^2+o(u^2))
\]
by \eqref{eq:mass}. This proves \eqref{eq:count}.

\subsection{An estimate using sampled letters}

\begin{proof}[Proof of Proposition~\ref{prop:sampling}]
The case $s=0$ follows by a change of variables in
\eqref{eq:moment}. We take $s\ge1$. By approximating the ends of
$I$ on a fixed grid, assume $I/X$ is fixed. Keep $u$, hence also
$\cD_0$, fixed as $X\to\infty$. Suppress the subscript $X$ on functions
and denote the left side of \eqref{eq:sampling} by $C$.

Take $H=Q^2$ and an integer $T>4(a_0+|b_0|+1)$.
Choose $x$ uniformly from the integers in $[1,TQX]$ and $i$ uniformly
in $[0,H)$, independently. Write $v=x+i$. For $d\in\cD_0$ with
$d\mid v$ use the entry only when $n=(v/d-b_0)/a_0$ is an integer
in $I$. Set
\[
 c_j=a_0 b_j-a_j b_0,\qquad
 \ell_j=a_jv+c_jd=a_0dL_j(n),\qquad 1\le j\le s.
\]
At position $(j,\ell)$ put $F_j(\ell/a_0)$ rounded to a fixed
$\eta$-net of the disk, using zero for invalid arguments. Let $K$
be the alphabet size. Crucially this letter is independent of the
representation of $\ell$ by $i,d$. At $\ell=\ell_j$, multiplying
by the inverse dilation phase for $d$ recovers $F_j(L_j(n))$ within
$\eta$. Also $r(v)=\omega(d)r(L_0(n))$.

Require in addition that $W(v)\le V$ and $W(\ell_j)\ge U$ for every
$j$. The discarded weight under
$\mu^{-1}\sum_{d\in\cD_0}\ind_{d\mid v}$, averaged in $x,i$, has
limit superior $o_{u\to\infty}(1)$ by \eqref{eq:count}.
In fact, given $d\mid v$, the residue of $v/d$ modulo $D_0$ becomes
uniform, and $\ell_j=d(a_j(v/d)+c_j)$. One can make this estimate
before imposing the conditions on $n$.

Let $A_{i,d}$ be the product of the decoded letters times
$w(n)\overline{\omega(d)}$, or zero if the entry was excluded.
With $S_i=r(x+i)$, changing variables $v=dL_0(n)$ gives
\begin{equation}\label{eq:extraction}
 \E_{x,i}\left[S_i\,\mu^{-1}\sum_d A_{i,d}\right]
  =\frac{|\cD_0|}{TQ\mu}\,C+O_s(\eta)+o_u(1)+o_{X;u,\eta}(1).
\end{equation}
In this formula $o_u(1)$ tends to zero as $u\to\infty$, and
$o_{X;u,\eta}(1)$ tends to zero first at fixed $u,\eta$. Translating
$x$ by $i$ costs at most a bounded number of terms for fixed $u$.
The coefficient of $C$ is between $1/T$ and $2/T$.

For each possible position $(j,a_jx+e)$, $e=a_ji+c_jd$, flip an
independent coin of success probability $\theta$, independently of
$x$. There are $O(H)$ positions, with constants depending on the
forms. Keep the letter if the coin succeeds and $W(a_jx+e)\ge U$.
As free data $Z$ take all coins, the residue of $x$ modulo a common
multiple of $D_0$ and all $Ma_0d$, and the cell of $x/X$ determined
by the finitely many interval endpoints in the tests on $n$. Moving
these cuts by $O_u(1)$ integers affects a set of probability $o_X(1)$,
which we may partition separately. Thus $Z$ specifies both the
positions to read and the entries to use. The message $Y$ consists of
the letters at the retained positions in a prescribed order.
Since $\E_x W(a_jx+e)=\mu+o_X(1)$, its conditional entropy in nats
satisfies
\begin{equation}\label{eq:message}
 \mathsf H(Y\mid Z)\ll H\theta\mu U^{-1}\log K+o_X(1).
\end{equation}

Write $m_i=\E(S_i\mid Y,Z)$. Introduce independent random signs
conditional on $x$, of respective means $\Re S_i$, using fresh
randomness independent of the sampling coins. In every cell of the
free data of positive limiting probability, each nonempty product of
distinct signs has expectation $o_X(1)$ by \eqref{eq:moment}. Indeed
expand each real part into the two conjugation choices. Thus the
conditional word law tends to the uniform law on $\{-1,1\}^H$.
Given $Y,Z$, the sign means are $\Re m_i$. Entropy subadditivity
and the entropy deficit at least $b^2/2$ of a sign with mean $b$
give
\[
 \tfrac12\sum_{i=0}^{H-1}\E(\Re m_i)^2
 \le H\log 2-\mathsf H(\text{sign word}\mid Z)+\mathsf H(Y\mid Z)
 =\mathsf H(Y\mid Z)+o_X(1).
\]
The same argument for the imaginary parts bounds
$\sum_i\E|m_i|^2$ by $4\mathsf H(Y\mid Z)+o_X(1)$.

Finally, let $I_{i,d}$ require success of all $s$ relevant coins and
set
\[
 T_i=\mu^{-1}\theta^{-s}\sum_d A_{i,d}\ind_{I_{i,d}} .
\]
This is a function of $Y,Z$ and its conditional mean given $x$ is
$\mu^{-1}\sum_d A_{i,d}$. For given $i$, two different $d$ use
disjoint lists of coins, since $c_j\ne0$ for every $j$.
The diagonal and the remaining terms in the second moment give
\[
 \E_{x,i,\mathrm{coins}}|T_i|^2
 \le \mu^{-2}\E_{x,i} W(v)(\theta^{-s}+V)
 =(\theta^{-s}+V)/\mu+o_X(1).
\]
The left side of \eqref{eq:extraction} is $\E_{i,Y,Z} m_i T_i$.
By Cauchy--Schwarz and \eqref{eq:message} the limit superior of
its squared modulus is
$\ll\theta(\theta^{-s}+V)U^{-1}\log K$. Take
$\theta=U^{-1/(2s)}$, $0<\xi<1/(8s+1)$, so that
$V/U<U^{1/(4s)}$. The bound tends to zero as $u\to\infty$.
Letting $\eta\downarrow0$ proves the result.
\end{proof}

\section{Subtracting a model at one site}\label{sec:subtraction}

For now consider the single-site function
\begin{equation}\label{eq:phase}
 F(n)=\omega(S_y(n))B(R_y(n)),\qquad \exp(L^\alpha)\le y\le X,
\end{equation}
where $\omega$ is a completely multiplicative phase and $|B|\le1$.
It is important that $F$ itself may be far from multiplicative.
Write $\cM_x(a)=x^{-1}\sum_{n\le x}a(n)$ and set
\begin{equation}\label{eq:parameters}
 \eps=(\alpha/1000)^2,\qquad z=\exp(L^{\alpha/3}).
\end{equation}

\subsection{Separation of twists}

\begin{lem}[Prime sums]\label{lem:primes}
Under GRH, for each fixed $A\ge1$, $2\le D\le X^2$,
$J\subset [D,2D]$ an interval, $b\le X^A$, $\psi\bmod b$,
and $|t|\le X^A$,
\begin{equation}\label{eq:prime}
 \sum_{p\in J}\psi(p)p^{it}
   =\ind_{\psi\ {\rm principal}}\int_J \frac{v^{it}}{\log v}\,dv
       +O_A(D^{1/2} L^4).
\end{equation}
\end{lem}

This is the prime estimate proved in \cite[Section A.20, p.~70]{V}.
For clarity, the height need only be polynomial in $X$, even when
$D$ is a power of $L$. In the proof there, take the auxiliary height
parameter $Y=X$ and enlarge the fixed exponent in $Y$. The smoothing
width in the original variable is $D^{1/2}$ at each endpoint. The
shift of the Mellin integral for the inducing character to real part
$1/2+1/\log(bXD)$ uses GRH. At that line the logarithmic derivative
costs $O_A(\log^2(bXD(2+|\Im s|)))$ by the local zero count. The
pole supplies the integral, and removal of smoothing, prime powers
and primes dividing $b$ fits within \eqref{eq:prime}. We use the
same estimate in the proof of Proposition~\ref{prop:analytic}.
The range $b\le X^A$ here includes the characters in the
expansion estimate V, (A.47). In contrast, the characters testing
the array itself in \eqref{eq:twist} only need moduli $\le L^A$.

Call $(\chi,t)$ a candidate for $\omega$ if $\chi$ is primitive and
$\cD(\omega,\chi n^{it};y)^2\le\eps R$. A box of exponent $A$
means conductors $\le L^A$, $|t|\le X^A$. In any fixed box,
two candidates have the same primitive character and heights less
than $1$ apart, for all sufficiently large $X$. This remains true
with threshold $4\eps R$. In fact, on $L^C<p\le y$, with $C$ large
in terms of $A$, both twists have modulus one. If they fail either
conclusion, their squared distance on these primes is at least
$(\alpha-o(1))R$. To see this, apply \eqref{eq:prime} to their
quotient and sum by parts with weight $1/p$ on dyadic intervals.
The errors total $O_A(L^{4-C/2})$. The principal integral, when
the difference of the heights has modulus at least $1$, is $O(1)$
by integration by parts. Now use Mertens' theorem. On these primes
the distance between phases is a weighted Euclidean distance
divided by $\sqrt2$, giving a contradiction by the triangle
inequality. In this argument one may replace the lower bound one
on the height difference by any fixed positive lower bound, at
the cost of a constant in the integral estimate.

Given any sequence of $X$ and choices in \eqref{eq:phase}, pass to
a subsequence on which one of the following holds.
\begin{enumerate}
\item In every fixed box there are eventually no candidates.
In this case put $m=0$, $F^\#=1$, $r=F$.
\item A candidate $(\chi_0,t_0)$ exists throughout in a fixed box.
Choose any such candidate. Extend $\chi_0$ to a completely
multiplicative phase $\chi_0^*$ by assigning value one at primes
dividing its conductor. Set
\[
 H(n)=\chi_0^*(n)n^{it_0},\quad
 G=F/H=g(S_y)C(R_y),\qquad g=\omega/H,\qquad C=B/H .
\]
For a set $E$ of primes let $g_E$ agree with $g$ on $E$ and equal
one at other primes, with complete multiplicativity. Define
\begin{align}
 G_1&=g_{[2,z]},& G_2&=G/G_1,& m&=\cM_X(G_2),\notag\\
 F^\#&=HG_1,& r&=(F-mF^\#)/2 . &&\label{eq:model}
\end{align}
\end{enumerate}
In both cases $|r|\le1$ and $r(pn)=\omega(p)r(n)$ for $p\le z$.
In particular we have retained \emph{exact} dilation identities on
a smaller prime range. The scalar in \eqref{eq:model} has modulus
at most one even when the small-prime phase has very small mean.

\begin{lem}[Subtraction]\label{lem:subtract}
In either case $r$ satisfies \eqref{eq:twist} with
$c=\eps/100$. In the second case the estimate is uniform for
candidates in the given fixed box.
\end{lem}

\subsection{Localizing a large twisted mean}

We collect elementary estimates used several times. Say that $d$
is rough if $R_y(d)=d$, including $1$, and let $\Psi(v,y)$ count
integers $n\le v$ with $S_y(n)=n$. We have
\begin{equation}\label{eq:counting}
 \sum_{\substack{v/e<d\le v,\ d>1\\ d\ {\rm rough}}}\frac1d
   \ll\frac1{\log y},\qquad
 \frac{\Psi(v,y)}v\ll(\log y)\exp(-\log v/\log y).
\end{equation}
For $v\ge y$, expand $\log d=\sum_{p^j\mid d}\log p$, giving
\[
 \sum_{\substack{d\le v\\d\ {\rm rough}}}\log d
 =\sum_{\substack{a\le v\\a\ {\rm rough}}}
       \sum_{\substack{p^j\le v/a\\p>y}}\log p
 \ll v\sum_{\substack{a\le v\\a\ {\rm rough}}}1/a
 \ll v\frac{\log v}{\log y}
\]
by Chebyshev and Mertens. This proves the first bound and also
$\#\{d\le v:d\ {\rm rough}\}\ll1+v/\log y$ by summing the bins.
The second bound follows by Rankin's trick at $1-1/\log y$.
The Euler product there is $\ll\log y$, using
$\sum_{p\le y}(\log p)/p\ll\log y$.

We use Hal\'asz's theorem in the form \cite[Corollary 1]{GS}. For
a multiplicative $a$ of modulus at most one, $v\ge3$, $T\ge1$,
\begin{equation}\label{eq:halasz}
 |\cM_v(a)|\ll (1+D)e^{-D}+T^{-1}+\frac{\log\log v}{\log v},
 \qquad D=\min_{|\tau|\le2T}\cD(a,n^{i\tau};v)^2 .
\end{equation}
Take $x,\psi,s,b$ in the range of \eqref{eq:twist}. Grouping
$n=du$ by $d=R_y(n)$ yields
\begin{equation}\label{eq:group}
 |\cM_x(F\psi n^{is})|
 \le\sum_{\substack{d\le x\\d\ {\rm rough}}}\frac1d
 \left|\cM_{x/d}\left(\ind_{S_y(n)=n}\omega(n)\psi(n)n^{is}\right)\right|.
\end{equation}
Terms with $\log(x/d)>10R\log y$ cost $O(L^{-8})$ by
\eqref{eq:counting} and $\sum_{d\le x}1/d\ll L$.
Terms with $\log(x/d)<L^{-\eps/10}\log y$ cost
$O(L^{-\eps/10})$ by \eqref{eq:counting}, since $d=1$ cannot occur
in this range. The remaining reciprocal mass is $O(R)$, including
$d=1$.

Apply \eqref{eq:halasz} to the inner mean with $T=L^{\eps/20}$.
If $D\ge \eps R/4$ in each instance, the bound in
\eqref{eq:group} is $O(L^{-\eps/40})$.
Otherwise let $\chi$ induce $\overline\psi$. The distance squared
between $\omega$ and $\chi n^{i(-s+\tau)}$ on primes up to
$\min(y,x/d)$ is at most $\eps R/4+o(R)$ for some $|\tau|\le 2T$.
Here and below $\sum_{p\mid b}1/p=o(R)$ uniformly for $b\le L^A$,
by splitting at $R^2$ and using $\log b\ll_A R$. Extending to $y$
costs at most $(\eps/5)R+O(1)$ by Mertens. This gives a candidate
in a fixed box. The first case of Lemma~\ref{lem:subtract} follows.

In the second case, separation shows that the only possible exception
to the saving is
\begin{equation}\label{eq:exception}
 \overline\psi\ \text{induced by }\chi_0,\qquad
 |s+t_0|\le L^{\eps/10}.
\end{equation}
The same holds for the mean with $F^\#$ in place of $F$. Indeed
apply \eqref{eq:halasz} directly at length $x$. A small distance
then yields a second twist close to $F^\#$, whereas $F^\#$ agrees
with $\omega$ up to $z$ and with $H$ at larger primes. On
$L^C<p\le y$ the distance squared of $F^\#$ from $H$ is at most
$\eps R$. The missing range $x<p\le y$ costs $O(1)$.
The separation argument on this band again gives \eqref{eq:exception}.

\subsection{Slow variation with an arbitrary cofactor weight}

No cancellation in $C$ is available. Instead, put $G_0(n)=C(R_y(n))$.
For $3L^{2\alpha/3}\le\log u,\log u'\le2L$ and
$h=|\log(u/u')|\le L^{2\alpha/3}$ we claim
\begin{equation}\label{eq:slow}
 |\cM_u(G_0)-\cM_{u'}(G_0)|
       \ll R(1+h)/\log y+L^{-8}.
\end{equation}
For $v\ge0$, inclusion-exclusion and the rough count give
\begin{equation}\label{eq:ie}
 e^{-v}\Psi(e^v,y)=
 \sum_{\substack{d\le e^v\\d\ {\rm rough}}}\frac{\mu(d)}d
      +O(e^{-v}+1/\log y),
\end{equation}
where $\mu$ now denotes the M\"obius function.
Thus the left side varies between $v,v'\ge0$ by at most
$O(e^{-\min(v,v')}+(1+|v-v'|)/\log y)$.
Write $\cM_u(G_0)$ as a sum over rough $d\le u$ of $C(d)/d$ times
the left side of \eqref{eq:ie} at $v=\log(u/d)$.
Indices entering or leaving the sum have mass $O((1+h)/\log y)$,
as $1$ stays in the sum. When both logarithms exceed $10R\log y$,
\eqref{eq:counting} suffices. The other common indices have
reciprocal mass $O(R)$. The contribution from $e^{-\min(v,v')}$
is at most the rough count up to $\min(u,u')$ divided by this
endpoint, which is $O(1/\log y)$. This proves \eqref{eq:slow}.

\subsection{Cancellation near the candidate}

For $E\subset[2,y]$ let $h_E=g_E*\mu$ with Dirichlet convolution.
It is supported on integers with primes in $E$, and for $p\in E$
and $j\ge1$ one has $|h_E(p^j)|=|g(p)-1|$. Put
$\eta=2\sqrt\eps$. We have
\begin{equation}\label{eq:convolution}
 \sum_d\frac{|h_E(d)|}{d}\ll L^\eta,\qquad
 \sum_{d\le v}|h_E(d)|\ll v L^{-1+\eta}
              \quad (X^{1/3}\le v\le X^2).
\end{equation}
For the first bound, Cauchy--Schwarz gives
$\sum_{p\le y}|1-g(p)|/p\le(\sqrt{2\eps}+o(1))R$,
allowing for the primes of the conductor. Take the Euler product.
For the second, insert $\log d$ and write $d=p^jm$, $p\nmid m$,
summing over the exact prime powers of $d$. For each $m$ the sum of
$2j\log p$ over $p^j\le v/m$ is $O(v/m)$ by Chebyshev.
Use the first bound, handling $d<\sqrt v$ separately by that same
bound.

We have $G_2=h_{(z,y]}*G_0$ since $G_0(n/p)=G_0(n)$ for $p\mid n$,
$p\le y$. Compare $\cM_u(G_2)$ with $m=\cM_X(G_2)$ when
$|\log(u/X)|\le 2L^{\alpha/2}$. The terms of the convolution with
\[
 \min(u,X)\exp(-4L^{2\alpha/3})<d\le\max(u,X)
\]
cost $O(L^{-1+2\alpha/3+\eta})$ by the second estimate of
\eqref{eq:convolution} on logarithmic bins. The remainder costs
$O(L^\eta(RL^{-\alpha/2}+L^{-8}))$ by \eqref{eq:slow}
and the first estimate in \eqref{eq:convolution}. Consequently
\[
 \cM_u(G_2)=m+O(L^{-\alpha/4}).
\]
The identity $G-mG_1=h_{[2,z]}*(G_2-m)$ now gives
\begin{equation}\label{eq:residmean}
 |\cM_u(G-mG_1)|\ll L^{-\alpha/5}
             \qquad (|\log(u/X)|\le L^{\alpha/2}).
\end{equation}
Indeed, for $d\le\exp(L^{\alpha/2}/3)$ use the last comparison and
\eqref{eq:convolution}. The reciprocal mass of $|h_{[2,z]}|$ beyond
this point is smaller than any inverse power of $L$, by Rankin's
trick with exponent $1/\log z$. The resulting Euler product is
$L^{O(1)}$ since $|h_{[2,z]}(p^j)|\le2$ and $p^{1/\log z}\le e$
on its support.

Under \eqref{eq:exception} we have
$H(n)\psi(n)n^{is}=\ind_{(n,b)=1}n^{i(t_0+s)}$.
Expand the indicator over $d\mid b$. Every such $d$ is less than
$z$, and $G-mG_1$ dilates by $g(d)$. Estimate \eqref{eq:residmean}
thus bounds the primitive sum with this indicator up to $u$ by
$O(u(1+R)L^{-\alpha/5})$ when $|\log(u/X)|\le L^{\alpha/2}/2$,
using $\sum_{d\mid b}1/d\ll_A 1+R$. Discard the range
$n\le X\exp(-L^{\alpha/2}/3)$ trivially. Partial summation over the
rest costs $O(1+|t_0+s|)$ after normalization, since the primitive
bound is proportional to $u$. This proves \eqref{eq:twist} in the
remaining case and completes Lemma~\ref{lem:subtract}.

Combining Propositions~\ref{prop:analytic} and~\ref{prop:sampling}
with Lemma~\ref{lem:subtract} now permits a replacement
$F\mapsto mF^\#$ at any site of a correlation with other factors
obeying exact fixed dilations. In \eqref{eq:phase} all sites obey
these identities, as do the models. Telescoping costs $o(1)$ in
total. This conclusion also holds for a single chosen site when
the other functions have exact fixed dilations but no specified
growth rate for their prime thresholds.

\section{The main term}\label{sec:formula}

We first describe an asymptotic formula. The procedure for the case
of a missing candidate will be justified at the end of
Section~\ref{sec:necessity}. The proof of the inverse theorem uses
only the formula \emph{with} candidates, initially for phases.

For the data of \eqref{eq:range}--\eqref{eq:corr}, take primitive
characters $\chi_j$ of conductors $q_j$ and real $t_j$. Define
\begin{align}
 H_j(n)&=\chi_j^*(n)n^{it_j},&
 g_j(n)&=f_j(n)\overline{H_j(n)},\notag\\
 P_j(n)&=\chi_j^*(n)g_j(S_z(n)),&
 \Phi(x)&=\sum_j t_j\log L_j(x),\notag\\
 m_j&=\frac1X\sum_{n\le X}
 f_j\left(\frac{S_{y_j}(n)}{S_z(n)}\right)
 B_j(R_{y_j}(n))\,\overline{H_j(R_z(n))}.
 \label{eq:scalar}
\end{align}
Here $z$ is given by \eqref{eq:parameters}.
In the integral below $\bZ=\prod_p\Z_p$ carries Haar probability.
To read $P_j$ there, use the valuations up to $z$ and apply $\chi_j$
to the unit part obtained by removing \emph{all} powers of primes
dividing $q_j$. Equivalently first evaluate on the integers, cap the
relevant valuations, and take the almost everywhere limit of the
resulting periodic functions. For fixed $X$ only finitely many
prime coordinates enter.

\begin{thm}[Asymptotic formula]\label{thm:formula}
At each site choose, if possible, a pair with
\begin{equation}\label{eq:choose}
 q_j\le L,\qquad |t_j|\le X^{k+1},\qquad
 \cD(f_j,\chi_j n^{it_j};y_j)^2\le\eps R/4 .
\end{equation}
If every choice is possible, then
\begin{equation}\label{eq:formula}
 C_X=\left(\prod_j m_j\right)
       \left(\frac1X\int_I e^{i\Phi(x)}\,dx\right)
       \int_{\bZ}w(v)\prod_j P_j(L_j(v))\,dv+o(1).
\end{equation}
The formula holds for any such choices, even if the first two
bounds in \eqref{eq:choose} are replaced by $L^A,X^A$ with fixed
$A\ge1$. If some site admits no pair in \eqref{eq:choose}, then
$C_X=o(1)$. The errors are uniform in the indicated ranges.
\end{thm}

For instance, taking $f_j=1$ allows the choice $\chi_j=1$,
$t_j=0$. Each $m_j$ is then the mean of a single cofactor test.
These are genuine one-variable averages. A product of independent
local divisibilities would already give the wrong probability of
having a prime factor exceeding $\sqrt X$.

\subsection{Reduction to a sum of models}

Suppose first that every $f_j$ is a completely multiplicative phase.
When the chosen twists belong to a fixed box and have distances
squared at most $\eps R$, the last conclusion of
Section~\ref{sec:subtraction} yields
\begin{equation}\label{eq:replace}
 C_X=\left(\prod_j m_j\right)\frac1X\sum_{n\in I\cap\Z}
        w(n)e^{i\Phi(n)}\prod_j P_j(L_j(n))+o(1).
\end{equation}
The constants $m_j$ agree with \eqref{eq:model}. If instead one
site has no candidates eventually in any fixed box, the same
argument at just that site gives $C_X=o(1)$.

For general $f_j$ with the enlarged box and distance threshold
$\eps R/4$, we prove \eqref{eq:replace} by taking expectations.
Choose an integer $W$ larger than all the slopes, kept fixed as
$X\to\infty$. The proportion of $n\in [X,2X]$ for which some
$L_j(n)$ is divisible by $p^2$, $p>W$, is $O(1/W+X^{-1/2})$
by counting progressions. At primes $p\le W$ put the exact factors
$f_j(p^{v_p(L_j(n))})$ into $w$, capping valuations at a fixed
integer $J$. The error in the mean is $o_{J\to\infty;W}(1)+o_X(1)$.
The new period is fixed for this limit.

For each site choose independent random phases $\omega_j(p)$ of
expectation $f_j(p)$ for $W<p\le y_j$, independently across sites,
and set $\omega_j(p)=1$ otherwise. Extend by complete
multiplicativity. With the new weight, the expectation of the
correlation for these phases agrees with $C_X$ up to the stated
errors. The mean of each random distance squared to its chosen twist
is $\le\eps R/4+O_W(1)$ with variance $\ll\sum_p p^{-2}$. With
probability $1-o(1)$ all choices therefore satisfy the phase
threshold $\eps R$. Formula~\eqref{eq:replace} holds uniformly for
these realizations, by its sequence formulation. The exceptional
realizations contribute $o(1)$ by boundedness.

In taking expectations on the right, each random $m_j$ uses
only primes above $z$. These variables are mutually independent
and independent of all the small-prime factors in the sum.
Their expectations are the prescribed $m_j$ up to $O(1/z)$,
by discarding multiples of squares of primes greater than $z$
in $[1,X]$. Inside the sum the expected $P_j$ with the capped
local weight gives the prescribed model, with the same mean errors
as before from squares above $W$ and high valuations below it.
Indeed $g_j(S_z)=f_j(S_z)\overline{H_j(S_z)}$, so reintroducing
the removed $f_j$-values restores the small-prime factor exactly
off the discarded set. Let $J$, then $W$, tend to infinity. This
proves \eqref{eq:replace}.

\subsection{Approximating the finite-prime terms}

We establish the separation in \eqref{eq:formula} for
\eqref{eq:replace} using only that the twists lie in a fixed box.
Put $D=\exp(L^{3/4})$ and let $\nu(d)$ count distinct prime factors.
For each site expand
\[
 g_j(S_z(n))=\sum_{d\mid n} h_j(d),\qquad
 h_j=(g_j\circ S_z)*\mu,\qquad
 \chi_j^*(n)=\sum_{\substack{d\mid n\\p\mid d\Rightarrow p\mid q_j}}
                  \chi_j(n/d).
\]
The bound $|h_j(d)|\le 2^{\nu(d)}\ind_{S_z(d)=d}$ follows by taking
successive differences at prime powers. Only one quotient in the
character sum is coprime to $q_j$.
Truncate each expansion at $d\le D$. In each, the error is bounded by
\begin{equation}\label{eq:rankin}
 D^{-1/\log z}\,T(n),\qquad
 T(n)=\sum_{\substack{d\mid n\\ S_z(d)=d}}2^{\nu(d)}d^{1/\log z},
\end{equation}
since $q_j\le L^A<z$.

For every fixed positive integer $b$ the mean of $T^b$ is
$L^{O_b(1)}$, on Haar integers and on integers up to $O(X)$ with
normalization $1/X$. To check this, at valuation $a\ge1$ a local
majorant is $(1+2a)^b p^{ba/\log z}$. Expand the product using
this bound times $\ind_{p^a\mid n}$, plus the constant term one
at each prime. The positive divisor expansion can be averaged
by replacing $\ind_{d\mid n}$ by $1/d$, with a fixed factor for
ordinary integers. The $a=1$ terms are $O_b(1/p)$ and those with
$a\ge2$ sum to $O_b(1)$ over primes, as $b/\log z\to0$.
Composing with $L_j$ costs only a bounded factor by injectivity
on integers and the index $a_j$ on $\bZ$. H\"older's inequality
and $D^{-1/\log z}\le\exp(-L^{5/12})$ justify the simultaneous
truncations with negligible mean error in either setting.

Each remaining term, apart from $e^{i\Phi}$ and a scalar coefficient,
is periodic and bounded by one, of period at most
$MD^{2k}\prod_j q_j=X^{o(1)}$. In particular
$\ind_{d\mid n}\chi_j(n/d)$ has period $dq_j$.
The sum of absolute values of all scalar coefficients is $X^{o(1)}$.

\subsection{The continuous phase on short-period classes}

Put
\[
 B_*=\max_{0\le \ell<k} X^{-\ell}\left|\sum_j t_j\beta_j^\ell\right|,
 \qquad f(u)=\Phi(Xu),\quad 1\le u\le2 .
\]
If $B_*=0$ the heights vanish. Otherwise
$\max|t_j|\ll X^{k-1}B_*$, and for each fixed $d\ge1$
\begin{align}
 \frac{f^{(d)}(u)}{B_*}
 &=\sum_{\ell=0}^{k-1} c_{\ell,d}
       \frac{\sum_j t_j\beta_j^\ell}{X^\ell B_*}\,u^{-\ell-d}
       + O_d(X^{-1}),\label{eq:taylor}\\
 c_{\ell,d}&=(-1)^{d-1+\ell}(d-1)!\binom{d+\ell-1}{\ell}.\notag
\end{align}
This follows by expanding $(u+\beta_j/X)^{-d}$ and using the height
bound on the remainder. For $B_*\le X^{1/2}$, partial summation
replaces each truncated periodic weight of period $q$ by its mean
and the sum of the phase by its integral, at normalized cost
$O(q(1+B_*)/X)$. This proves \eqref{eq:formula} in this range.

Whenever $B_*\to\infty$ the normalized integral tends to zero.
Indeed the $k$ normalized moments have, on a subsequence, a limit
vector of maximum modulus one. In \eqref{eq:taylor} with $d=1$
the limiting function times $u^k$ is a nonzero polynomial. Outside
arbitrarily short neighborhoods of its zeros we have
$|f'|\gg B_*$ and $|f''|\ll B_*$. Integration by parts suffices.
This argument applies to every subsequence and is uniform in $I$.

It remains to show cancellation in the sum when $B_*>X^{1/2}$.
Choose an integer $d>A+3$. For $k>1$ discard a set of length
$O_{d,k}(X^{-1/(8(k-1))})$ in $[1,2]$, outside which
$|f^{(d)}|\gg B_* X^{-1/8}$. In fact the polynomial obtained by
multiplying the main sum in \eqref{eq:taylor} by $u^{d+k-1}$ has
one coefficient bounded away from zero. On a set of measure $s$
choose $k$ points separated by $\gg_k s$. Interpolation bounds the
coefficients by $O_k(s^{1-k})$ times the maximum modulus at those
points. Apply this to the sublevel set at a fixed multiple of
$X^{-1/8}$. For $k=1$ the same lower bound holds everywhere.
The discarded set is a bounded union of intervals. The exact
derivative is a rational function of bounded degree, so dyadically
sorting its remaining sizes yields $O_{d,k}(\log X)$ intervals.

On a progression of step $q=X^{o(1)}$, put $N=X/q$. In the index
variable the derivative of order $d$ on any such interval has
modulus comparable to some $\lambda_*$ with
\[
 N^{-d+1/4}\le\lambda_*\le N^{-1}.
\]
The lower bound follows from $B_*X^{-1/8}>X^{3/8}$ and the upper
bound from $B_*\ll X^A$. We record the needed derivative estimate
including the dependence on the length. For $d\ge2$, if $|F^{(d)}|\asymp N^{-v}$
on an interval of length at most $N$, where
$\eta\le v\le d-\eta$ for a fixed $0<\eta\le1/4$, then
\begin{equation}\label{eq:vdc}
 \left|\sum_n \exp(iF(n))\right|\ll N^{1-c(d,\eta)}
\end{equation}
on that interval for some $c(d,\eta)>0$.
For $d=2$ this is the usual second derivative bound
$O(N^{1-v/2}+N^{v/2})$. For $d>2$, apply van der Corput's
differencing inequality to the sum extended by zero, at steps up to
$H=\lfloor N^\rho\rfloor$ with
$\rho=\min(1-\eta/2,v-\eta/2)$. Here
$\eta/2\le\rho\le1-\eta/2$ and
$\eta/2\le v-\rho\le d-1-\eta/2$.
The steps below $N^{\rho-\eta/4}$ have relative proportion
$O(N^{-\eta/4})$. For every other step $h$ the derivative of
order $d-1$ of $F(\cdot+h)-F$ has size comparable to $h N^{-v}$,
since $F^{(d)}$ keeps its sign. The induction hypothesis applies
on the overlap with margin $\eta/4$. The square of the normalized
sum is bounded by a constant times $H^{-1}$ plus the mean of the
moduli of the normalized difference sums, proving \eqref{eq:vdc}.

Consequently each progression has a power saving, including the
cost of the discarded intervals. This absorbs the $X^{o(1)}$ terms,
classes and subdivisions above. We have proved \eqref{eq:formula}
whenever the candidates exist, as well as
\begin{equation}\label{eq:unbalanced}
 \frac1X\int_I e^{i\Phi(x)}\,dx=o(1)\qquad\text{if }B_*\to\infty.
\end{equation}
For completely multiplicative phases this proof gave
\eqref{eq:formula} with the larger distance threshold $\eps R$.

\section{What a large main term forces}\label{sec:necessity}

First take the $f_j=\omega_j$ to be completely multiplicative phases
and suppose $|C_X|\ge\delta$ along a sequence. Use the subsequence
alternative of Section~\ref{sec:subtraction} at each site. A missing
candidate in every fixed box would force $C_X=o(1)$ by
\eqref{eq:replace} and the assertion following it. Thus we may choose
candidates in a common fixed box. Every factor in \eqref{eq:formula}
has modulus at most one, so each has modulus at least $\delta/2$
for large $X$. On $[cX,CX]$ the real factor can instead be bounded
by $C-c$, so the lower bounds for the other factors are adjusted
by a fixed constant. By \eqref{eq:unbalanced}, $B_*$ stays bounded.
We analyze the finite-prime factor next.

\subsection{Local characters}

Write $w$ as a combination of the $M$ residue indicators.
For at least one class the corresponding integral has modulus at
least $\delta/(2M)$. This integral is a product of local means,
each of modulus at most one. At $p$ its integrand is the local
residue constraint, if any, times
\begin{equation}\label{eq:local}
 \prod_j \xi_{j,p}^{v_p(L_j(v))}
  \chi_{j,p}\left(p^{-v_p(L_j(v))}L_j(v)\right),\qquad v\in\Z_p .
\end{equation}
Here $\chi_{j,p}$ is the primitive local component of $\chi_j$
on the units, trivial if $p\nmid q_j$. The valuation phase is
\[
 \xi_{j,p}
   =g_j(p)^{\ind_{p\le z}}
      \prod_{\substack{\ell\mid q_j,\ \ell\ {\rm prime}\\\ell\ne p}}
         \overline{\chi_{j,\ell}(p)}^{\,\ind_{p\mid q_j}}.
\]
Indeed the other local components evaluate their own unit parts
with powers of $p$ still present. These powers must be removed
when $p\mid q_j$ to compute $\chi_j^*$. This gives the displayed
correction and the product decomposition.

\begin{lem}\label{lem:conductor}
If each of these local means is bounded away from zero uniformly
in $p$ and $X$, all the conductors $q_j$ stay bounded.
\end{lem}
\begin{proof}
If not, we can pass either to primes $p\to\infty$ dividing some
$q_j$, or to a fixed prime $p$ with $e=\max_j v_p(q_j)\to\infty$.

For $p\to\infty$ there is no residue constraint, and the $k$
linear forms have distinct simple roots modulo $p$. Discard these
roots at cost $k/p$. If $e=1$, express the product on the remaining
residues as a generating multiplicative character of $\F_p^\times$
applied to $\prod_j L_j(v)^{m_j'}$, $0\le m_j'<p-1$, with at
least one $m_j'\ne0$. At the corresponding root the multiplicity
is not divisible by $p-1$. The Weil bound for multiplicative
character sums \cite[Theorem 5.41, p.~225]{LN} thus gives a normalized
bound $O_k(p^{-1/2})$, since only the number of distinct roots
enters. Restoring or removing roots with $m_j'=0$ costs at most
$k/p$.

If $e\ge2$, average over translations $v\mapsto v+p^{e-1}u$
for $u\bmod p$. The restrictions to $1+p^{e-1}\Z_p$ are additive
characters of the last digit, at least one nontrivial by primitivity
at exponent $e$. On the retained residues the translation contributes
an additive character of $u$ with coefficient
\[
 \sum_j c_j a_j/L_j(v)\pmod p ,
\]
where the $c_j$ are not all zero. Its numerator after clearing the
denominators is nonzero of degree at most $k-1$, by the distinct
roots. Thus the local mean is $O_k(1/p)$.

For fixed $p$ and $e\to\infty$, first discard valuations exceeding a
large fixed $K$ at cost $O_{p,L_j}(p^{-K})$. Put
$m=\lceil e/2\rceil+K$ and average over $v\mapsto v+p^m u$ with
$u$ Haar on $\Z_p$. The retained valuations and the residue constraint
are unchanged for large $e$. On the subgroup
$1+p^{\lceil e/2\rceil}\Z_p$ modulo $p^e$, the increments add
under multiplication. Thus at $1+w$ the characters equal
$\exp(2\pi i(c_j w\bmod p^e)/p^e)$ for some $c_j\in\Z_p$. At least
one coefficient is a unit, since a character of conductor $p^e$
is nontrivial on $1+p^{e-1}\Z_p$. Each relative increment
$p^m u a_j/L_j(v)$ is in the indicated additive ideal.
The translation average vanishes unless
\[
 v_p\left(\sum_j c_j a_j/L_j(v)\right)\ge e-m .
\]
Along a further subsequence the coefficients converge $p$-adically
with a unit at a fixed index. The limiting rational function is
nonzero by its distinct poles over $\Q_p$. Its poles and zeros
have measure zero. Dominated convergence, then $K\to\infty$, give
a vanishing local mean. This covers $p=2$ as well.
\end{proof}

Outside a fixed set of primes containing the conductor primes,
divisors of $M$, slopes and pairwise determinants, the factor for
$p\le z$ equals
\[
 1+\frac1p\sum_j(g_j(p)-1)+O_k(p^{-2}).
\]
Indeed the root classes are disjoint, each of measure $1/p$, and
higher valuations have total measure at most $k/p^2$. The logarithm
of the modulus of this factor equals
$-p^{-1}\sum_j(1-\Re g_j(p))+O_k(p^{-2})$ for large $p$.
The product lower bound therefore implies
\begin{equation}\label{eq:small}
 \cD(g_j,1;z)^2\ll 1\qquad(1\le j\le k).
\end{equation}

\subsection{Recovering the full prime range}

Consider one of the means $m_j$, dropping the index.
For any $y\to\infty$, $y\le X$, grouping the sum over $n\le X$
according to $d=R_y(n)$ loses little if we require
\begin{equation}\label{eq:central}
 c_1\log y\le\log(X/d)\le C_1\log y
\end{equation}
with a sufficiently small $0<c_1<1/2$ and a sufficiently large
$C_1>2$. Indeed the lower tail has mass $O(c_1)+o(1)$ by
\eqref{eq:counting}. The upper tail has mass $O(1/C_1)+o(1)$.
Apart from $n\le X y^{-C_1/2}$ it implies
$\log S_y(n)>(C_1/2)\log y$, whereas
\[
 \cM_X(\log S_y(n))\le\sum_{p\le y}\frac{\log p}{p-1}\ll\log y .
\]
These bounds apply to any summands of modulus at most one.

As $|m_j|\ge\delta/2$, choose $c_1,C_1$ so that the retained sum
has normalized modulus at least $\delta/4$. The reciprocal mass of
the retained rough $d$ is $O_{C_1}(1)$ by \eqref{eq:counting}.
For at least one of them the mean of the multiplicative function
$\ind_{S_y(n)=n} g_{(z,y]}(n)$ up to $X/d\ge y^{c_1}$ is bounded
away from zero in modulus. Use \eqref{eq:halasz} with $T$ a
sufficiently large constant. Extending from $y^{c_1}$ to $y$ costs
$O_{c_1}(1)$ at most, whence, for some $\tau=O(1)$,
\[
 \cD(g_{(z,y]}, n^{i\tau};y)^2\ll1 .
\]
Multiply by $g_{[2,z]}$ and use \eqref{eq:small} and the triangle
inequality for phases. Since the conductor is bounded, replacing
$\chi_j^*$ by $\chi_j$ costs only $O(1)$.
We conclude that
$\cD(\omega_j,\chi_j n^{i(t_j+\tau_j)};y_j)^2\ll1$
with bounded corrections $\tau_j$ at every site. Such corrections
preserve the simultaneous bounds in \eqref{eq:sim}. All these
arguments may be applied to a sequence on which no common $K$
suffices, giving a contradiction on a subsequence. This proves
Theorem~\ref{thm:main} for phases.

\subsection{General functions and the missing-candidate case}

Suppose now that $|C_X|\ge\delta$ with arbitrary multiplicative
$f_j$ as in \eqref{eq:corr}. Then, for each $j$,
\begin{equation}\label{eq:defect}
 \sum_{p\le y_j}\frac{1-|f_j(p)|}{p}\ll_{\delta,L_1,\ldots,L_k}1 .
\end{equation}
Indeed, choose a fixed $C\ge1$ covering all positive arguments
$L_j(n)\le CX$. By injectivity, the nonnegative multiplicative
function $|f_j(S_{y_j}(\cdot))|$ has mean at least $\delta/C$
on the prefix of length $CX$. In \eqref{eq:halasz} its distance
is minimized at zero height. Taking a sufficiently large fixed
horizon gives \eqref{eq:defect}, with constants also depending
on the forms.

Repeat the randomization in Section~\ref{sec:formula}, choosing
$W,J$ large enough in terms of $\delta$ and the forms. By
\eqref{eq:defect} and $1-|f_j(p)|^2\le2(1-|f_j(p)|)$,
\[
 \E\,\cD(f_j,\omega_j;y_j)^2\ll_{\delta,W}1 .
\]
By Markov's inequality and boundedness, a realization has all
these distances bounded and correlation of modulus at least
$\delta/2$, with the enlarged fixed period. Apply the phase result.
To transfer back, for $|a|\le1$ and $|b|=|c|=1$ use
\[
 1-\Re(a\overline c)
 \le 2(1-\Re(a\overline b))+2(1-\Re(b\overline c)).
\]
This follows by writing $2(1-\Re(a\overline c))=
1-|a|^2+|a-c|^2$. Primes dividing the now bounded conductors
cost $O(1)$ in total. This proves Theorem~\ref{thm:main}.
Finally, a correlation bounded away from zero supplies all the pairs
in \eqref{eq:choose} for large $X$, since the conductors and
distances are bounded and the heights are $O(X^{k-1})$. This proves
the missing-candidate assertion and completes Theorem~\ref{thm:formula}.

\subsection{Sharpness of the height}\label{sec:sharp}

For $k\ge2$ take
\[
 c_j=\prod_{i\ne j}(\beta_j-\beta_i)^{-1},\qquad
 t_j=\eta c_j X^{k-1},\qquad f_j(n)=n^{it_j}
\]
and no cofactor restriction, i.e. $B_j(d)=f_j(d)$.
Interpolation gives $\sum_j c_j\beta_j^\ell=0$ for $\ell<k-1$
and $1$ for $\ell=k-1$. Up to a constant phase the product on
$[X,2X]$ is therefore
\[
 \exp\left(i\frac{(-1)^k\eta}{k-1}(X/n)^{k-1}+O_\eta(X^{-1})\right).
\]
Its mean has modulus bounded away from zero for fixed small
$\eta>0$. At each site, twists of height $o(X^{k-1})$ and bounded
conductor have distance tending to infinity from $f_j$ at $y_j=X$
by Lemma~\ref{lem:primes} and the separation argument following it.
This generalizes \eqref{eq:example} to the prescribed forms.

\section{Large factors, signs and local tests}\label{sec:observation}

\subsection{The product law}

We first prove Theorem~\ref{thm:rough} under \eqref{eq:range}.
Write $A_j(d,\sigma)=B_j(d)+\sigma C_j(d)$ with coefficients in
$\D$. Terms with no signs in the expansion are covered by
Theorem~\ref{thm:formula} with all $f_j=1$, all characters trivial
and all heights zero. This is the main term in \eqref{eq:rough}.

Every other term has a Liouville factor. In any fixed box of
Section~\ref{sec:subtraction},
\begin{equation}\label{eq:liou}
 \cD(\lambda,\chi n^{it};y)^2\ge(\alpha-o(1))R
           \qquad (\exp(L^\alpha)\le y\le X).
\end{equation}
Indeed restrict to $L^C<p\le y$ with $C$ sufficiently large. Use
\eqref{eq:prime} and partial summation for the real part of the twist
with weight $1/p$. In the principal case the extra integral is
$\int_{C\log L}^{\log y}\cos(tv)\,dv/v$, bounded below uniformly
in $t$ by positivity for $|t|v\le1$ and integration by parts on the
rest. Since $\lambda(p)=-1$, this proves \eqref{eq:liou}.
Absorb the sign of the rough part into $B_j$ as necessary.
Theorem~\ref{thm:main} eliminates all the signed terms.

\subsection{One slowly growing threshold}

Now allow $y_1\to\infty$ arbitrarily slowly. At the other sites
the same replacement is valid \emph{in the presence of} the first
site. Indeed its two summands, with and without a sign, satisfy
exact phase dilations by every fixed $d$ for all sufficiently large
$X$. Proposition~\ref{prop:sampling} and Section~\ref{sec:subtraction}
apply to each site $j\ge2$ in turn. Unsigned factors may be replaced
by their single-variable means and signed ones by zero, using
\eqref{eq:liou}. It remains to evaluate one site in fixed progressions.

Write $y=y_1$ and $a(n)=B(R_y(n))\lambda(n)^e$, $e=0,1$.
For any fixed $t>0$, any fixed class $b\bmod q$ and $|B|\le1$,
we claim
\begin{equation}\label{eq:slowap}
 \frac1{tX}\sum_{\substack{n\le tX\\n\equiv b\bmod q}} a(n)
  =\frac{\ind_{e=0}}q\,\cM_X(B\circ R_y)+o(1).
\end{equation}
First consider the unrestricted unsigned mean.
Put $v=tX$ and group according to $d=R_y(n)$.
For both $X$ and $v$, \eqref{eq:central} with the respective endpoint
retains all but an arbitrarily small proportion, with suitable fixed
$c_1,C_1$ and large $X$. The Markov estimate used there is unchanged,
and $d=1$ cannot lie in the lower tail. Take the union of the two
retained sets of $d$. It has bounded reciprocal mass by
\eqref{eq:counting}. Both $X/d$ and $v/d$ tend to infinity uniformly
there and their ratio is fixed. Formula~\eqref{eq:ie} gives an $o(1)$
change in each smooth density. Hence the unrestricted unsigned
mean agrees with $\cM_X(B\circ R_y)$ up to $o(1)$.

For the signed mean, or either mean multiplied by a fixed
nonprincipal character $\psi$, again retain \eqref{eq:central}.
The inner means are those of
$\ind_{S_y(n)=n}\lambda(n)^e\psi(n)$ up to $v/d$, allowing
$\psi=1$ when $e=1$. At each fixed height bound $2T$ the distance
squared in \eqref{eq:halasz} goes uniformly to infinity. On the primes
up to $\min(y,v/d)$ this follows from the prime number theorem in
fixed progressions and the cosine integral argument above. Equivalently
one can apply \eqref{eq:prime} on each dyadic prime interval, with the
scale parameter in that estimate taken to be the size of that
interval. The reciprocal errors are summable for bounded heights.
Apply \eqref{eq:halasz}, then let $T\to\infty$ and the discarded
proportion tend to zero. This gives $o(1)$.

To obtain \eqref{eq:slowap}, remove $\gcd(b,q)$ from $n$ and use
character orthogonality on the reduced class. The principal character
is handled by inclusion-exclusion, since multiplication by any fixed
divisor of $q$ leaves the rough part unchanged eventually and
multiplies the sign by a constant. For the unsigned mean the density
of the reduced unit classes cancels the character normalization,
giving $1/q$. This proves \eqref{eq:slowap}. A change of variables
by $L_1$, separation of $w$ into residue classes and approximation
of the endpoints on a fixed grid now prove \eqref{eq:rough} with
one exceptional threshold.

\subsection{Two limitations}

First, the product law can coexist with almost maximal total variation
distance. Consider $n,n+1$ on $[X,2X]$ with $y=\exp(\sqrt L)$.
With probability $1-o(1)$ both rough parts exceed $X^{9/10}$, by
the estimate for $\log S_y$ in Section~\ref{sec:necessity}.
They are coprime, so together they determine $n$ in the interval
by the Chinese remainder theorem. The set of such realized pairs
has size $O(X)$ and each large label has marginal mass
$O(X^{-9/10})$ by counting multiples. The product of the actual
marginals gives this set mass $O(X^{-4/5})$. The total variation
distance therefore tends to one.

Second, two slowly growing thresholds can destroy even the product
test conclusion. Take $y=\log X$ at $n,n+1$ and
$H=\lceil(1+\log\log y)^2\rceil$. Simultaneous Dirichlet approximation
of the numbers $X^{1/4}\log p/(2\pi)$ for $p\le y$ gives
\[
 X^{1/4}\le t\le X^{1/4}H^{\pi(y)}=X^{1/4+o(1)},\qquad
 |p^{it}-1|\le2\pi/H\quad(p\le y).
\]
Consequently $|R_y(n)^{it}-n^{it}|\le 2\pi\Omega(S_y(n))/H$
has mean $o(1)$ both on $[1,X]$ and on comparable dyadic intervals,
by summation over prime powers. The mean of $n^{it}$ is
$O(t^{-1}+(1+t\log X)/X)$ by comparison with the integral.
The two tests $d^{it}$ and $d^{-it}$ thus have negligible marginal
means. Their product at consecutive sites has mean $1+o(1)$ since
$t=o(X)$. This proves the last assertion of Theorem~\ref{thm:rough}.
The example also works for $y\to\infty$ with
$y\le (\log X)\sqrt{\log\log X}$. The exact transition between this
range and \eqref{eq:range} is left open.

\subsection{Ordered prime factors}

For $m>1$ let $\mathcal L(m)$ be the decreasing list of the logarithms
of its prime factors, repeated with multiplicity, divided by $\log m$
and padded with zeros. Set $\mathcal L(1)=0$.
Recall that the Poisson--Dirichlet law of parameter one is the
decreasing rearrangement of
$U_1,(1-U_1)U_2,(1-U_1)(1-U_2)U_3,\ldots$ for independent uniform
$U_i$ on $[0,1]$.

\begin{cor}\label{cor:pd}
For $n$ uniform in $[X,2X]\cap\Z$, the $k$ lists $\mathcal L(L_j(n))$
and the $k$ Liouville signs converge jointly in law in
$(\ell^1)^k\times\{-1,1\}^k$ to independent Poisson--Dirichlet
lists of parameter one and independent fair signs.
The same is true within every fixed residue class.
\end{cor}
\begin{proof}
Normalize the logarithms by $\log X$ throughout and use
$y=\exp(\sqrt L)$. The expected $\ell^1$ cost of deleting primes
$\le y$ is $O(L^{-1/2})$ by the estimate for $\log S_y$ above,
also for the forms by injectivity. Changing the denominator from
$\log L_j(n)$ to $\log X$ costs $O(1/L)$. The truncated list with
common denominator is a function of $R_y$.
The one-site limit for a uniform integer up to $X$ is Billingsley's
theorem \cite{Bill}. In particular \cite[Theorem 1]{HK} gives a coupling with
expected $\ell^1$ error $O(1/\log X)$ before deleting small primes.
Now apply \eqref{eq:rough} to products of bounded Lipschitz tests
with signs. The same argument gives the marginal limits, hence
tightness in the finite product. Product tests identify the joint
limit. A fixed residue condition is included in $w$.
\end{proof}

For the largest prime $P^+(m)$, with $P^+(1)=1$, the marginal
distribution function of $\log P^+(m)/\log m$ in the limit is
$\rho(1/\theta)$ at $0<\theta\le1$, where $\rho(u)=1$ on $[0,1]$
and $u\rho'(u)=-\rho(u-1)$ for $u>1$. One direct verification is
inclusion-exclusion among primes exceeding $X^\theta$ in $[1,X]$.
By \eqref{eq:counting} the rounding errors cost $O_\theta(1/L)$,
and repeated primes have negligible reciprocal mass. Mertens'
theorem gives the limit
\[
 \sum_{r=0}^{\lfloor1/\theta\rfloor}\frac{(-1)^r}{r!}
  \int_{\substack{u_i>\theta\\\sum_i u_i\le1}}\prod_i\frac{du_i}{u_i}.
\]
Put $t=1/\theta$, $v_i=tu_i$ and differentiate the integrals in $t$.
On $\sum v_i=t$, multiplication by $t=\sum v_i$ cancels one
denominator at a time. Each remaining integral is of dimension
$r-1$ with sum bounded by $t-1$. This gives the stated equation.
The law is continuous, so one may replace $X^\theta$ by the
intrinsic thresholds $L_j(n)^\theta$. All strict orderings of the
largest primes have limiting probability $1/k!$, by independence
and the common normalization.

For the example in the introduction, write $x=3n$ and
$E=\{P^+(x+j)>(x+j)^{\theta_j},\ 1\le j\le3\}$,
with $0<\theta_j<1$. Then for every $\sigma\in\{-1,1\}^4$
\begin{equation}\label{eq:four}
 \Pp\left(E,\ (\lambda(x+j))_{j=0}^3=\sigma\right)
 \ \longrightarrow\ \frac{1}{16}
              \prod_{j=1}^3(1-\rho(1/\theta_j)).
\end{equation}
These are the forms $3n+j$. Equivalently, one can replace $3n$
and $3n+3$ by $n$ and $n+1$ after reversing their signs, since the
additional prime $3$ has no effect on the limiting large factors.
At $\theta_j=1/2$ this gives $(\log 2)^3/16$. The prefix and moving
harmonic versions follow by dyadic subdivision and partial summation,
as for Corollary~\ref{cor:fixed}. Compare the lower bounds and
hypotheses on the selection in \cite[Theorems 1.1--1.4]{Quartic}.

\subsection{Local tests of subexponential size}\label{sec:localtests}

There is a useful local form of the replacement in
\eqref{eq:replace}. In this subsection and the next, impose
\eqref{eq:range} at \emph{all} sites. Write
\begin{equation}\label{eq:AM}
 A(n)=w(n)\prod_j F_j(L_j(n)),\qquad
 M_X(n)=w(n)\left(\prod_j m_j\right)e^{i\Phi(n)}\prod_j P_j(L_j(n)).
\end{equation}
The latter notation is used when specified candidates are available.
In particular the weights $B_j$ are fixed for the entire dyadic
interval at a given $X$.

Consider any one of the following arrays $V_X$.
\begin{enumerate}
\item $A-M_X$ with candidates satisfying the distance condition
of \eqref{eq:choose} in any fixed box.
\item $w(n)\prod_j f_j(L_j(n))$ under the hypotheses of
Corollary~\ref{cor:fixed}.
\item $w(n)\big(\prod_j A_j(R_{y_j}(L_j(n)),\lambda(L_j(n)))
       -\prod_j\cA_{X,y_j}(A_j)\big)$ as in Theorem~\ref{thm:rough}
under \eqref{eq:range}.
\end{enumerate}
Fix $D_0>\max_{j,i}|\beta_i-\beta_j|$. For every fixed $m\ge1$,
integers $v_1,\ldots,v_m$ with mutual distances greater than $D_0$,
and arbitrary conjugations, we have
\begin{equation}\label{eq:separated}
 \frac1X\sum_{n\in[X,2X]\cap\Z}
   \prod_{i=1}^m \conj^{e_i}V_X(n+v_i)=o(1).
\end{equation}
Indeed, the resulting forms are pairwise nonproportional. In the
second case use Corollary~\ref{cor:fixed} on the full product
by taking a difference of prefixes. In the third case expand and
use \eqref{eq:rough} for every subset of sites, with the periodic
weights retained also at omitted sites. The main terms cancel.

In the first case expand the product of differences. The model
at a single site, apart from $m_j$, is obtained with
\[
 f_j^\#(n)=f_j(S_z(n))H_j(R_z(n)),\qquad B_j^\#(d)=H_j(d).
\]
The same candidate is admissible, because $q_j$ has no prime
factor above $z$. Its $P_j$ is unchanged and its new scalar is
$\lfloor X\rfloor/X$. With the prefactor $m_j$ the main terms of
\eqref{eq:formula} are therefore identical up to $o(1)$ in all
terms of the expansion. For conjugates take the conjugate character
and opposite height. This proves \eqref{eq:separated} without any
restriction on overlap between the \emph{prime} data at different
sites.

Let $\cW_h\subset\D^h$ be families closed under taking contiguous
subwords. Suppose that for each fixed $\eta>0$ the covering numbers
in the maximum norm satisfy
$\log N_\eta(\cW_h)=o_\eta(h)$. For an integer interval $J$ of length
$h$, put
\[
 b(J)=\sup_{w'\in\cW_h}\left|
 \frac1h\sum_{i=0}^{h-1}V_X(\min J+i)w'_i\right|.
\]
For $s\ge1$ let $\|V_X\|_{U^s(J)}$ denote the interval Gowers
seminorm, the $2^s$-th root of the mean of
$\prod_{\epsilon\in\{0,1\}^s}\conj^{|\epsilon|}
 V_X(n+\epsilon\cdot h)$ over all integer cubes contained in $J$.
Thus the normalization counts admissible $(n,h)\in\Z^{s+1}$.

\begin{thm}[Local cancellation]\label{thm:local}
Let $H_0(X)\to\infty$, $s\ge1$ and $C>0$ be fixed except for the
indicated dependence of $H_0$. With $J_X=[X,2X]\cap\Z$ one has
\begin{equation}\label{eq:localclaim}
 \frac1X\sum_{x\in J_X}
 \sup_{\substack{J\subset J_X,\ |J|\ge H_0(X)\\
                  \operatorname{dist}(x,J)\le C|J|}}
 \left(b(J)+\|V_X\|_{U^s(J)}\right)=o(1).
\end{equation}
The supremum over an empty set is zero.
\end{thm}

This includes polynomial phases of any fixed degree. To cover
$\exp(2\pi i\sum_{\ell=0}^d a_\ell n^\ell)$ on $0\le n<h$,
mesh each coefficient modulo one at spacing
$\asymp_d\eta h^{-\ell}$. It also includes all words of any fixed
continuous disk-valued observable in a compact metric system of zero
topological entropy, by uniform continuity and the definition via
orbit covering numbers. In either case the word in the supremum
can be selected after seeing the interval.

\begin{proof}
Divide $V_X$ by two so that $|V_X|\le1$. First fix a block length
$h$ and average over starting points $x$ in $J_X$, neglecting
$O(h)$ endpoints. Split $[0,h)$ into classes modulo an integer
$D>D_0$. For fixed $w'$ the real part of each
$w'_i V_X(x+i)$ is the conditional mean of a sign, using
independent auxiliary draws given $x$. Within one class the joint
law of these signs tends to the uniform word law, by expanding the
distinct products and using \eqref{eq:separated}. The same is true
of imaginary parts. For a class of size $m$ and any $t>0$, Jensen's
inequality bounds the limiting upper exponential moment of the
sum of the real parts by $\cosh(t)^m\le\exp(mt^2/2)$.
This also holds for their negatives and for imaginary parts.
For a fixed finite $\eta$-net of size $N$ we may sum these estimates
over the net and take logarithms, bounding the limiting expected
maximum for that class by $O(\sqrt{m\log(4N)})$.
Sum over the $D$ classes and include the net error.
Thus
\[
 \limsup_{X\to\infty}\frac1X\sum_{x\in J_X} b(x+[0,h))
 \ll \eta+\sqrt{D\log(4N_\eta(\cW_h))/h}.
\]
This vanishes upon letting $h\to\infty$ then $\eta\to0$.
For local $U^s$, first average its $2^s$-th power over the starts.
At fixed $h$ all cubes with vertices mutually more than $D_0$
apart contribute $o_X(1)$ by \eqref{eq:separated}.
The other cubes have proportion $O_{s,D_0}(1/h)$, since each
forbidden difference is a nonzero linear form in the steps.
Use Jensen's inequality again for the root.

For completeness, both estimates pass to longer intervals by the
following deterministic bounds. Write $J_t=\{t,\ldots,t+h-1\}$. For $|J|=m\ge h$,
\begin{align}
 b(J)&\le \frac1m\sum_{t:J_t\subset J}b(J_t)+O(h/m),\notag\\
 \|V_X\|_{U^s(J)}^{2^s}
   &\ll_s\frac1m\sum_{t:J_t\subset J}\|V_X\|_{U^s(J_t)}+h/m.
 \label{eq:tiling}
\end{align}
Partition into consecutive blocks of length $h$ with two incomplete
ends, then average the $h$ offsets. The first bound uses closure
under subwords. For the second, cubes touching the ends number
$O_s(hm^s)$. For the others, specifying the blocks of the initial
vertex and its $s$ immediate neighbors leaves $O_s(1)$ possibilities
for the remaining blocks. For each list of blocks the Gowers
Cauchy--Schwarz inequality bounds the mixed sum by $O_s(h^{s+1})$
times the product of the normalized block seminorms. One may embed
in a cyclic group of order greater than $10(s+1)m$, extending by
zero, so that no cube in the support wraps. Keep the norm of the
first block and bound the others by one. Summing and averaging the
offsets gives \eqref{eq:tiling}, since the total cube count is
$\asymp_s m^{s+1}$.

Extend the block quantities by zero outside the allowed starts.
For $x$ as in \eqref{eq:localclaim} the right sides are bounded by a
constant times their centered discrete maximal functions at $x$
plus $O_s(h/H_0)$. The maximal functions have vanishing $L^2$
means in the iterated limit by the $L^2$ maximal inequality and
boundedness of the block quantities. This proves \eqref{eq:localclaim}
by taking $X\to\infty$ before $h\to\infty$.
\end{proof}

\section{Local heights and detection on a progression}\label{sec:gowers}

A large ordinary correlation means that the sum of $A$ is large.
We now obtain the same inverse theorem if \emph{any} one of its
global Gowers seminorms is large. In particular a polynomial twist
of fixed degree does not increase the height required in
Theorem~\ref{thm:main}. For a single multiplicative function,
the connection between periodic structure and Gowers uniformity
is fundamental in the work of Frantzikinakis and Host
\cite[Theorems 1.1 and 2.5]{FH}. Here the array $A$ can be a
product of shifted functions with the extra cofactor weights.
For the product $u(n)u(n+h)$, $u=\mu,\lambda$ and $h$ fixed
positive, see Wu and Peng \cite[Theorem A and Corollary 1.1]{WPNil}
for ordinary nilsequence and Gowers uniformity. Their
\cite[Theorem 1 and Section 3.5]{WPMove} relates progressions,
moving nilsequences and Gowers norms for products of affine
readings in a logarithmic mean over scales.

\begin{thm}\label{thm:gowers}
Let $A$ be as in \eqref{eq:AM}, subject to \eqref{eq:range}.
For each fixed $s\ge1$ and $\delta>0$ the conclusions of
Theorem~\ref{thm:main} hold if the hypothesis on $C_X$ is replaced by
$\|A\|_{U^s(J_X)}\ge\delta$, allowing the constants also to depend
on $s$. In this case, for some $q\le K$, $b\bmod q$ and interval
$I\subset[X,2X]$,
\begin{equation}\label{eq:periodic}
 \left|X^{-1}\sum_{\substack{n\in I\cap\Z\\ n\equiv b\bmod q}} A(n)\right|
 \ge 1/K .
\end{equation}
Consequently \eqref{eq:choose} gives a model $M_X$ with
$\|A-M_X\|_{U^s(J_X)}=o(1)$ for every fixed $s$, with the convention
$M_X=0$ if a candidate is missing.
\end{thm}

\subsection{Heights on short intervals}

How does the height change when the interval is shorter?
A twist $n^{it}$ is well approximated on a block of length $H$ near $X$
by exponentiating $i$ times the Taylor polynomial of degree $s-1$
of $t\log n$ if $|t|(H/X)^s$ is small.
For the linear test see \cite[(5)]{Tao15}. For $H=X^\theta$,
$0<\theta<1$, Matom\"aki, Radziwi\l\l\ and Tao
\cite[(6), Theorem 1.4]{MRTF} give the obstruction at $X^2/H^2$
and the inverse theorem with height $X^2/H^{2-\rho}$ for
$0<\rho<1/8$. Matom\"aki, Radziwi\l\l, Tao, Ter\"av\"ainen and Ziegler
\cite[(7), Theorems 1.3 and 1.5]{MRTTZ} give both directions
at every fixed order on $X^\theta\le H\le X^{1-\theta}$, for
one multiplicative function. Their distance is measured up to
$C(X/H)^s$, comparable for this purpose to the cutoff $X$ on
that range. For linear tests see also \cite[Theorem 1.1]{Walsh}
under GRH for $H\ge(\log X)^K$, and \cite[Theorem 1.3]{Pilatte}
for an unconditional quantitative estimate at
$H=\exp((\log X)^{2/5+\varepsilon})$. For local restrictions on
the coefficient sets for Liouville see
\cite[Theorem 1.3]{KLRT} and \cite[Theorems 1.1 and 1.5]{PLoc}.
For quantitative exceptional sets for M\"obius against
nilsequences on power scales see \cite[Theorem 1.1(i),(iv)]{MRSTT}.
The local uniformity of Liouville itself at every divergent
length is already in \cite[Theorem A.1]{V}.

Here we describe the norms even when they stay large. Denote by
$\mathcal J_H(x)$ the intervals used in \eqref{eq:localclaim},
with minimum length $H$ and fixed $C>0$. Put
$J^*=[\min J,\min J+|J|]$. On a real interval we use Lebesgue
measure on cubes divided by their volume. On $\bZ$ use Haar
probability on the base and each step independently.
Write $P(v)=w(v)\prod_j P_j(L_j(v))$ and $D=2^s$.

\begin{thm}[Local inverse theorem and profile]\label{thm:profiles}
Under \eqref{eq:range}, let $1\le H\le |J_X|$ be an integer with
$H\to\infty$.
For $s\ge1$ fixed and $\delta>0$, if
\begin{equation}\label{eq:largeprofile}
 \frac1X\sum_{x\in J_X}\sup_{J\in\mathcal J_H(x)}
                    \|A\|_{U^s(J)}\ge\delta ,
\end{equation}
there are primitive characters of bounded conductors and heights
$t_j$ satisfying
\begin{equation}\label{eq:localheight}
 \max_j\cD(f_j,\chi_j n^{it_j};y_j)^2\ll1,\qquad
 B_*=\max_{0\le l<k}X^{-l}\left|\sum_j\beta_j^l t_j\right|
       \ll (X/H)^s .
\end{equation}
In particular $\max_j|t_j|\ll X^{k-1}(X/H)^s$. The bounds are
uniform for $X,H$ sufficiently large and can depend on the fixed
data, $s,C,\delta$. The height is sharp.

For the profile take candidates as in \eqref{eq:choose} with the
height bound enlarged to $X^{k+s}$. Set
\begin{equation}\label{eq:profile}
 \mathcal R(J)=\left|\prod_j m_j\right|^D
   \|P\|_{U^s(\bZ)}^D
   \|\exp(i\Phi)\|_{U^s(J^*;\R)}^D ,
\end{equation}
or zero if a candidate is missing. Then, without
\eqref{eq:largeprofile},
\begin{equation}\label{eq:profilelimit}
 \frac1X\sum_{x\in J_X}\sup_{J\in\mathcal J_H(x)}
      \left|\|A\|_{U^s(J)}^D-\mathcal R(J)\right|=o(1).
\end{equation}
When all candidates are supplied, the assertion holds with any
fixed box and the same distance test.
\end{thm}

In \eqref{eq:largeprofile} one may replace the seminorm by
the maximum absolute correlation, normalized by $|J|$, with
polynomial phases of degree less than $s$ on $J$. Indeed this
is bounded by a constant times the seminorm, by zero extension
to a cyclic group of comparable size, monotonicity from order
one to order $s$ and cancellation of the phase on the cubes.

\subsection{Short cubes and the arithmetic part of the profile}

Assume \eqref{eq:largeprofile}. By \eqref{eq:tiling} and
the maximal inequality as in the proof of
Theorem~\ref{thm:local}, for any fixed sufficiently large $h$ the
mean of the local seminorms on blocks of length $h$ is bounded
below uniformly in $h$ for large $X$. By convexity the same is
true for their $D$th powers. Fix $h$ so large that the cubes with
two vertices within $D_0$ of one another cannot account for this.
Expand the local powers and interchange the finite sums. Along
a subsequence some fixed cube with vertices $v_\epsilon$
separated by more than $D_0$ satisfies
\[
 \left|\frac1X\sum_{n\in J_X}
       \prod_{\epsilon\in\{0,1\}^s}
           \conj^{|\epsilon|} A(n+v_\epsilon)\right|\gg_{\delta,s,C}1 .
\]
Apply Theorem~\ref{thm:main} to these $k2^s$ forms, with the
product of the translated periodic weights and their conjugates.
The parameters for the initial vertex give bounded conductors,
bounded distances and heights $O(X^{k2^s-1})$. These lie in a fixed
box and satisfy the distance test of \eqref{eq:choose}.

For any supplied candidates with this distance test we have
the maximal approximation of $A$ by $M_X$ in
Theorem~\ref{thm:local}. Suppose first that their conductors
are bounded. Take $W$ above all primes in the conductors, the
period, the slopes and the pairwise determinants. As in
\eqref{eq:local}, retaining prime-power values for general $f_j$,
write
\begin{align}
 P(v)&=U(v)T(v),\qquad T(v)=\prod_{W<p\le z}T_p(v),\notag\\
 T_p(v)&=\prod_j g_j(p^{v_p(L_j(v))}),\quad
 \theta_p=\int_{\Z_p}T_p(v)\,dv,\quad a=\prod_{W<p\le z}\theta_p .
 \label{eq:splitlocal}
\end{align}
Here $U$ is the product at primes up to $W$, including $w$.
In particular $|U|\le1$. We claim that
\begin{equation}\label{eq:localdrop}
 \lim_{W\to\infty}\limsup_{X\to\infty}
 \frac1X\sum_{x\in J_X}\sup_{J\in\mathcal J_H(x)}
       \|e^{i\Phi}U(T-a)\|_{U^s(J)}=0 .
\end{equation}

The difficulty is that the steps in a local cube need not range
over all residues of the primes in $T$. Fix $h$ first. We show
\begin{equation}\label{eq:localdropfixed}
 \limsup_{X\to\infty}\frac1X\sum_{x\in J_X}
       \|e^{i\Phi}U(T-a)\|_{U^s(x+[0,h))}^D\ll 1/W+1/h .
\end{equation}
For a cube with fixed vertices $v_\epsilon$ relative to the start,
discard the cases where two are within $D_0$, costing $O(1/h)$.
Expand the centered product for the other cubes. In each term
separate the real integral from the Haar mean in the
\emph{base alone}, up to $o_{h,W}(1)$. Indeed the forms
$L_j(n+v_\epsilon)$ are pairwise nonproportional. The truncations
and phase estimates in Section~\ref{sec:formula} apply to every
subproduct of the local factors, since these steps of the proof
require only polynomially bounded heights and conductors in a
fixed box. The real phase and all the factors at primes up to $W$
are common to every term.

At $p>W$ the difference $T_p-1$ is supported on at most $k$
residue classes. If there are no root collisions between vertices,
the translates of this difference have disjoint supports. Thus in
each subproduct we may multiply the means at cost $O_{s,k}(p^{-2})$,
by expanding about one. With a collision the cost is $O_{s,k}(1/p)$.
A collision between $L_i(n+v_\epsilon)$ and
$L_j(n+v_{\epsilon'})$ requires
\[
  p\mid a_i a_j(v_\epsilon-v_{\epsilon'})+a_j b_i-a_i b_j
           \qquad (\epsilon\ne\epsilon').
\]
The right hand side is nonzero and of size $O(h)$. For each
$p\ll h$ the proportion of cubes satisfying this condition is
$O(1/p+1/h)=O(1/p)$, by fixing all but one step on which the
vertices differ and using the total cube count $\asymp_s h^{s+1}$.
After telescoping the total mean error is $O(\sum_{p>W}p^{-2})$.
The factorized terms cancel by centering. This proves
\eqref{eq:localdropfixed}. Apply \eqref{eq:tiling} after division
by two, use the maximal inequality and send $h$, then $W$, to
infinity to get \eqref{eq:localdrop}.

For the full Haar cube any two vertices are independent, since
their rows have a minor $\pm1$. Two or more differences thus
cost $O_{s,k}(p^{-2})$ immediately, giving
\begin{equation}\label{eq:haartail}
 \|P\|_{U^s(\bZ)}^D=|a|^D\|U\|_{U^s(\bZ)}^D+O_{s,k}(1/W).
\end{equation}
The same expansion with centering at every vertex gives
$\|U(T-a)\|_{U^s(\bZ)}^D\ll_{s,k}1/W$. Indeed, expand the
difference at each vertex first. Replacing the large-prime
readings by their individual means makes the resulting sum
zero, with total error $O_{s,k}(1/W)$.

For fixed $W$, cap valuations up to $W$ at a large fixed level $b$,
replacing $U$ by a bounded periodic function $U_0$ of fixed period
$q$, with $|U_0|\le1$. This costs $O_W(2^{-b})$ in the Haar moment.
On any integer interval of length $m$ the proportion of affected
sites is $O_W(2^{-b}+1/m)$ by counting progressions. A vertex of a
uniform cube has mass $O_s(1/m)$ per integer, so the cost in
the moment is $O_{s,W}(2^{-b}+1/m)$, uniformly in the phase.

\subsection{The real phase at a changing length}

We now have only a periodic weight and a phase of possibly large
height. Write $f(u)=\Phi(Xu)$, $b_h=B_*(h/X)^s$.
For a cube with base $Xu$ and steps $h d_i$, $|d_i|\le1$, its
phase is
\begin{align}
 F(u)&=\sum_\epsilon(-1)^{|\epsilon|}
                 f(u+(h/X)\epsilon\cdot d)\notag\\
 &=(-1)^s(h/X)^s\left(\prod_i d_i\right)
       \int_{[0,1]^s} f^{(s)}(u+(h/X)t\cdot d)\,dt .
       \label{eq:cubephase}
\end{align}
The second expression avoids division of a Taylor remainder by
$(h/X)^s$ when the interval is very short.

If $b_h\le K$ with $K$ fixed, then, uniformly for $|J|=h$,
\begin{equation}\label{eq:localcells}
 \|U_0 e^{i\Phi}\|_{U^s(J)}^D
  = \|U_0\|_{U^s(\bZ)}^D\|e^{i\Phi}\|_{U^s(J^*;\R)}^D
    +O_{s,K}(q/h).
\end{equation}
Translate and scale $J^*$ to the unit interval. The first
derivatives of the cube phase in these coordinates are bounded
in terms of $K$ by \eqref{eq:cubephase} and \eqref{eq:taylor}.
When $B_*=0$ the heights vanish. On each complete cell of side
$q/h$ on the cube polytope, the periodic product averages exactly
and the phase varies by $O_{s,K}(q/h)$. Cells meeting the boundary
cost $O_s(q/h)$ in volume, including the normalization error.

Next suppose $h\to\infty$, $h\le 2X$ and $b_h\to\infty$. We prove
\begin{align}
 \frac1X\sum_{x\in J_X}
       \|U_0e^{i\Phi}\|_{U^s(x+[0,h))}^D&=o(1),\notag\\
 \frac1X\int_X^{2X}
       \|e^{i\Phi}\|_{U^s([x,x+h];\R)}^D\,dx&=o(1).
       \label{eq:localoff}
\end{align}
Fix the relative base $a$ of a cube, so that $Xu=x+a$, and
the steps, with all vertices in the required block relative to
$x$. These constraints are independent of $x$. Discard the steps
for which some two $\epsilon\cdot d$ are within $\eta$, at cost
$O_s(\eta+1/h)$ in the discrete case and $O_s(\eta)$ in the real
case. Average in $x$ for every retained choice.

For any fixed $r\ge1$ the rational function $F^{(r)}/b_h$ has
common denominator
\[
 \prod_{\epsilon,j}
     (u+(h/X)\epsilon\cdot d+\beta_j/X)^r ,
\]
bounded above and bounded away from zero on the range considered.
Its numerator has bounded degree and a coefficient bounded away
from zero for fixed $\eta$. Indeed pass to limits of $d$, of
$h/X$ and of the $k$ normalized moments in \eqref{eq:taylor}.
If $h/X\to\tau>0$, the first expression in \eqref{eq:cubephase}
gives a limit rational function with a pole at each
$-\tau\epsilon\cdot d$ using the limiting $d$. The largest index
with nonzero normalized moment gives the highest pole there, and
different vertices cannot cancel it. If $h/X\to0$, the second
expression gives $(-1)^s\prod_i d_i$ times the limit in
\eqref{eq:taylor} at order $r+s$, again nonzero.
The functions and their derivatives converge on compact
subintervals away from the poles in the positive range of the
arguments. This proves the coefficient bound by compactness.

For integrals we conclude as after \eqref{eq:taylor} by integration
by parts away from short neighborhoods of the zeros at $r=1$,
using also the second derivative bound. This treats the second
line of \eqref{eq:localoff}. For $b_h\le X^{1/2}$ the discrete
sum is treated by partial summation on the progressions of step $q$,
with error $O_s(q(1+b_h)/X)$ after normalization.
For $b_h>X^{1/2}$ choose $r$ at least four larger than the fixed
height exponent. By interpolation on the numerator as in
Section~\ref{sec:formula}, outside a bounded number of intervals of
total length $O_{\eta,r,k,s}(X^{-c'})$ in $u$ for some $c'>0$,
we have $|F^{(r)}|\gg b_hX^{-1/8}$. The exact derivative has
bounded rational degree, so sorting by dyadic sizes needs
$O(\log X)$ intervals. On each progression the derivative in its
index lies in modulus between $N^{-r+1/4}$ and $N^{-1}$ for
$N=X/q$, by the lower bound and \eqref{eq:cubephase}.
Equation~\eqref{eq:vdc} gives a power saving, uniformly in the
retained steps and $a$. Average and then let $\eta\to0$.
This proves \eqref{eq:localoff}.

\subsection{Taking the local supremum}

\begin{proof}[Conclusion of Theorem~\ref{thm:profiles}]
Suppose $b_H\to\infty$ and take
\[
 h=\left\lfloor\max\{\sqrt H,H b_H^{-1/(2s)}\}\right\rfloor .
\]
Then $h\to\infty$, $h/H\to0$ and $b_h\to\infty$.
By \eqref{eq:localoff}, \eqref{eq:tiling} and the maximal inequality,
the mean of the supremum for all lengths at least $H$ tends
to zero both for the periodic model and for the real moment.
For the latter use the integral version of \eqref{eq:tiling},
proved by averaging the position of the partition continuously
and applying the Gowers Cauchy--Schwarz inequality on $\R$.
Each point of $[x,x+1]$ is eligible for $J^*$ with $C$ increased
by two, so we can bound the discrete mean using the real maximal
inequality.

For \eqref{eq:largeprofile} use the parameters obtained from
short cubes. The approximation by $M_X$, \eqref{eq:localdrop}
and capping the valuations give a contradiction if $b_H\to\infty$.
Thus $b_H$ stays bounded on a further subsequence. As in
Section~\ref{sec:necessity} this proves the uniform
\eqref{eq:localheight}. It justifies the missing-candidate
convention since $X^{k-1}(X/H)^s\le X^{k+s-1}$.
For sharpness take the pure twists of Section~\ref{sec:sharp}
with $t_j=\eta c_j X^{k-1}(X/H)^s$, using $c_1=1$ when $k=1$.
Then $b_H=\eta$, so \eqref{eq:cubephase} gives a cube phase
$O_s(\eta)$ on every block of length $H$. Separation at $y_j=X$
again rules out heights of smaller order. Even for $k=1$ and
$H\asymp X$, a positive fixed lower bound on the difference of
the heights suffices for separation.

For the profile with supplied candidates and bounded conductors,
approximate by the periodic model and use \eqref{eq:haartail}.
Both operations cost arbitrarily little in mean supremum, since
on bounded functions the change in the $D$th power of a seminorm
is bounded by a constant times the seminorm of the change.
Fix the period. Equation~\eqref{eq:localcells} gives the claim
simultaneously for all $b_{|J|}\le K$. The remaining cost goes
to zero as $K\to\infty$ after $X\to\infty$. Otherwise choose a
sequence with $K\to\infty$ and take the smallest integer $H'\ge H$
with $b_{H'}>K$ in the allowed range. Apply the preceding
maximal estimate with $H'$ in place of $H$, for both moments.
This proves \eqref{eq:profilelimit} in this case.

Finally, suppose on a subsequence that the largest supplied
conductor tends to infinity. The discrete moments have vanishing
mean supremum. Otherwise the short cubes give bounded conductors,
contradicting separation from the supplied twists. Here on the
common band of large primes the same triangle argument works for
disk values by $|f-\xi|^2\le2(1-\Re(f\overline\xi))$ for
$|\xi|=1$.

The Haar moment of $P$ tends to zero as well. Split $w$ into
residue indicators at all $D$ vertices. In each resulting term
the integrand is a product over primes. All the local integrals
have modulus at most one. If a prime $p\to\infty$
divides a conductor, fix the steps outside the root collisions
modulo $p$, a set of exceptions of measure $O_{s,k}(1/p)$.
Apply the large-prime argument of Lemma~\ref{lem:conductor}
in the base, at the $kD$ forms with distinct roots.
If the maximal exponent at a fixed $p$ tends to infinity,
almost every choice of $p$-adic steps gives distinct roots in
$\Q_p$. For each such choice repeat the fixed-prime translation
in that lemma in the base variable. It uses only boundedness of
the valuation factors, since they are unchanged by translation
on the retained set. The limiting rational function still has
distinct poles and a unit coefficient at one of them.
Use dominated convergence in the steps. This covers the remaining
possibilities after extraction and proves the theorem.
\end{proof}

\subsection{Detection on a progression of bounded step}

To finish Theorem~\ref{thm:gowers}, assume a large global seminorm
and take $H=|J_X|$ in Theorem~\ref{thm:profiles}. Thus we have
bounded conductors and distances, $B_*=O(1)$ and
\begin{equation}\label{eq:gowersmodel}
 \|A-M_X\|_{U^s(J_X)}=o(1).
\end{equation}
Use $W$, $U$, $T_p$, $\theta_p$ and $a$ as in
\eqref{eq:splitlocal} below the statement of
Theorem~\ref{thm:profiles}. Put
$V(n)=a(\prod_j m_j)e^{i\Phi(n)}U(n)$.
We give a direct global estimate with an error bound at fixed
$W$. This form will also be used in several variables.
We claim that for every fixed such $W$,
\begin{align}
 \|M_X-V\|_{U^s(J_X)}^{2^s}&\ll_{k,s} W^{-1}+o_X(1),
                   \label{eq:drop}\\
 X^{-1}\sum_{n\in J_X}(A(n)-V(n))\overline{V(n)}&=o_X(1).
                   \label{eq:projection}
\end{align}

Expand the cube on the left of \eqref{eq:drop}. In each term we
can separate the periodic parts as Haar means in \emph{all} cube
variables, with the same real phase integral. To justify this,
truncate by \eqref{eq:rankin}, also valid with any subset of the
primes up to $z$. Each vertex has density bounded in terms of $s$
relative to the uniform law on $J_X$, and is uniform under Haar.
Thus H\"older controls the errors. After scaling by $X$ the cube
domain is a fixed polytope, and the scaled phase has bounded first
derivatives by $B_*=O(1)$. For a term of period $q=X^{o(1)}$,
partition into cells of side $q/X$. Complete cells average the
periodic term exactly, with phase error $O(q/X)$, and cells
meeting the boundary have total volume $O_s(q/X)$. This gives
normalized error $X^{-1+o(1)}$ per term, including the cube count
normalization.

On $\Z_p^{s+1}$ any two distinct vertices $v+\epsilon\cdot h$
are independent uniform variables, since their two rows have a
minor $\pm1$. Also $T_p-1$ is supported on a set of measure at most
$k/p$. Expanding about one, for every subset $E$ of vertices,
\[
 \int\prod_{\epsilon\in E}
       \conj^{|\epsilon|}T_p(v+\epsilon\cdot h)\,dv\,dh
  =\prod_{\epsilon\in E}\conj^{|\epsilon|}\theta_p+O_{k,s}(p^{-2}).
\]
Indeed every term using two or more differences costs $O_{k,s}(p^{-2})$.
Both full factors have modulus at most one. Telescoping over $p>W$
costs $O_{k,s}(1/W)$. The resulting terms of the expanded difference
cube cancel, proving \eqref{eq:drop}.

For \eqref{eq:projection} the mean of $(M_X-V)\overline V$ is
$o(1)$ by the same separation in one variable and exact Haar
independence between the primes up to $W$ and the rest. In the
mean of $(A-M_X)\overline V$ we may approximate $U$ in mean by
a bounded periodic weight of fixed period, capping all valuations
at the primes up to $W$. Apply \eqref{eq:replace} with this extra
weight on subintervals, then partial summation since $e^{i\Phi}$
has bounded variation by \eqref{eq:taylor}. Let the cap tend to
infinity after $X$. This proves \eqref{eq:projection}.

For $W$ large enough, \eqref{eq:gowersmodel} and \eqref{eq:drop}
imply $\|V\|_{U^s(J_X)}\ge\delta/2$. Bounding all but one factor
by one in the cube shows that
$\|V\|_{U^s(J_X)}^{2^s}\ll_s X^{-1}\sum_{J_X}|V|$. Thus the mean of
$|V|^2$ is bounded below. Equation~\eqref{eq:projection} gives a
large correlation of $A$ with $V$. Cap the valuations in $U$,
separate residue classes and apply partial summation to the phase.
This gives \eqref{eq:periodic}. The subsequence argument proves
uniformity as in Section~\ref{sec:necessity}. Finally the asserted
approximation when \eqref{eq:choose} holds is given directly by
Theorem~\ref{thm:local}. If a candidate is missing, the inverse
assertion just proved forces $\|A\|_{U^s(J_X)}=o(1)$.
This completes Theorem~\ref{thm:gowers}.

\subsection{Polynomial twists}

Use $e(t)=\exp(2\pi i t)$ and let $\|t\|_{\R/\Z}$ denote the
distance to the nearest integer.

\begin{cor}\label{cor:poly}
Let $Q(n)=\sum_{j=0}^d\gamma_j n^j$ be real of fixed degree at
most $d\ge1$, with arbitrary coefficients depending on $X$. If
\[
 \left|X^{-1}\sum_{n\in I\cap\Z} A(n)e(Q(n))\right|\ge\delta ,
\]
then \eqref{eq:sim} and \eqref{eq:periodic} hold. Moreover for some
positive integer $r\le K$,
\begin{equation}\label{eq:rational}
 \|r\gamma_j\|_{\R/\Z}\le K X^{-j}\qquad (1\le j\le d).
\end{equation}
The constants may also depend on $d$.
\end{cor}

For the two-point problem with a fixed shift, the simultaneous
rational approximation conclusion and quantitative estimates are in
\cite[Theorem 1]{WP}. See also their Theorem 2 for affine forms.
For fixed functions this supplies the qualitative localization in
\cite[Candidate Theorem 1.1]{PPh}. The corollary above gives it
for every fixed number of forms. For prefixes, discard an arbitrarily
small initial proportion and select a dyadic piece with a large
normalized sum. Hence the progression equivalence and the formula
for rational profiles in \cite[Lemma 2.1 and Theorem 2.2]{PPh}
apply to such fixed products.

\begin{proof}
For any $D:J_X\to\C$ we have
\[
 \left|X^{-1}\sum_{n\in I\cap\Z} D(n)e(Q(n))\right|
       \ll_d \|D\|_{U^{d+2}(J_X)} .
\]
Extend the function by zero to a cyclic group of order
$\lceil 20(d+2)X\rceil$. Use normalized Fourier coefficients.
The $\ell^{4/3}$ norm of the coefficients of the interval indicator
is bounded, by the geometric series estimate. The $\ell^4$ norm of
the Fourier coefficients of $D e(Q)$ is its $U^2$ norm, bounded by
its $U^{d+2}$ norm. In the latter the phase disappears, since cubes
in the support do not wrap and the iterated difference vanishes.
The ratio of group and interval normalizations is bounded in
terms of $d$.

Theorem~\ref{thm:gowers} now applies. Moreover
\eqref{eq:gowersmodel} and \eqref{eq:drop} permit the replacement of
$A$ by $V$ at a cost less than $\delta/2$, for large fixed $W$
and order $s=d+2$. Cap the valuations, separate the resulting
periodic weight into rational frequencies of bounded denominator
and remove the phase of bounded variation by partial summation.
This leaves a sum of $e(Q(n)+tn)$ of modulus $\gg X$ on a
subinterval of $J_X$ with $t$ rational of bounded denominator.

We include the fixed-threshold Weyl argument for \eqref{eq:rational}.
Absorb $tn$ into the polynomial, restoring it at the end by multiplying
denominators. Degree one follows from the geometric series.
For $d\ge2$ square the modulus of the sum. For $\gg X$ positive
steps $h\le X$ the sum for $Q(n+h)-Q(n)$ on the overlap has modulus
$\gg X$. By induction and pigeonholing, some bounded positive integer
$b$ satisfies $\|bdh\gamma_d\|_{\R/\Z}\le C X^{1-d}$ for $\gg X$
of these steps. Two steps have a bounded positive difference $a$.
Write $abd\gamma_d=\ell+\theta$, $\ell\in\Z$,
$|\theta|\le 2CX^{1-d}$. On the retained steps,
$\|h\theta\|_{\R/\Z}\le aCX^{1-d}$ and $|h\theta|=O(1)$.
A fixed integer therefore approximates $h\theta$ to this precision
for $\gg X$ steps. Subtract the extreme two to obtain
$|\theta|\ll X^{-d}$. The degree-$d$ term in the exponential is a
product of a periodic phase of bounded period and one of bounded
variation. Remove these as above and apply induction to the remaining
polynomial, then multiply the bounded denominators. This gives
\eqref{eq:rational}.
\end{proof}

\subsection{The maximum over local polynomial phases}

The two factors in \eqref{eq:profile} have a counterpart for the
maximum itself. In \cite[Theorems 2.2 and 2.3]{PPh}, a rational
phase and a polynomial on the unit interval describe the limiting
maximum for certain fixed sequences. Here both optimizations can
be made separately at each scale. For $d\ge0$ use polynomials of
degree at most $d$ in
\begin{align*}
 D_d(A,J)&=\sup_{Q\in\R[t]}
 \left|\frac1{|J|}\sum_{n\in J}A(n)e(Q(n))\right|,\\
 R_d(P)&=\sup_{R\in\Q[t]}
       \left|\int_{\bZ}P(v)e(R(v))\,dv\right|,\\
 I_d(\Phi,J^*)&=\sup_{Q\in\R[t]}
 \left|\frac1{|J|}\int_{J^*}e^{i\Phi(u)}e(Q(u))\,du\right|.
\end{align*}
For the middle expression use the periodic phase of the rational
polynomial on the integers, extended to $\bZ$ by reduction modulo
a common denominator.

\begin{cor}\label{cor:localpoly}
Use the hypotheses and choices for the profile in
Theorem~\ref{thm:profiles}, with $s=d+1$. Then
\[
 \frac1X\sum_{x\in J_X}\sup_{J\in\mathcal J_H(x)}
 \left|D_d(A,J)-\left|\prod_jm_j\right|R_d(P)I_d(\Phi,J^*)\right|=o(1),
\]
with zero for the product if a candidate is missing.
\end{cor}

\begin{proof}
Each maximum is bounded by a constant times the corresponding
$U^s$ seminorm. For the real interval use zero extension to a
circle of circumference $10(s+1)|J|$ as in the integer argument.
On $\bZ$ the phase cancels on the cubes by reduction to a finite
quotient. The bound also controls changes of the amplitude, using
the same tests for the two functions. Thus the missing-candidate
and unbounded-conductor cases follow as in
Theorem~\ref{thm:profiles}. For bounded conductors we may again use
\eqref{eq:localdrop} and the centered Haar estimate following
\eqref{eq:haartail}, and cap valuations. It suffices to treat a
periodic weight $U_0$ with period $q$ fixed. The range of large
$b_{|J|}$ contributes arbitrarily little in mean supremum by the
two estimates of \eqref{eq:localoff} and the reduction to shorter
blocks in the proof of Theorem~\ref{thm:profiles}.

Let $m=|J|$, $a_0=\min J$ and $b_m\le K$. Write $T$ for the
Taylor polynomial of $\Phi$ at $a_0$ of degree $d$. Both real
polynomial optimizations, on the integers and on $J^*$, can
absorb $T/(2\pi)$. Put
\[
 F(u)=\exp\big(i(\Phi(a_0+mu)-T(a_0+mu))\big),\qquad 0\le u\le1 .
\]
This family is bounded in Lipschitz norm in terms of $K,s$ by
\eqref{eq:taylor} at order $d+1$. The discrete problem now asks
for the maximum modulus of
\begin{equation}\label{eq:polybasic}
 \frac1m\sum_{0\le j<m} U_0(a_0+j) F(j/m)e(Q(j)).
\end{equation}
For a lower bound take near optimizers $R$ for $U_0$ and $V$ for
$F$ on the unit interval. At any fixed accuracy both can be taken
from fixed finite lists. Indeed the families of amplitudes are
precompact in supremum norm, and every objective and its supremum
are $1$-Lipschitz in the amplitude. Use a finite net and choose one
polynomial for each net element. Take
$Q(j)=R(a_0+j)+V(j/m)$. Riemann sums in residue classes give the
product of the two objectives up to $o(1)$, uniformly over the lists.

For the upper bound suppose the modulus of \eqref{eq:polybasic}
is at least $\delta>0$. Expand the periodic factor into rational
frequencies and use partial summation to remove $F$. This gives
a pure polynomial sum of modulus $\gg_{\delta,q,K,s}m$ on an
interval in $[0,m)$. For $d\ge1$ the Weyl argument just proved,
with the rational frequency restored, gives up to a constant
phase
\[
 Q(j)=R(j)+V(j/m)\pmod1
\]
with a bounded common denominator for $R$ and bounded coefficients
for $V$. The assertion for $d=0$ is immediate. The Riemann sums
are again uniform. The rational factor now uses $R(v-a_0)$,
still a polynomial of bounded denominator, and the real factor
uses $V$. This gives the desired upper bound on the modulus.
Smaller values cost at most $\delta$, which may tend to zero.
\end{proof}

\section{One threshold with no restriction on its rate}\label{sec:slow}

We show why the first site in Theorem~\ref{thm:rough} can be
treated quite differently from the others, even with general
multiplicative functions. We number it $0$ in this section and
keep a total of $k$ sites. Replace the lower cutoff in
\eqref{eq:range} by
\begin{equation}\label{eq:freerange}
 y_0\to\infty,\quad y_0\le X,\qquad
 \exp(L^\alpha)\le y_j\le X\quad (1\le j<k).
\end{equation}
In \eqref{eq:scalar} use the site-dependent cutoffs
\[
 z_0=\exp((\log y_0)^{1/3}),\qquad z_j=\exp(L^{\alpha/3})\quad(j>0).
\]

\begin{thm}\label{thm:free}
Under \eqref{eq:freerange}, a lower bound $\delta>0$ for
$\|A\|_{U^s(J_X)}$, at any fixed $s\ge1$, implies
\eqref{eq:sim} with bounded conductors and \eqref{eq:periodic}.
The same is true under the hypothesis of Corollary~\ref{cor:poly},
and \eqref{eq:rational} still holds. The constants are uniform for
$X$ and $y_0$ sufficiently large. With \emph{any} choice of bounded
conductors and parameters satisfying both bounds in \eqref{eq:sim}
for fixed $K$, the resulting model in \eqref{eq:AM} satisfies
\begin{equation}\label{eq:freemodel}
 \|A-M_X\|_{U^r(J_X)}=o(1)
\end{equation}
for every fixed $r$, and \eqref{eq:formula} holds. For $k=1$ all
these assertions hold unconditionally.
\end{thm}

In particular the ordinary inverse theorem holds in this range.
The two simultaneous bounds matter. At a slowly growing $y_0$
we cannot use the separation of twists at arbitrary polynomial
heights on the primes up to $y_0$. We first recover the frequencies
at the other sites. Their sum specifies the modulation to remove
before applying a one-site theorem at bounded height.

\subsection{Two uses of K\'atai's criterion}

Say that $D_X:\N\to\D$ satisfies the fixed-prime rule if for each
fixed prime $p$, for all sufficiently large $X$,
\begin{equation}\label{eq:fixedprime}
 D_X(pn)=\omega_X(p)D_X(n)\quad(p\nmid n),\qquad |\omega_X(p)|\le1 .
\end{equation}
Every $F_j$ has this property, as does any twist by an Archimedean
character. Differences of two arrays with the same multipliers
inherit the rule after division by two.

If $|b|\le1$ is supported on $[1,N]$, $N\asymp X$, and
$|\sum D_X(u)b(u)|\gg N$, then for two distinct bounded primes $p,q$
\begin{equation}\label{eq:basekata}
 \left|\sum_{u\ge1} b(pu)\overline{b(qu)}\right|\gg N .
\end{equation}
They may be required to lie in any fixed set of primes of divergent
reciprocal sum. Indeed, take a fixed finite subset $\mathcal P$
with $V=\sum_{p\in\mathcal P}1/p$ large. Inserting the weight
$\sum_{\mathcal P}\ind_{p\mid u}$ in place of $V$ costs at most
$N(\sqrt V+o(1))$ by the second moment. By \eqref{eq:fixedprime}
the resulting sum is
\[
 \sum_{u\le N}D_X(u)\sum_{p\in\mathcal P}\omega_X(p)b(pu)
             +O\left(N\sum_{p\in\mathcal P}p^{-2}\right).
\]
Its modulus is $\gg NV$. Apply Cauchy--Schwarz in $u$.
The diagonal of the second moment of the inner sum costs at most
$NV$, proving \eqref{eq:basekata} for $V$ large enough.
The finite prime list and the lower bound depend only on the
given set of primes and the original lower bound.

\begin{lem}\label{lem:katacube}
Let $G$ be disk-valued and supported in $J_X$.
If $\|D_X(L_0(n))G(n)\|_{U^s(J_X)}\ge\delta$, define
\[
 n_p(x)=px+(p-1)\beta_0,\qquad
 G_{p,q}(x)=G(n_p(x))\overline{G(n_q(x))}.
\]
There are distinct bounded primes $p,q\equiv1\bmod a_0$, above
any prescribed fixed bound, such that $G_{p,q}$ has seminorm
bounded below in order $r=2(2^s-1)$ on an interval
$J'=[cX,CX]\cap\Z$ containing its support, for fixed $0<c<C$.
\end{lem}
\begin{proof}
Put $A_0(n)=D_X(L_0(n))G(n)$ on $J_X$ and zero elsewhere.
Write $\mathcal T_s(A_0)(n)$ for the sum over integer steps of
the cube product with initial vertex omitted and the usual
conjugations, divided by $(3X)^s$. For $n\in J_X$ this has modulus
at most one by the support of the single-step vertices. Expanding
the seminorm gives a large correlation with
\[
 b(u)=\ind_{u\in L_0(J_X)}G(n)\mathcal T_s(A_0)(n),\qquad
 n=(u-b_0)/a_0,
\]
extended by zero. Apply \eqref{eq:basekata} with the stated prime
restriction, using the divergence of the reciprocal sum in the
class $1\bmod a_0$. On its support $u=L_0(x)$ and the two
starting points are $n_p(x),n_q(x)$. The finite prime list permits
fixed $c,C$ as claimed.

Form $G_{p,q}$ on the integers first, and extend its restriction
to $J'$ by zero. This keeps only the common support and rules
out additional preimages under modular multiplication.
Expand both sums over steps in \eqref{eq:basekata} in a prime
field of size $\asymp X$, chosen sufficiently large after the
prime list has been fixed. With zero extensions and centered
representatives there is no wraparound because the starting points are
in $J_X$ and the single-step vertices determine steps of modulus
at most $X$. Choose the field also large enough for the final cubes
on $J'$. The normalization changes by bounded factors. Besides
$G_{p,q}(x)$ the forms are
\[
 n_p(x)+\epsilon\cdot h,\qquad n_q(x)+\epsilon\cdot h',
                   \qquad 0\ne\epsilon\in\{0,1\}^s .
\]
None of their linear parts is proportional to $x$. Eliminate them
by $r$ applications of Cauchy--Schwarz in directions increasing $x$
by one and annihilating the form being removed, as in the proof
of \eqref{eq:second}. This proves the lemma.
\end{proof}

\subsection{The unconditional one-site result}

We need a special case of the argument of Frantzikinakis and Host
\cite{FH}. We give the reduction for the weaker hypothesis
\eqref{eq:fixedprime}.

\begin{lem}\label{lem:fhdisk}
If $D_X$ satisfies \eqref{eq:fixedprime} and a fixed Gowers
seminorm on $J=[cX,CX]\cap\Z$ is bounded below, there is a
subinterval of $J$ and a residue class of bounded modulus on
which the sum of $D_X$ has modulus $\gg X$.
\end{lem}
\begin{proof}
Suppose all such sums are $o(X)$ at each fixed modulus on a
counterexample sequence. By the inverse theorem \cite[Conjecture 1.2
and Theorem 1.3]{GTZ}, enlarging the order to at least four if
necessary, we have correlation $\gg X$ with a bounded Lipschitz
observable of a polynomial orbit on a fixed nilmanifold $G/\Gamma$
after extraction. We may use connected simply connected $G$.
Translate the polynomial to the original variable and take
$N\asymp X$ with $J\subset[1,N]$. Subtract the integral of the
observable since the constant term contributes $o(X)$.

In the proof of \cite[Theorem 6.1]{FH}, the multiplicativity
assumption on the disk-valued multiplier is used in their
Section 7.4 to pass from (7.3) to (7.4) by their Lemma 3.1.
The preceding reductions use only boundedness for this multiplier.
Equation \eqref{eq:basekata} supplies the very same conclusion
under \eqref{eq:fixedprime}, and after (7.4) the multiplier no
longer occurs. This applies also with the progression cutoff in
their (6.1). Consequently the orbit is not totally equidistributed
at some fixed positive threshold. By \cite[Theorem 5.2]{FH} there
is a nontrivial horizontal character of bounded size whose
composition with the polynomial $g$ has bounded $C^\infty[N]$ norm.

Here are details of the dimension reduction. After extraction
write the character as $l\eta$ modulo one with $l$ a fixed positive
integer and $\eta:G\to\R$ a homomorphism mapping $\Gamma$ onto
$\Z$. In binomial coordinates split
$\eta(g(n))=u(n)+v(n)$, where the coefficients of $u$ of positive
order $j$ are $O(N^{-j})$, its constant term is bounded, and the
coefficients of $v$ lie in $l^{-1}\Z$. With $a\in\Gamma$ satisfying
$\eta(a)=1$ write
\[
 g(n)=a^{u(n)}g_0(n)a^{v(n)},\qquad g_0(n)\in G_0=\ker\eta .
\]
The kernel is a connected normal rational subgroup of smaller
dimension. The coefficients in logarithmic coordinates of $g_0$
are polynomials of bounded degree by the finite
Baker--Campbell--Hausdorff formula. One can use the lower central
series of $G_0$ with each level repeated a bounded number $D$ of
times, at least the coordinate degrees. Indeed weight-$i$ coordinates
then have allowed degree $iD$, and bracketing adds weights.

On each of boundedly many fixed residue classes $v(n)$ modulo one
is a constant $b/l$, $0\le b<l$, by taking a modulus divisible by
$l$ times the factorial of the degree. On that class the orbit is
\[
 a^{u(n)+b/l}(a^{-b/l}g_0(n)a^{b/l})\Gamma .
\]
The conjugate still takes values in $G_0$. Freeze the left
translation on boundedly many intervals to any fixed precision,
using the $O(1/N)$ variation per step and compactness of the
translation parameters. The restricted observable on
$G_0/(G_0\cap\Gamma)$ has bounded Lipschitz norm. Some interval
and class retain a correlation $\gg X$. Repeat, intersecting
progressions and intervals each time. In dimension zero this
contradicts the assumed bounds. This proves the lemma.
\end{proof}

We record two simple conventions in using this lemma. Multiplication
by a bounded periodic factor of fixed period and a bounded factor of
bounded variation preserves vanishing at all fixed Gowers orders.
For order $r$ it suffices to have vanishing in order $\max(2,r)$.
Indeed on a cyclic group of sufficiently large comparable size an
interval indicator can be approximated in normalized $L^1$ to fixed
accuracy by a trigonometric polynomial of bounded degree, by
convolution with a Fej\'er kernel. A translation of length $h$ changes
the indicator by $O(|h|/X)$ in that norm. Use partial summation for
bounded variation and round the finitely many rational frequencies
of the periodic weight to the nearest group frequencies, retaining
an additional factor of bounded variation. Multiplication by group
characters preserves Gowers norms of order at least two. Errors in
mean modulus of bounded functions cost little by keeping one vertex
in the normalized cube sum. The same argument applies to weights
approximable in mean to any fixed precision by these products.
Also, pulling a function back by $n\mapsto L_0(n)$ preserves
vanishing on the corresponding intervals. First restrict to the
progression $L_0(J_X)$ in an interval $[cX,CX]$ by the rule just
proved. Cubes in this progression correspond bijectively to cubes in
$J_X$, since each step is a multiple of $a_0$. The normalizations
are comparable.

\begin{prop}\label{prop:single}
Let $2\le y\le X$, $y\to\infty$ arbitrarily, and
$F(n)=f(S_y(n))B(R_y(n))$. A fixed Gowers seminorm of $F$ bounded
below on $[cX,CX]$ forces a primitive character $\chi$ of bounded
conductor and $\tau=O(1)$ with
$\cD(f,\chi n^{i\tau};y)^2=O(1)$.
For every such choice, with $z=\exp((\log y)^{1/3})$ and
\eqref{eq:scalar} at this site,
\begin{equation}\label{eq:single}
 \|F(n)-m n^{i\tau}P(n)\|_{U^r([cX,CX])}=o(1)
\end{equation}
for every fixed $r$. Both assertions are unconditional.
\end{prop}

\begin{proof}
Lemma~\ref{lem:fhdisk} gives a large sum in a fixed class, after
extraction. Separate the part $d$ supported on primes dividing the
modulus, capping its valuations at a large fixed level with
arbitrarily small loss in normalized modulus. For at least one such
$d$, write $n=du$ with $u$ coprime to the modulus. Then
$F(du)=f(d)F(u)$ eventually. Expand the condition on $u$ in
characters and take a difference of prefixes. Some prefix of
length $X'\asymp X$ has mean of $F\psi$ bounded away from zero in
modulus for a fixed character $\psi$. Retain \eqref{eq:central} with
$X'$ in place of $X$. Its proof needs only $y\to\infty$ and
$y\ll X'$. Since the reciprocal mass retained is bounded, some
inner mean of $f\psi\ind_{S_y(n)=n}$ at length at least $y^{c_1}$ is
bounded away from zero in modulus. Use \eqref{eq:halasz} with fixed
large horizon, extend to $y$ at bounded cost and induce
$\overline\psi$ from a primitive $\chi$. This proves necessity.

For the approximation, the difference in \eqref{eq:single} divided
by two satisfies \eqref{eq:fixedprime}. It suffices to show
cancellation on every fixed progression cut by an interval.
Write $Y=\log y$, $H(n)=\chi^*(n)n^{i\tau}$,
$g=f\overline H$, $G_0=(B/H)\circ R_y$, and
\[
 G=F/H=G_1G_2,\qquad
 G_1=g(S_z),\quad G_2=g(S_y/S_z)G_0,\qquad m=\cM_X(G_2).
\]
We give the estimates with $Y$ as scale to avoid losses depending
on $\log X/Y$.

For $\log u,\log u'\ge3Y^{2/3}$,
$l=|\log(u/u')|\le Y^{2/3}$, we have
\begin{equation}\label{eq:slowY}
 |\cM_u(G_0)-\cM_{u'}(G_0)|
  \ll (1+l)\log(2Y)/Y+Y^{-8}.
\end{equation}
Use the proof of \eqref{eq:slow}, now summing the Rankin tail
over rough $d>1$ in unit logarithmic bins. The reciprocal mass per
bin is $O(1/Y)$. For $\log(u/d)>10Y\log Y$ the tail is thus
$\ll\sum_{j>10Y\log Y-1}e^{-j/Y}=O(Y^{-9})$, with $d=1$ handled
separately. The remaining bins have mass $O(\log(2Y))$.
The change of the smooth density and the endpoint errors follow
from \eqref{eq:ie} just as before.

Write $g_E$ for the multiplicative function retaining the values
of $g$ on prime powers with base in $E\subset[2,y]$, and one on
the others, and $h_E=g_E*\mu$. By the argument for
\eqref{eq:convolution}, with $|h_E(p^j)|\le2$ for $j>1$,
\[
 \sum_d |h_E(d)|/d\le Y^{o(1)},\qquad
 \sum_{d\le v}|h_E(d)|\ll \frac{v}{\log v}\,Y^{o(1)}
                  \quad(v\ge X^{1/3}).
\]
Indeed $\sum_{p\le y}|1-g(p)|/p=O(\sqrt{\log(2Y)})$.
In $G_2=h_{(z,y]}*G_0$, compare the means at $u,X$ with
$|\log(u/X)|\le2Y^{1/2}$. The range
$d>\min(u,X)e^{-4Y^{2/3}}$ costs $O(Y^{-1/3+o(1)})$ by the second
bound on bins, since $\log X\ge Y$. The other terms use
\eqref{eq:slowY}. This gives $\cM_u(G_2)=m+O(Y^{-1/4})$.

For any fixed nonprincipal character $\psi$ we also have
$\cM_u(G_2\psi)=O_\psi(Y^{-\kappa})$ for some absolute $\kappa>0$.
Group by $d=R_y(n)$ as in \eqref{eq:group}. The range
$\log(u/d)<Y^{9/10}$ costs $O(Y^{-1/10})$, and that above
$10Y\log Y$ is negligible by the preceding bin estimate.
On the remaining range of mass $O(\log(2Y))$, use \eqref{eq:halasz}
on $\ind_{S_y(n)=n} g_{(z,y]}(n)\psi(n)$ with $T=Y^{1/20}$.
At primes $\exp(Y^{1/4})<p\le z$ the function is $\psi(p)$.
Their reciprocal mass is $(1/12)\log Y+o(1)$ whereas
$\sum\psi(p)p^{it}/p=o(1)$ there for $|t|\le2T$, by the prime
number theorem in fixed progressions with its classical error
and partial summation. The primes are within the inner length.
This gives a squared distance $\gg\log Y$, as required.
For principal characters and nonunit classes use inclusion-exclusion
and extraction of the gcd. Multiplication by any fixed divisor of
the modulus leaves $G_2$ invariant eventually. Thus on each fixed
residue class we get the density times $m$, to
$O(Y^{-\kappa})$, decreasing $\kappa$ if necessary and taking
$|\log(u/X)|\le 3Y^{1/2}/2$ to allow the fixed divisors.

Finally $G-mG_1=h_{[2,z]}*(G_2-m)$. Truncate the divisors at
$\exp(Y^{1/2}/3)$ as for \eqref{eq:residmean}, at reciprocal cost
$\ll Y^{O(1)}\exp(-Y^{1/6}/3)$. For each retained divisor the class
condition on the quotient is either empty or a single class modulo
a divisor of the original modulus. The mean estimates just proved
absorb the weight $Y^{o(1)}$ of these divisors. We have cancellation
on fixed progressions between endpoints comparable to $X$.
It persists after multiplication by $H$ by capping the valuations
at the conductor primes and using bounded variation of $n^{i\tau}$.
Lemma~\ref{lem:fhdisk} proves \eqref{eq:single}.
\end{proof}

\subsection{Which frequency to remove}

We prove Theorem~\ref{thm:free} for $k\ge2$.
For $k=1$ the preceding proposition and the rules for subprogressions
give the needed parameters and approximation directly. The final
projection argument below applies also to that case.

Assume $\|A\|_{U^s(J_X)}\ge\delta$. Use
Lemma~\ref{lem:katacube} with $D_X=F_0$ and
$G=\ind_{J_X}w\prod_{j>0}F_j(L_j)$. Under $n_p$ the normalized
intercepts of the forms at $j>0$ become
\begin{equation}\label{eq:doubleroot}
 \beta_{j,p}=\beta_0+(\beta_j-\beta_0)/p .
\end{equation}
The two lists for $p,q$ have no collisions if the primes are larger
than all numerators and denominators in lowest terms of the nonzero
ratios $(\beta_i-\beta_0)/(\beta_j-\beta_0)$ for $i,j>0$.
Choose them in this range. After extraction they are fixed.
The common interval where $n_p(x),n_q(x)\in J_X$ must have length
$\asymp X$ by the large norm. Its endpoints are within $O(1)$
of fixed multiples of $X$, and changing them by $O(1)$ affects
normalized cube sums by $O(1/X)$. Theorem~\ref{thm:gowers} applies
on that interval to the $2(k-1)$ forms.

At each site $j>0$ the two candidates, after undoing the
conjugation of the second, have the same primitive character and
heights less than one apart by Section~\ref{sec:subtraction}.
Indeed the heights are $O(X^{2k-3})$ and distances are bounded.
Use $t_j$ from the first candidate and $-t_j$ at the conjugate
occurrence in the \emph{moment bounds}, at cost $O(1)$.
Only the original distance at $t_j$ is retained. Subtracting
$\beta_0$ from every normalized intercept preserves the moment
bounds by the binomial theorem. Thus, for $1\le l\le k-1$,
\[
 (p^{-l}-q^{-l})\sum_{j>0}(\beta_j-\beta_0)^l t_j=O(X^l).
\]
Since $p,q$ are fixed and different, putting
$t_*=-\sum_{j>0}t_j$ at the missing site gives all the moment
bounds of \eqref{eq:sim}. Vandermonde bounds all the heights by
$O(X^{k-1})$. In particular the phase
\[
 \Phi_*(n)=t_*\log L_0(n)+\sum_{j>0}t_j\log L_j(n)
\]
has bounded derivative in $n/X$ by \eqref{eq:taylor}.

\subsection{Two replacements with one free factor}

First, each factor $F_j(L_j)$, $j>0$, may be replaced by
$m_j P_j(L_j)L_j^{it_j}$ in the presence of the free factor
$F_0(L_0)$, with error $o(1)$ in every fixed global Gowers norm.
In fact this holds for the replacement of a single site having
bounded distance, bounded conductor and polynomial height, with
\emph{all} the other thresholds merely tending to infinity.

For completely multiplicative phases at the small primes,
the difference is twice the residue of Lemma~\ref{lem:subtract}.
In any mixed product at fixed, sufficiently separated translates
of the error, distinguish just one occurrence of this residue.
All the other factors, even translated residues and factors at
arbitrarily slowly growing thresholds, have exact phase dilations by
fixed integers. All forms are nonproportional if the shifts are
separated by more than $\max_{i,j}|\beta_i-\beta_j|$.
Proposition~\ref{prop:sampling} gives \eqref{eq:separated}, so the
proof of Theorem~\ref{thm:local} applies.

For disk-valued multiplicative functions use the randomization in
Section~\ref{sec:formula}, putting the primes up to a fixed bound
into the periodic weight after capping valuations. Only the site
being replaced needs a candidate. Its random distance squared
satisfies the required threshold with probability $1-o(1)$.
The original array and model are recovered in expectation, with
the mean errors from large squares and high valuations already
estimated there. For \eqref{eq:separated} one can take independent
draws at each translate. There is still a distinguished residue
in every product, with phases at all other sites. For each fixed
number of translates let the valuation cap and then the prime
bound tend to infinity. This proves \eqref{eq:separated} and hence
the first replacement, including the local estimates. Telescoping
gives the replacement at all the sites $j>0$.

For the second replacement write
$D(u)=F_0(u)u^{-it_*}$. The resulting product is
\begin{equation}\label{eq:doubletail}
 D(L_0(n))e^{i\Phi_*(n)}
      \left(\prod_{j>0}m_j\right) U_W(n)T_W(n).
\end{equation}
Here $U_W$ is the part of $w\prod_{j>0}P_j(L_j)$ at primes up to $W$,
including $w$, and $T_W$ the rest, as in the proof of \eqref{eq:drop}.
Take $W$ above the primes of the period, conductors, slopes and
determinants, and put $a_W=\int_{\bZ}T_W$. We claim that $T_W$
can be replaced by $a_W$ with an error tending to zero in each
fixed Gowers norm, first as $X\to\infty$ then as $W\to\infty$.
This holds for \emph{any} $D$ satisfying \eqref{eq:fixedprime}.

Otherwise for arbitrarily large fixed $W$ there are arbitrarily
large $X$ giving a common positive lower bound. Apply
Lemma~\ref{lem:katacube} to the difference, with
\[
 G=\tfrac12\ind_{J_X}e^{i\Phi_*}\left(\prod_{j>0}m_j\right)U_W(T_W-a_W) .
\]
The factor $1/2$ ensures $|G|\le1$ and costs only a constant.
The possible prime pairs come from one finite list independently
of $W$, with no collisions in \eqref{eq:doubleroot}. Expand the
resulting Gowers power for $G_{p,q}$. As in \eqref{eq:drop},
separate the real integral from the Haar averages in all cube
variables. The scaled derivatives are bounded and the forms and
dimensions fixed. For sufficiently large $W$, at a prime $\ell>W$
all the roots of the two lists at a single vertex are distinct
modulo $\ell$, since $p,q$ range over a fixed finite set. Hence
two different readings at that vertex have disjoint exceptional
sets where their local factors differ from one. At two different
vertices the two vertex variables are independent under Haar by
the unit minor. Expanding about one gives factorization of all
subproducts of the large-prime readings up to $O_{k,r}(\ell^{-2})$
in any fixed cube order $r$. After telescoping and centering, the
Gowers power is $O_{k,r}(1/W)+o_{X;W,p,q}(1)$, a contradiction.
This proves the claim without any information on the frequencies
of $D$.

\subsection{Finishing the inverse theorem}

Choose $W$ large and fixed. By the two replacements
\eqref{eq:doubletail} with $a_W$ in place of $T_W$ still has large
seminorm. The factor $U_W$ is approximable by periodic weights
by capping valuations, and the remaining phase has bounded
variation. The two rules following Lemma~\ref{lem:fhdisk} give
a large seminorm of $D$ of order $\max(s,2)$ on an interval
$[cX,CX]$ containing $L_0(J_X)$. Apply Proposition~\ref{prop:single}
to $D$, twisting both $f_0$ and $B_0$ by $u^{-it_*}$.
It supplies a character $\chi_0$ and a bounded $\tau$ with
$\cD(f_0,\chi_0 n^{i(t_*+\tau)};y_0)^2=O(1)$. Take $t_0=t_*+\tau$,
which preserves all the moment bounds.

Conversely, take any system satisfying the stated bounds. The two
replacements hold with $t_0$ in place of $t_*$, since bounded scaled
derivatives of the full phase still follow from \eqref{eq:taylor}.
After the first replacement the error compared to the full model
is twice \eqref{eq:doubletail} with
\[
 D(u)=\tfrac12\left(F_0(u)u^{-it_0}-m_0 P_0(u)\right).
\]
It satisfies \eqref{eq:fixedprime} and has small global norms
of all fixed orders by \eqref{eq:single} at residual height zero.
After the second replacement, the remaining weights are again
approximable by periodic factors times a phase of bounded
variation. The rules following Lemma~\ref{lem:fhdisk} give
vanishing for fixed $W$. Let $W\to\infty$ to prove
\eqref{eq:freemodel}. The truncations and real integral of
Section~\ref{sec:formula} apply since all $\log z_j\le L^{1/3}$,
giving \eqref{eq:formula}.

For detection, apply \eqref{eq:drop} and \eqref{eq:projection}
to the full model. In their proof a prime beyond $W$ uses just
the readings for which $p\le z_j$, with the same bound $k/p$
for the exceptional measure. For the pairing of $A-M_X$ with
$\overline V$ use \eqref{eq:freemodel} at order two and the rule
for periodic factors and bounded variation. This gives
\eqref{eq:periodic} and the proof of Corollary~\ref{cor:poly}
also applies. For $k=1$ the projection uses only the bounded
height case, with no GRH input. This completes
Theorem~\ref{thm:free}.

In particular, for supplied parameters satisfying \eqref{eq:sim}
and the conductor bound, the factorization in
Corollary~\ref{cor:localpoly} holds on $J_X$ itself with these
site-dependent cutoffs. Indeed use \eqref{eq:freemodel},
\eqref{eq:drop} and the centered Haar estimate, with $B_*=O(1)$,
then the argument for the bounded regime of \eqref{eq:polybasic}.

\subsection{What persists locally}

The whole replacement \eqref{eq:freemodel} can fail on short
intervals. Already for one site, take $F(n)=R_y(n)^{it}$,
$y=\log X$, and $t$ as in Section~\ref{sec:observation}.
For the trivial character and height zero the model is $o(1)$,
whereas $F(n)=n^{it}+o(1)$ in mean modulus. Since the phase
varies by $o(1)$ on every interval of length $\lfloor\log X\rfloor$,
averaging the errors over starts shows that the modulus of the local
mean of the difference tends to one in probability.

There is a stronger statement when one site has no bounded-distance
approximation. Here all other thresholds are unrestricted except for
divergence.
\begin{cor}\label{cor:neighbors}
Suppose $\exp(L^\alpha)\le y_1\le X$ and, for every fixed $C\ge1$,
\begin{equation}\label{eq:centralstrong}
 \inf_{\substack{\chi\ {\rm primitive},\ \operatorname{cond}\chi\le C\\
                  |t|\le X^C}}
      \cD(f_1,\chi n^{it};y_1)^2\longrightarrow\infty.
\end{equation}
Let all other $y_j\le X$ tend to infinity at any rates.
Then \eqref{eq:localclaim} holds with $V_X=A$. In particular
this applies when $f_1$ is fixed, \eqref{eq:strong} holds and
$y_1\ge X^\rho$ for a fixed $\rho>0$.
\end{cor}
\begin{proof}
First take completely multiplicative phases at small primes.
By Theorem~\ref{thm:main} applied to translates of $F_1$ alone,
\eqref{eq:centralstrong} implies \eqref{eq:moment} for $F_1$,
including conjugated terms. In each product at separated translates
of $A$, use a single occurrence of $F_1$ or its conjugate in
Proposition~\ref{prop:sampling}. This gives \eqref{eq:separated}.

For the disk case argue on a subsequence on which the left side
of \eqref{eq:defect} for $j=1$ tends to infinity or stays bounded.
In the first case $F_1$ has vanishing mean modulus on comparable
prefixes by the same nonnegative argument as for \eqref{eq:defect}.
In the second, randomize as in the first replacement. For each
fixed prime cutoff $W$ the expected squared distance between
$\omega_1$ and $f_1$ is bounded, as in Section~\ref{sec:necessity}.
Off an exceptional set of arbitrarily small probability this
distance is bounded by a fixed constant. Hence
\eqref{eq:centralstrong} persists uniformly by the triangle
inequality, even if its divergence is very slow. Use independent
draws at each translate to obtain \eqref{eq:separated}, taking the
limits as in the first replacement. The proof of
Theorem~\ref{thm:local} concludes. The last assertion follows by
Mertens' theorem, extending the prime cutoff to $X^{C+1}$.
\end{proof}

\section{Parallel classes in several variables}\label{sec:directions}

For $X\le m,n\le 2X$ consider the four integers
\[
 m,\qquad n,\qquad m+n+1,\qquad 2m+3n .
\]
In each one retain the entire rough part and the Liouville sign.
Against separate tests these observations satisfy the product law
\emph{unconditionally}, even if all four thresholds grow as slowly
as $\log\log\log X$. Adding $m+1$ makes the first direction occur
twice. Now the two sites $m,m+1$ admit the obstruction of
Section~\ref{sec:observation} at logarithmic thresholds. The GRH
argument allows us to handle this pair if just one of its thresholds
satisfies the lower bound in \eqref{eq:range}.

For fixed multiplicative functions see Frantzikinakis and Host
\cite[Theorem 1.1 and the remarks on pp.~2--3]{FHmulti}, including
their discussion of parallel forms. For effective formulas with
pretentious data see Klurman and Mangerel \cite[Theorem 1.2]{KM}.
Matthiesen \cite[Theorem 2.4]{Mat} treats a class allowing unbounded
functions and variable constant terms, with pairwise independent
linear parts. Here we retain the disk bound and fixed forms,
and consider heights, parallel translates and arbitrary cofactor
observations.

Fix a bounded convex polytope $\mathcal K\subset\R^d$ with nonempty
interior. Put $\Lambda_X=X\mathcal K\cap\Z^d$. Take pairwise
nonproportional integral affine forms $\mathcal L_j$ whose linear
parts are strictly positive on $\mathcal K$. Group them by parallel
linear parts. In a class $g$ of size $k_g$ write
\[
 \mathcal L_j(\mathbf n)=a_j u_g\cdot\mathbf n+b_j,\qquad
 a_j\in\N,\quad \beta_j=b_j/a_j ,
\]
where $u_g$ is primitive, positive on $\mathcal K$.
The $\beta_j$ are distinct within each class. Let $w$ be periodic
of fixed period in each coordinate, with $|w|\le1$. Use $F_j$
as in \eqref{eq:corr}, allowing \eqref{eq:freerange} in
\emph{each} class, with one designated free site there. Write
\[
 A(\mathbf n)=w(\mathbf n)\prod_j F_j(\mathcal L_j(\mathbf n)),
 \qquad \Phi(\mathbf x)=\sum_j t_j\log\mathcal L_j(\mathbf x).
\]
Use the same cube normalization in $\Z^d$ as on intervals.

\begin{thm}\label{thm:directions}
If $\|A\|_{U^s(\Lambda_X)}\ge\delta$ with $s\ge1$ and $\delta>0$
fixed, there are primitive characters of bounded conductors and
heights satisfying
\begin{equation}\label{eq:classes}
 \cD(f_j,\chi_j n^{it_j};y_j)^2\ll1,\qquad
 \left|\sum_{j\in g}\beta_j^l t_j\right|\ll X^l
       \quad(0\le l<k_g,\ \text{every }g).
\end{equation}
In particular $|t_j|\ll X^{k_g-1}$ for $j\in g$.
The sum of $A$ over $\Lambda_X$ intersected with some box and
one residue class in each coordinate of bounded modulus has
modulus $\gg X^d$.

For any choices satisfying these bounds, define $m_j,P_j$ as in
Section~\ref{sec:slow} within each class. Put
\[
 M_X(\mathbf n)=w(\mathbf n)\left(\prod_j m_j\right)
     e^{i\Phi(\mathbf n)}\prod_j P_j(\mathcal L_j(\mathbf n)).
\]
Then $\|A-M_X\|_{U^r(\Lambda_X)}=o(1)$ for every fixed $r$, and
\begin{align}
 X^{-d}\sum_{\Lambda_X}A(\mathbf n)
 &=\left(\prod_j m_j\right)
    \left(\int_{\mathcal K} e^{i\Phi(X\mathbf x)}\,d\mathbf x\right)
       \int_{\bZ^d} w(\mathbf v)
             \prod_j P_j(\mathcal L_j(\mathbf v))\,d\mathbf v+o(1).
 \label{eq:multi}
\end{align}
For disk-valued tests $A_j$ as in Theorem~\ref{thm:rough},
\begin{equation}\label{eq:multiobs}
 \left\|w\left(\prod_j A_j(R_{y_j}(\mathcal L_j),\lambda(\mathcal L_j))
          -\prod_j\cA_{X,y_j}(A_j)\right)\right\|_{U^r(\Lambda_X)}=o(1).
\end{equation}
All assertions are unconditional if the linear parts are pairwise
independent. The constants may depend on the fixed geometry,
period, orders, thresholds in the inequalities and $\alpha$.
\end{thm}

\begin{proof}
For each $g$ let $J_g=[c_gX,C_gX]\cap\Z$ contain
$u_g\cdot\Lambda_X$, with fixed $0<c_g<C_g$.
For functions $|V_g|\le1$ on these intervals we first show that
\[
 \left\|w(\mathbf n)\prod_g V_g(u_g\cdot\mathbf n)\right\|_{U^s(\Lambda_X)}
 =o(1)
\]
if one $V_{g_0}$ has seminorm $o(1)$ on $J_{g_0}$ in order
$r=\max(2,2^s G-1)$, where $G$ is the number of classes.
Expand the cube, embedding all $d(s+1)$ variables in a prime field
of size $\asymp X$ with a sufficiently large constant. Use centered
representatives and zero extensions. On the cube domain none of
the forms wraps, and the final one-dimensional cubes supported
on $J_{g_0}$ do not wrap either. The domain has
$\asymp X^{d(s+1)}$ points by its interior. Its cutoff times the
periodic weights can be approximated in normalized $L^1$, to any
fixed accuracy, by a bounded combination of group characters.
Indeed use a fixed grid of boxes up to small boundary volume and
apply the one-dimensional approximation following
Lemma~\ref{lem:fhdisk} in each coordinate.

For one Fourier term distinguish $u_{g_0}\cdot\mathbf n$ at the
initial vertex. All $2^sG-1$ other forms have nonproportional
linear parts to this one, also modulo the chosen prime for large
$X$. They have either a different direction or a nonzero step
component. As in the proof of \eqref{eq:second}, eliminate each
by Cauchy--Schwarz along a direction annihilating it and increasing
the distinguished form by one. The Fourier term becomes a phase
depending only on the first new step and disappears at the second
application. If necessary insert an extra step with a constant
factor. We obtain the asserted bound by the univariate norm,
then let the approximation error tend to zero.

Take $V_g(v)=\prod_{j\in g}F_j(a_jv+b_j)$. Thus each $V_g$ must
have a large fixed-order norm. Apply Theorem~\ref{thm:free} in
each class to get \eqref{eq:classes}. Conversely, for any such
choices, \eqref{eq:freemodel}, the transfer just proved and
telescoping allow us to replace each $V_g$ by its model. For a
singleton only the unconditional argument is needed.

For \eqref{eq:multi}, the scaled phase has bounded first derivatives
by \eqref{eq:taylor} in each class. Apply the truncations of
Section~\ref{sec:formula}, then subdivide the polytope at the mesh
of each period divided by $X$. Indeed a single argument
$\mathcal L_j(\mathbf n)$ at a uniform point of $\Lambda_X$ has
mass $O(1/X)$ per integer, by solving for one coordinate. Under
Haar its law is dominated by $a_j$ times Haar since $u_g$ is
primitive. The same moment bounds for the truncation errors
therefore apply, including on cubes where each vertex has density
bounded relative to the original uniform law.

To obtain the box, replace all factors at primes above a large
fixed $W$ in the model by their Haar mean. Equations
\eqref{eq:drop} and \eqref{eq:projection} still hold for this
projection, with the domain and normalization changed accordingly.
Indeed two different vertex vectors are independent under Haar by
the same unit minor in each coordinate, and the exceptional set
for each large prime still has measure at most $k/p$. For the
pairing with $A-M_X$, cap the valuations, approximate the smooth
phase by constants on boxes and use the Fourier approximation above
with the norm of order two. Thus the projected model has large
mean square and pairs significantly with $A$, just as after
\eqref{eq:projection}. The same capping and subdivision yield
the required box and residue class.

Finally expand each $A_j$ into a term with a sign and a term
without. The unsigned product has constant model before the factor
$w$, by taking all characters trivial and heights zero.
In any class with a sign at a nonfree site, \eqref{eq:liou}
excludes \eqref{eq:classes}. If the only sign in a class is at
the free site, all other $f_j$ in it are one. Their heights are
bounded by separation from the trivial twist. The zeroth moment
then forces bounded height at the free site too. This contradicts
the divergence of the distance for $\lambda$ at bounded conductor
and height, by the prime number theorem in fixed progressions and
the cosine integral used in Section~\ref{sec:observation}.
For a singleton this last argument alone is sufficient.
Applying the transfer to the class containing a sign proves
\eqref{eq:multiobs}.
\end{proof}

Multiplication by any polynomial phase of fixed degree preserves
the mean cancellation in \eqref{eq:multiobs}, by taking a larger
order and using zero extension to a sufficiently large finite
group. The exponent in the height bound for a class of size at
least two is optimal by the example of Section~\ref{sec:sharp}
on that class, with the other factors equal to one. The phase
there is within $O(\eta)+o(1)$ of a constant throughout
$\Lambda_X$ since $u_g\cdot\mathcal K$ is bounded away from zero.

\section{Local uniformity for a complex array}\label{sec:blocks}

We turn to the proof of Proposition~\ref{prop:analytic}. The
following two sections use the arguments in the specified version
of \cite{V}. Equation and theorem numbers prefixed by V refer
to that text. We specify the inputs because the array $r=r_X$
changes with $X$ and its prime values need not have any asymptotic
distribution. Throughout an argument at scale $X$, $r$ and the
phase $\omega=\omega_X$ in \eqref{eq:dilation} are kept fixed even
when the length or base point is changed.

\begin{thm}\label{thm:localr}
Assume \eqref{eq:dilation} and \eqref{eq:twist}.
For $Y=bX$, $b>0$ fixed, and integers $H\to\infty$, $H\le Y$,
\begin{equation}\label{eq:nil}
 \frac1Y\sum_{Y\le u<2Y}
 \sup_{J,W}\left|\frac1H\sum_{n\in J}r(n)W(n)\right|=o(1).
\end{equation}
The supremum is over subintervals of $[u,u+H)$ and polynomial
nilsequences of fixed bounded complexity as in V, Theorem A.1.
Also $Y^{-1}\sum_{Y\le u<2Y}\|r\|_{U^s([u,u+H))}=o(1)$ for every
fixed $s\ge2$.
\end{thm}

For the nilsequence convention, take connected simply connected
nilpotent groups with cocompact lattices and connected rational
filtrations $G=G_0=G_1\supset\cdots\supset G_{d+1}=\{1\}$ with
$[G_i,G_j]\subset G_{i+j}$. Use adapted bases, bounded dimension,
degree, rational complexity and Lipschitz norm as in V, Section A.1.
A test has the form $F(g(n)\Gamma)$, $g$ polynomial for the
filtration and $|F|\le1$. For any fixed accuracy there are finitely
many models and a finite net of Lipschitz observables on each, by
the rational structure constants and compactness. This is the
reduction in V, Section A.16. Thus it suffices to treat a fixed
finite list of models and observables, with arbitrary polynomial
orbits. The Gowers conclusion follows by the interval inverse theorem
\cite[Conjecture 1.2 and Theorem 1.3]{GTZ}, applied at every fixed
positive threshold. One may use order $\max(s,4)$ here by
monotonicity after zero extension to a cyclic group of sufficiently
large comparable size, so the stated range of that theorem suffices.
A correlation on the translated interval uses
the same class after translation.

The proof of \eqref{eq:nil} has two arithmetic steps. To increase
the interval length we need the adjoint of the operation on
prime dilates. At the final length we need a uniform estimate on
blocks carrying two divisor counts. We give first the changes to
the lifting step of V, Parts A.I--A.IV, then the final estimate,
and finally the choice of parameters connecting them.

\subsection{Dilation with phases}

Use $\ip AB=\sum_{n\ge1} A(n)\overline{B(n)}/n$ and its norm
$\|\cdot\|$, for finitely supported tests, allowing one unrestricted
entry in a pairing. On aligned blocks of length $h$ a wave is
the restriction to a subinterval of a nilsequence from the fixed
list, multiplied by any constant of modulus one. Cost at most $K$
means membership on each block in $K$ times the closed convex
hull of these waves and zero, independently from block to block.
Let $I(Z,s)=\{n:|\log_2(n/Z)|\le s\}$ and write $b_f(Z,h,s)$
for the supremum of $\Re\ip fA$ over cost one tests supported in
$I(Z,s)$ at length $h$.

For a finite band $\mathcal P$ of primes with nonnegative weights
$\rho_p$ summing to one, put
\[
 U C(m)=\sum_{p\in\mathcal P}\rho_p\overline{\omega(p)}C(pm),
 \quad B_p(n)=\omega(p)p\ind_{p\mid n}A(n/p),\quad
 \nu(n)=\sum_{p\in\mathcal P}\rho_p p\ind_{p\mid n}.
\]
Suppose $f(pn)=\omega(p)f(n)$ for these primes. Direct substitution
gives
\begin{align}
 \ip f{UC}&=\ip{f\nu}C,&
 \ip A{UC}&=\left\langle\sum_p\rho_p B_p,C\right\rangle,\notag\\
 \ip{B_p}{B_q}
   &=\omega(p)\overline{\omega(q)}
        \sum_{m\ge1}A(qm)\overline{A(pm)}/m\quad(p\ne q).
 \label{eq:adjoint}
\end{align}
In particular the sum of the off-diagonal terms with weights
$\rho_p\rho_q$ is the off-diagonal part of $\|UA\|^2$, by exchanging
$p,q$. This identity explains the conjugation in $U$. It would
in general fail if one kept the real sign convention in both roles.

Here are the exact consequences of V, Sections A.2--A.6, that
we use. To avoid confusion with the arithmetic cutoff $z$, denote
the slowly growing parameter called $z$ there by $Z_*$.
Use the constants of V, (A.1),
\[
 Z_*=(\log\log\log H)^{c_0},\quad
 \delta=(\log\log\log H)^{-c_0/100},\qquad \eta_0=\delta^4 ,
\]
where $c_0$ is fixed sufficiently small for V, Theorem A.10.
In particular $Z_*=\delta^{-100}$. All statements below are for
$H\to\infty$.
\begin{enumerate}
\item In the range of V, Lemma A.5, at lower location $Z$ and
block length $h=HP^i$, with $i$ bounded, put $v=\|UA\|$.
For a lower test $A$ of cost $1\le K\le\exp(\sqrt{Z_*})$ and
support in $I(Z,s)$, $1\le s\le3$, one can choose an upper test $C$
at length $Ph$ of cost $\le2K$, supported in $I(PZ,s+2\xi)$ for
the band $P<p<2^\xi P$, such that
\begin{equation}\label{eq:raise}
 \left|\|C\|^2-v^2\right|+
 \left|\ip A{UC}-v^2\right|+
 \max(0,\|UC\|^2-v^2)\le e^{-Z_*/2}.
\end{equation}
In particular $v\le\|A\|+O(e^{-Z_*/4})$. We use bands with
$H^{1/20}\le\log P\le H^{1/10}$, $P\le\sqrt{\log Z}$,
$e^{-Z_*/2}\le\xi\le1$, weights $O(1/|\mathcal P|)$ bounded by
$e^{Z_*}$ times the uniform weight on the full dyadic band.
\item Suppose $H\le2(\log\log Z)^{12}$,
$\tfrac12 H^{1/15}\le\ell\le3H^{1/15}$, $\ell$ an integer, and
$1\le s\le2$. If $\|\ind_{I(Y',4)}f\|\le10$ for every $Y'\ge1$
and $f(pn)=\omega(p)f(n)$ up to $\exp((\log\log Z)^{0.97})$, then
\begin{equation}\label{eq:change}
 b_f(Z,H,s)\ge\delta(H)\quad\Longrightarrow\quad
 b_f(2^\ell Z,2^\ell H,s+10^5\delta(H)^2)\ge\delta(2^\ell H).
\end{equation}
\end{enumerate}

We verify the extension of these statements. For \eqref{eq:raise}
the proof of V, Lemma A.5 uses (A.15), exactly
\eqref{eq:adjoint} with the phases included.
The missing diagonal is $O(K^2/|\mathcal P|)$ since
$\sum_m |A(pm)|^2/m=O(K^2)$. In the row construction on the upper
block starting at $y$, use
\[
 b_p=-y\bmod p,\qquad
 a_p(t)=\omega(p)A((y+b_p)/p+t).
\]
Thus $B_p(y+x)=p\ind_{x\equiv b_p\bmod p}a_p(\lfloor x/p\rfloor)$.
Rounding is done on $A$ before multiplication by the known constant.
For each fixed $p$ this rotation changes neither the label entropy
nor the cost of the row. V, Lemma A.4 applies to complex rows with
the same residue laws and moduli. The conditional mixtures still
have cost at most $2K$ on the prime progressions, so V, Theorem A.10
applies without any change of manifolds or observables.
In the last inequality of V, Section A.5,
$\|UC\|^2\le\sum_n\nu(n)|C(n)|^2/n$ still holds by Jensen.
These are all occurrences of the sign in that proof. The
conditioning bounds V, (A.8)--(A.10) therefore give
\eqref{eq:raise} with the errors there.

For \eqref{eq:change}, the cost of lowering an upper test is at
most tripled since each lower block meets at most three upper
blocks along each dilation. The Gram estimate in V, Lemma A.3
uses only the norm bound on $f$. For the two disjoint bands there
with indices $k,k-\ell$, the final identity becomes
\[
 \ip{f\nu_{k-\ell}}{U_k C}
 =\ip{f\nu_k\nu_{k-\ell}}C
 =\ip{f\nu_k}{U_{k-\ell}C}
\]
by \eqref{eq:adjoint}, since each mark is invariant under the other
band. Hence V, (A.5) holds with the new operators. In V, Section A.6
the lower bound for $\Re\ip f{U_k A}$ uses just
$\ip f{U_k A}=\ip{f\nu_k}A$. If the target correlation is less than
$e^{-Z_*/2}$, subtract $U_k C$ using \eqref{eq:raise} at each step.
The pairing loss is at most $e^{-Z_*/3}$ by V, (A.4)--(A.5), while
the squared norm drops by at least $\delta^2/1000$ once
$\|U_k A\|\ge\delta/30$. This last inequality follows from the
pairing and the local norm bound on $f$.
The $\lceil6000\delta^{-2}\rceil$ steps of that proof increase
the support radius by at most $10^5\delta^2$ and the logarithmic
cost by $O(\delta^{-2})=o(\sqrt{Z_*})$, giving the same contradiction.
Since $e^{-Z_*/2}\ge\delta(2^\ell H)$ eventually, this proves
\eqref{eq:change}.

\subsection{The terminal estimate}

Here we use the argument of V, Part A.VI, only in the following
range. Write $Z$ for the base of a terminal dyadic interval,
$|\log(Z/X)|\le C R^2$. The positive constants in the ranges
below are fixed. Take
\[
 L^a\le P\le(\log Z)^2,\quad
 (\log Z)^{B_0}\le Q\le L^{B'},\quad
 Q^{20}\le h\le\exp(C_* (\log\log Z)^2)
\]
where $a>0$, $B_0$ is sufficiently large, and $B'>B_0$. Let
$\mathcal P$ be a subset of the primes in $[P,2P)$,
$\mathcal Q$ all primes in $[Q,2Q)$, and
$V_P=\sum_{\mathcal P}1/p\ge(\log\log Z)^{-5}$,
$V_Q=\sum_{\mathcal Q}1/q$. With $j\ge0$ fixed put
\[
 \nu(n)=V_P^{-j}\sum_{p_1,\ldots,p_j\in\mathcal P}
              \ind_{p_1\cdots p_j\mid n},\qquad
 W(n)=V_Q^{-1}\sum_{q\in\mathcal Q}\ind_{q\mid n},\qquad
 f(n)=r(n)\nu(n)W(n).
\]
Tuples are ordered with repetitions, and $\nu=1$ for $j=0$.
The range is contained in that of V, Theorem A.16, for its base
$Z$ and all large $X$.

\begin{lem}\label{lem:terminal}
For fixed dimension and degree bounds there is $\eta>0$ such that
with $T=P^\eta$,
\begin{equation}\label{eq:terminal}
 \frac1{Zh}\sum_{Z\le u<2Z}\sup_{I,\psi,F,g,G/\Gamma}
 \left|\sum_{n\in I} f(n)\psi(n)F(g(n)\Gamma)\right|\ll T^{-1}.
\end{equation}
The test class is that of V, Theorem A.16. Thus $I\subset[u,u+h)$,
$\psi$ is periodic with period at most $T$, $|F|,|\psi|\le1$,
and the Mal'cev rationality and Lipschitz constant of $F$ are
at most $T$. The coordinates of $\log g$ have bounded polynomial
degree. Here $\eta$ can also depend on $c$ of \eqref{eq:twist}.
\end{lem}

\begin{proof}
The estimates V, (A.72) and (A.73), concern only $\nu,W,\nu W$,
so apply without a change. We replace the Archimedean estimate on
pp.~92--93 and the cofactor comparison on p.~94 of V. These are
the steps of V, Sections A.33--A.34 using the special arithmetic
of the signed sequence. We detail both replacements.

\subsect{Archimedean estimate}
For any fixed $C_2>0$ take $\eta$ sufficiently small. On disjoint
blocks of length $h$ at scale $Z$, the sum of maximal absolute
subinterval sums of
$f(n)\psi(n)n^{i\tau}$ is $\ll ZT^{-C_2}$ for a common
$|\tau|\le X^{O(1)}$, even with a separate bounded periodic
$\psi$ of period at most $T^{C_2}$ on each block.
It suffices to obtain a power saving in $P$ for each fixed class
and modulus in this range, choosing $T^{C_2}<P$.

Take out the gcd $g_0$ of the class with the modulus, and expand on
the reduced unit classes using Dirichlet characters $\chi$. Neither
mark changes, and $r(g_0 n)=\omega(g_0)r(n)$ by \eqref{eq:dilation}.
Set $Z'=Z/g_0$, $h'=h/g_0$ and $f'(n)=r(n)\chi(n)\nu(n)W(n)$.
Extraction of $q$ from $W$ leaves $\nu$ unchanged and multiplies
$r$ by $\omega(q)$ even if $q$ divides the cofactor. Put
\begin{align*}
 D_1(s)&=\frac1{QV_Q}\sum_{q\in\mathcal Q}\omega(q)\chi(q)q^{is},\\
 D_2(s)&=\frac Q{Z'}\sum_{Z'/(5Q)\le n\le 4Z'/Q}
                     r(n)\chi(n)\nu(n)n^{is}.
\end{align*}
The product is the Dirichlet polynomial of the relevant convolution
divided by $Z'$. All required cofactors are included.
For $0\le v\le4h'/Z'$, Plancherel in $\log x$ gives
\begin{equation}\label{eq:planch}
 \int_{Z'/2}^{3Z'}\left|\frac1{h'}\sum_{x<n\le e^v x}
              f'(n)n^{i\tau}\right|^2\frac{dx}{x}
 \ll \int_{\R}\frac{|D_1(\tau-u) D_2(\tau-u)|^2}
                      {1+(uh'/Z')^2}\,du.
\end{equation}
Indeed, use the convolution for the sum in the indicated $x$ range,
enlarge the integral of its square to all $\log x$, and use
$\min(v,2/|u|)$ for the Fourier transform of the interval indicator.

Both polynomials are $O(1)$ by first moments.
Thus $|u|>X^{A-1}$ contributes $O(X^{-1})$ for a sufficiently
large fixed $A$ also satisfying $|\tau|\le X^{A-1}$.
On the remaining range \eqref{eq:twist} gives
\begin{equation}\label{eq:D2}
 \sup_{|s|\le X^A}|D_2(s)|\ll L^{-c},\qquad
 \int_J |D_2(s)|^2\,ds\ll (1+|J|Q/Z') P^{o(1)}
\end{equation}
for any real interval $J$ in the second estimate, even unrestricted
in height. For the first bound, expand $\nu$ and take out
$d=p_1\cdots p_j$ by \eqref{eq:dilation}. The total absolute
rescaling weight is $V_P^{-j}\sum_{p_1,\ldots,p_j}1/d=1$.
Both endpoints of the remaining sum have logarithm
$\log X+O(R^2)$, as $g_0,Q,d$ are bounded by fixed powers of $L$.
Take a larger fixed exponent in \eqref{eq:twist} if needed.
For the second bound use the separated-frequency mean square
estimate V, (A.48), with scale $Z'/Q$, and the second moment in
V, (A.72) with a repeated shift. The latter is
$\exp(O((j+1)\log\log\log Z))=P^{o(1)}$.
These estimates use $|r|\le1$.

The phases $\omega(q)$ in $D_1$ are arbitrary. We smooth the
scalar product used to test them, keeping the original cutoff in
$D_1$. Take $\rho\in C_c^\infty((1/2,3))$ nonnegative and equal
to one on $[1,2]$. Give each prime $q$ mass
$\rho(q/Q)(\log Q)/Q$. For $N$ points $s_i\in[-X^A,X^A]$
separated by at least one, the vectors $(q^{-is_i})_q$ have Gram
matrix of operator norm
\begin{equation}\label{eq:gram}
 \ll 1+NL^{-5}.
\end{equation}
Indeed, by \eqref{eq:prime} and partial summation each entry, with
$t=s_i-s_j$ or its negative, is
\[
 Q^{it}\int_{1/2}^3
    \rho(v)\frac{\log Q}{\log(Qv)}v^{it}\,dv+O(L^{-5})
\]
for $B_0$ sufficiently large. The integral is $O((1+|t|)^{-2})$
by two integrations by parts. Sum the moduli in a row.

Apply the dual bound to
$(\ind_{\mathcal Q}(q)\omega(q)\chi(q))_q$.
Its norm is bounded, and $V_Q\log Q\asymp1$. Thus
$\sum_i|D_1(s_i)|^2\ll1+NL^{-5}$. On the set
$E=\{s\in[-X^A,X^A]:|D_1(s)|>L^{-1}\}$ this forces
$N\ll L^2$, so the sum is bounded. For each $v\in[0,1)$ take
all points of $E\cap(v+\Z)$ and integrate in $v$. We obtain
$\int_E|D_1(s)|^2\,ds\ll1$.

The part of \eqref{eq:planch} with $\tau-u\in E$ is
$O(L^{-2c})$ by \eqref{eq:D2}. In the remaining polynomial range
the cost is $O(L^{-2}P^{o(1)})$ by the second estimate there,
on the central interval of radius $Z'/h'$ and dyadically outside
it, using $h'\ge Q^2$. Thus \eqref{eq:planch} is $O(P^{-c_3})$
for some fixed $c_3>0$ independent of $C_2$.

For the maximal sums use the grid argument in V, p.~93.
Take $\theta=P^{-c_3/10}$, decreasing $c_3$ if necessary.
For each prefix beginning at $x_0$, average the starting point
backwards over $\theta h'$ and round the logarithmic length to the
mesh $\theta h'/Z'$. Both endpoints move by $O(\theta h')$.
For each of $O(1/\theta)$ mesh lengths the averaging intervals
have bounded overlap. Cauchy--Schwarz and \eqref{eq:planch} bound
the total by $O(Z'\theta^{-2}P^{-c_3/2})$. The changed endpoint
strips, even for maximizing prefixes, have bounded multiplicity and
total length $O(\theta Z')$. The second moment of $\nu W$ bounds
their cost by $O(Z'\sqrt\theta P^{o(1)})$. Subintervals are
differences of prefixes. Summing over moduli, classes and characters
loses only a fixed power of $T$, absorbed by choosing $\eta$ small.
This proves the required Archimedean estimate.

\subsect{Cofactor comparison}
In V, Section A.34 the selection of separated blocks, choice of a
common group model, and reduction of the periodic factors to
individual classes use the positive marks, boundedness and
absolute correlations. Let $A_0(n)$ be the resulting aligned tests
including cutoffs and phases, zero elsewhere. Write $N=|\mathcal Q|$.
A lower bound $\gg T^{-O(1)}Z$ for the resulting correlation
gives, by extraction and Cauchy--Schwarz in the cofactor,
\begin{equation}\label{eq:compare}
 \sum_{m\asymp Z/Q}\nu(m)
   \left|\sum_{q\in\mathcal Q}\omega(q)A_0(qm)\right|^2
    \gg T^{-O(1)}(Z/Q)N^2 .
\end{equation}
Indeed the correlation is
$V_Q^{-1}\sum_m r(m)\nu(m)\sum_q\omega(q)A_0(qm)$ with the
unconjugated test convention, and $\sum_{m\asymp Z/Q}\nu(m)\ll Z/Q$.
On expanding the square the $(p,q)$ product carries just
$\omega(q)\overline{\omega(p)}$. V, Lemma A.18 removes $\nu$
on blocks of length comparable to $h/Q$, since the scalar has
modulus one. For each fixed pair, each such block meets only a
bounded number of pieces of $A_0(qm)\overline{A_0(pm)}$, by
separation. Their products use product manifolds and periods
bounded by a fixed power of $T$. To apply the sliding estimate
V, (A.73), count each block of length $b$ by containment in
at least $b$ intervals of length $3b$, with bounded multiplicity
per start. Here $P\le b\asymp h/Q$ and
$3b\le\exp((\log\log Z)^3)$ for large $Z$. Use a bounded
dyadic cover at scale $Z/Q$ for the starting points.
The total error after summing pairs is
$O(P^{-c_1}(Z/Q)N^2)$ for fixed $c_1>0$, by V, (A.73).
This fits into \eqref{eq:compare} for sufficiently small $\eta$.

Taking absolute values after grouping by overlaps now gives the
same symmetric set of edges as required on p.~94 of V. In the
notation there $Y=Z/(100h)$, the location condition is
$|px-qy|\le Q/10$, and the number of edges is
$\gg T^{-O(1)}Y N^2$. On each retained edge the two restricted
tests have correlation of modulus $\gg T^{-O(1)}h/Q$.
In particular the scalar depending on $p,q$ is gone before
comparison of the polynomial orbits. This holds for every selection
of tests with a significant correlation, including the vertical
Fourier components used later in that proof.

To make precise the remaining invocation of V, Section A.34, the
abelian case uses only these edges, the scalar synchronization
V, Theorem A.14, and the Archimedean estimate just proved.
The nonabelian reduction on pp.~95--97 uses the edges and
V, Theorem A.17 to force a dimension drop. Its other inputs about
the original correlation are stability under uniform approximation
on the selected blocks, cutting to subintervals and residue classes,
and reapplication in lower dimension. The approximation cost is
bounded by the mass of $\nu W$ on the selected blocks since
$|r|\le1$. A restriction still has the same arithmetic multiplier
$f$, so the comparison above and the Archimedean estimate apply
again. No phase depending on the prime label is inserted in the
nilmanifold data. Thus the geometric argument and descending
induction of V, pp.~94--97 apply with the same polynomial losses
in $T$. At dimension zero the Archimedean estimate with $\tau=0$
suffices. For each fixed dimension and degree the induction uses
only finitely many powers of $T$ in lower dimensions, with bounded
enlargements of the degree and of $C_*$. Choose $\eta$ below the
corresponding finitely many thresholds, including those for
\eqref{eq:compare} and the Archimedean estimate.
This proves \eqref{eq:terminal}.
\end{proof}

\subsection{Connecting the lengths}

\begin{proof}[Proof of Theorem~\ref{thm:localr}]
We check the ranges and the last use of the dilation identities.
Assume a positive lower bound in \eqref{eq:nil} on a sequence,
with original lengths $h_{\rm in}$. In this paragraph take
$L_0=\log Y$, $R_0=\log L_0$. These differ from $L,R$ by $O(1)$
and $o(1)$ respectively. Use the targets in V, Section A.16.
Starting at $R_0^{12}$ prepend $(\log_2 T)^{15}$ while the
first target $T$ exceeds $h_{\rm in}$. Call the list
$T_0,\ldots,T_b$ (here $b$ indexes the list).
Then $T_0\to\infty$ and $T_0\le h_{\rm in}$.
Set $H_0=\lfloor T_0\rfloor$,
$\ell_i=\lfloor\log_2(T_{i+1}/H_i)\rfloor$ and
$H_{i+1}=2^{\ell_i}H_i$. Thus $T_i/2<H_i\le T_i$.
Cutting each sliding test at aligned blocks of length $H_0$
gives $b_r(Z_0,H_0,1)\ge c_*>0$ for $Z_0=Y$ or $2Y$.
Indeed a block is used for at most $2h_{\rm in}$ starts, and the
harmonic weight may be frozen on each block. Let $H=H_b$,
$\delta=\delta(H)$, $\xi=\delta^{10}$.

Inside the prime ranges
\[
 [L_0^a,L_0^{1/3}),\qquad [L_0^B,L_0^{B'}),\qquad
 0<a<1/3,\quad B'>B>2B_0 ,
\]
use full consecutive bands as in V, p.~64. In the first range
start at the least even $P\ge L_0^a$ and end the band $[P,P')$
at the largest even $P'\le2^\xi P$, using it as the next start.
In the second range take doubling bands $[Q,2Q)$. Omit incomplete
last bands. Thus the primes of each first-range band are strictly
between $P$ and $2^\xi P$. Call the unions $\mathcal P_0,\mathcal Q_0$.
With $m(\mathcal S)=\sum_{p\in\mathcal S}1/p$, put
$M_{\mathcal S}(n)=m(\mathcal S)^{-1}
                  \sum_{p\in\mathcal S}\ind_{p\mid n}$.
The two masses tend respectively to $\log(1/(3a))$ and
$\log(B'/B)$. Take both large in terms of $c_*$ by fixing $a,B'$.
Write $\bar\nu=M_{\mathcal P_0}$, $W=M_{\mathcal Q_0}$.

For $f=r\bar\nu W$ the initial lower bound remains at least
$c_*/2$, and the local norm bound in \eqref{eq:change} holds.
These are the positive estimates on p.~65 of V. Explicitly, on
$I(Z_0,1)$ the squared norm of $M_{\mathcal S}-1$ is
$O(1/m(\mathcal S))+o(1)$ by counting multiples and pairs.
Use Cauchy--Schwarz on the product of the errors. At any scale
the squared norm of $f$ on $I(Z,4)$ is bounded by
$(1+\log256)\prod_{\mathcal S}(1+1/m(\mathcal S))$ by expanding
the squares and using the disjoint prime ranges and $|r|\le1$.

At $Z_i=Z_0H_i/H_0$ the two marks are invariant under the small
prime dilations in \eqref{eq:change}, and all those primes satisfy
\eqref{eq:dilation}. Here $\log\log Z_i=R_0+o(1)$ uniformly, the
step sizes satisfy the required bounds by construction and
$\delta(H_{i+1})\le\delta(H_i)/2$ eventually. Thus
\eqref{eq:change} can be iterated with total support enlargement
$O(\delta(H_0)^2)=o(1)$. It gives $b_f(Z_b,H,2)\ge\delta$.

Choose a single band $\mathcal P\subset\mathcal P_0$ retaining
correlation at least $\delta/2$, by convexity. Its mass $V_P$ is
$\asymp\xi/\log P\gg R_0^{-2}$. Its weights $\rho_p=1/(pV_P)$
satisfy the bounds for \eqref{eq:raise}, by the prime number
theorem with classical error, as $\xi^{-1}=o(e^{Z_*})$.
Choose a fixed $J\ge2$ with $(J-1)a\ge30 B'$.
At levels $0\le j\le J$ use
\[
 Y_j=Z_bP^{j-1},\quad F_j'=rW\nu_j,\qquad
 \nu_j=V_P^{-j}\sum_{p_1,\ldots,p_j\in\mathcal P}
                       \ind_{p_1\cdots p_j\mid n}.
\]
In this display $\nu_j$ denotes a function of $n$.
Removing the last prime, including repetitions, gives exactly
\begin{equation}\label{eq:levels}
 \ip{F_j'}A=\ip{F_{j-1}'}{UA}\quad(j\ge1)
\end{equation}
since $r(pn)=\omega(p)r(n)$ and $W(pn)=W(n)$ on this band.
The length at level $j\ge1$ is $h_j=HP^{j-1}$, and only support
is imposed at level zero. For $1\le j<J$,
$H\asymp R_0^{12}$ and $aR_0\le\log P\le R_0/3$ ensure the
length and size conditions of \eqref{eq:raise}.

At level zero $|\ip{F_0'}A|\le10\|A\|$ on the indicated support.
At level $J$ the pairing is $O(\exp(-R_0^{1/2}))$ for costs up to
$\exp(\sqrt{Z_*})$ and support radius at most three. Indeed
apply Lemma~\ref{lem:terminal} to each doubling band in
$\mathcal Q_0$ and average by its reciprocal mass. The bases
$Z$ of the bounded dyadic cover are comparable to $Y_J$,
so $\log(Z/X)=O(R)$, $P\ge L^{a/2}$ and $Q\le L^{2B'}$.
Moreover $h_J\ge Q^{30}$ and $\log(3h_J)=O(R)$.
The terminal estimate at length $3h_J$ applies to the aligned
blocks by containment in $\gg h_J$ sliding intervals, with bounded
overlap in this count. Insert the harmonic weight by partial
summation. This gives $O(\exp(\sqrt{Z_*})P^{-c'})$ for some
$c'>0$, which suffices. All primes in either mark are eventually
below $\exp(L^\gamma)$, irrespective of how large the fixed
$J,B'$ have to be.

For clarity, we finish the finite iteration of V, Section A.18.
By \eqref{eq:levels} and $\|UA\|\le\|A\|+O(e^{-Z_*/4})$, the
interior pairings for tests of norm at most one, radius at most
$5/2$ and cost at most $\exp(\sqrt{Z_*}/2)$ are bounded by $20$.
One lowers at most $J$ times. Set
\[
 q=\delta^2,\quad \theta=1/(4J),\quad d_j=q(1-2\theta)^{j-1},
 \qquad D_j=\prod_{i=1}^j d_i,\qquad g=\theta^2q^2/100 .
\]
Thus $D_0=1$, $q/2\le d_j\le q$. The initial test at level one,
divided by four, has norm at most one and normalized pairing
$s=\Re\ip{F_j'}A/D_j\ge\delta/(8q)$.
Neither endpoint can attain this value. Put $v=\|UA\|$.
If $v\le d_j/(1+g)$, lower with $(1+g)UA/d_j$.
Otherwise $v>q/3$. With $C$ from \eqref{eq:raise}, raise with
$C/(v+e^{-Z_*/4})$ if its normalized pairing is at least $(1+g)s$.
If this fails, \eqref{eq:levels} gives
\[
 \Re\ip{F_j'}{UC}\le(1+g)sD_j(1-2\theta)d_j(v+e^{-Z_*/4})
              \le (1-3\theta/2)v^2 sD_j .
\]
Keep the level and use
$(A-\theta UC)/(1-\theta(1-\theta)v^2)$.
By \eqref{eq:raise} the squared norm of the numerator is at most
$1-(2\theta-\theta^2)v^2+O(e^{-Z_*/2})$, at most the squared
denominator. The normalized pairing increases by a factor at least
$1+\theta^2 v^2/2\ge1+g$. In every case the radius increases by
at most $3\xi$ and the cost by a factor at most $20/q$. In
$\lceil\delta^{-5}\rceil$ steps these use $O(\delta^5)$ in radius
and $o(\sqrt{Z_*})$ in logarithmic cost, while the growth factor
is at least $\exp(c_J/\delta)$. This contradicts the interior
bound $20(2/q)^J$ for normalized pairings and proves the theorem.
\end{proof}

\section{From local uniformity to ordinary mixed moments}\label{sec:laws}

We prove Proposition~\ref{prop:analytic}. Two features of
\cite[Sections 1--12]{V} need attention for complex arrays.
Knowing conditional means in the disk need not specify conditional
distributions. Also the prime step in the last progression average
now has an arbitrary phase. We retain only first mixed moments
at distinct sites and use a second moment in the prime step.
All uses of a predictor in this section concern a single observation
common to the primes in a band.

\subsection{The limit law and its exterior means}

Starting on any subsequence, extract a further one on which
$\omega_X(d)\to\phi(d)$ for every positive integer $d$, where $\phi$
is a completely multiplicative phase. For reduced positive rationals
$a/b$ put $r_{X,\Q}(a/b)=r_X(a)\overline{\omega_X(b)}$ and use zero
on nonpositive rationals. For fixed $d$ and large $X$,
$r_{X,\Q}(d u)=\omega_X(d)r_{X,\Q}(u)$.
Indeed for $u=a/b$ cancel $(b,d)$ and apply \eqref{eq:dilation}
to $d/(b,d)$. No multiplicativity of $r_X$ at large primes is
being used.

On $(0,\infty)\times\bZ\times\D^\Q$ take a subsequential vague limit
\[
 \cM=\lim\sum_{n\ge1}\frac1n
       \delta_{(n/X,\,n,\,(r_{X,\Q}(n+i))_{i\in\Q})}.
\]
The two last factors are compact metrizable. The projection to
$(t,z)$ is $(dt/t)\,dz$ with Haar probability $dz$. Use $X_i$ for
the coordinate at $i\in\Q$ in a sample $y=(t,z,X_\bullet)$.
Normalized restriction to a compact time interval $I$ of positive
length is denoted by $\mu_I$. Define
\begin{align*}
 S y&=(t,z+1,(X_{i+1})_i),&
 D_d y&=(dt,dz,(\phi(d)X_{i/d})_i),&
 K_d(z)&=d\ind_{d\mid z}.
\end{align*}
Here $dz$ inside $D_d$ means multiplication by $d$. As in V, (3),
\begin{equation}\label{eq:slice}
 S_*\cM=\cM,\qquad (D_d)_*\cM=K_d\cM,\qquad
 D_d S=S^d D_d,\qquad D_dD_e=D_{de}.
\end{equation}
For the first identity shift $n$ by one, which changes both the
weight and the time coordinate negligibly on compact time intervals.
For the second substitute $m=dn$ and use the exact rational dilation
on every fixed cylinder. The maps $D_d$ are isomorphisms onto
the slices $d\mid z$. All countably many identities may be taken
on a common conull domain.

Let $\cB=\sigma(t,z)$,
$M_i=\E[X_i\mid \cB,(X_j)_{j\ne i}]$ and
$\cA=\sigma(\cB,(M_i)_{i\in\Q})$. For conditional expectations one
can make the law a probability by changing its time marginal to
$e^{-t}\,dt$. This preserves the conditioning since the fields contain
time. The exterior coordinates are relabeled bijectively and the
image slice belongs to the base. Hence
\begin{equation}\label{eq:equiv}
 M_i\circ S^a=M_{i+a},\qquad M_{di}\circ D_d=\phi(d)M_i.
\end{equation}

\begin{lem}\label{lem:ext}
Each $M_i$ is measurable from the base and the letters outside any
given finite set $E\subset\Q$. In particular
$\E[X_i\mid\cA]=M_i$, and for distinct indices the conditional
expectation of a product of the letters or their conjugates is the
corresponding product of $M_i$ or their conjugates.
\end{lem}
\begin{proof}
Use the divisor exchange of V, Lemma 3. We can use the family
$\cD_0\subset[Q,2Q)$ from Section~\ref{sec:sampling}, for which
\eqref{eq:count} gives $W\to\infty$ in probability under density
$W/\mu$ on $\bZ$. On $[a/2,2b]$ approximate $M_0$ in squared
integral error $<\eps$ by a disk-valued function $f$ of the base
and of $X_j$ at finitely many $j\in J\subset\Q\setminus\{0\}$.
Draw $d$ with prior $1/(d\mu)$ and then $y$ with law
$\mu_{[Qa/d,2Qb/d]}$. For $x=D_d y$, \eqref{eq:slice} gives
density $W(z(x))/\mu$ against $\mu_{[Qa,2Qb]}$ and a uniform
posterior for $d$ among the $W(z(x))$ divisors. Draw $q$ from that
posterior independently given $x$. By exchangeability and
\eqref{eq:equiv},
\[
 \E\left|\overline{\phi(d)}\phi(q) f(D_q^{-1}D_d y)-M_0(y)\right|^2
       \le \eps/\log(2b/a).
\]
The predictor reads the base and indices $qj/d$, $j\in J$.
Set it to zero on a collision with $E$. The collision probability
given $x,d$ is at most $\min(1,|J||E|/W(z(x)))$, of mean $o(1)$.
Averaging over $q$ at fixed $y,d$ now uses only the base for its
weights. Each lower time interval contains $[a,b]$ and all have
the same logarithmic length. Jensen's inequality and averaging in
$d$ thus approximate $M_0$ on $[a,b]$ using the allowed field, with
squared integral error $\le\eps+o(1)$. This proves measurability
after taking the limits. For rational $i$ clear its denominator
by $m$ and use $M_i=\overline{\phi(m)}M_0\circ S^{mi}D_m$ with
forbidden set $m(E-i)$. Now $\cA$ is in the exterior field of
each individual site. In products at distinct sites one may replace
each letter in turn by its conditional mean, also when conjugated.
\end{proof}

\subsection{Recovery common to the prime dilations}

For dyadic $P$ let $\mathcal P$ be the primes of $[P,2P)$,
$m_P=|\mathcal P|$ and $\nu_P=\E_{p\in\mathcal P}K_p$.
Write $[P]=\{0,\ldots,P-1\}$. A dictionary is a deterministic
finite set of words. An observation has its sliding $P$-words in
a dictionary if $(C(S^v y))_{v\in[P]}$ belongs to that dictionary
for almost every $y$.

\begin{lem}[Recovery]\label{lem:cp}
Along some dyadic $P\to\infty$ there are observations $C_P$ in
the disk with sliding $P$-words in a dictionary of logarithmic
cardinality $o(m_P)$ such that
\begin{equation}\label{eq:cp}
 \E_{p\in\mathcal P}\int_{1\le t\le5}
        |C_P(D_p y)-\phi(p)M_0(y)|^2\,d\cM(y)=o(1).
\end{equation}
\end{lem}

\begin{proof}
We use the construction of V, Proposition 4, with the following
changes in Sections 3--7 of that proof. We give the changes at each
stage since the final dictionary bound concerns all primes at once.

\subsect{First dictionary, V, Theorem 7}
For a prescribed squared error, on the compact lower time interval
of V, (20) approximate $M_0$ by a disk-valued function $f$ of
a finite interval partition of time, a fixed finite residue, and
finitely many exterior coordinates $X_j$, $j\in J$. Take $f$
continuous in those coordinates on each cell. Such functions are
dense by compactness, regularity of the measure and projection to
the disk. The set $J$ can be enlarged to be nonempty. Use the same
common denominator, divisor family, weights $W,G$ and cap $B$
as in V, Section 3.1. The probability statements there are on
Haar residues and independent of the letters.

For $d\mid z+i$ the prediction in V, Section 3.2 becomes
\[
 f_{i,d}(y)=\phi(d) f(D_d^{-1}S^i y).
\]
It reads time $t/d$, the residue of $(z+i)/d$ and the letters
$\overline{\phi(d)}X_{i+dj}(y)$, $j\in J$. Quantize each sampled
$X_{i+dj}$ to a fixed finite net \emph{before} rotation. Uniform
continuity and isometry of all rotations give any prescribed
uniform error independently of $d,Q$. Use these discretized
predictions in the sampling of V, Proposition 9. Two terms at $i$
have independent sampling masks unless $dj=d'j'$ for some
$j,j'\in J$. With $k=|J|$, sampling probability $\theta$ and
divisor count at least $U$, the variance in squared modulus is at
most $k^2/(U\theta^k)$ by the same covariance bound. Project the
estimate to the closed disk. This cannot increase its distance to
the disk-valued mean. The mask and the table of divisors have the
same cost, with a fixed extra logarithmic cost per retained letter.
Thus V, (15) holds, decreasing the constant there if necessary.
The quantization error in the weighted root mean square is at most
a constant times the chosen mesh error by V, (14). Choose the
initial approximation and this error sufficiently small before
$Q\to\infty$. The comparison in V, Section 3.3 uses
\eqref{eq:equiv}, hence gives V, (16).

\subsect{Combining messages, V, Lemma 10 and Theorem 12}
Take disk-valued target and row entries, and squared moduli in
the conditional variance. With the notation of V, Lemma 10
the entropy minimization V, (22) is unchanged. For the conditional
mean estimate, two laws of a disk-valued variable have expectations
differing by at most twice their total variation distance. Hence
Pinsker still gives the bound $2I_b(A_d;A_{d'}\mid\mathcal G_\Gamma)$
for the expected squared conditional change at a row. The diagonal
variance bound is $4\beta$, and Cauchy--Schwarz on the off-diagonal
terms with the second factor conjugated gives $2\sqrt{2J}$, using
$J$ here as in V, (21). The conditional expectation lies in the disk.
This proves the same root mean square estimate V, (21).

Keep the bins and all divisibility weights of V, Section 5.
For a row with step $d$ the message from the previous level is
read after multiplication by $\phi(d)$, since at a hit
$S^v y=D_d S^i y_d$. By \eqref{eq:equiv} the target has exactly
the same rotation. The weighted input error V, (36) is therefore
unchanged. The next average over bins uses the bound four for
the squared error, still valid, and independence only between
disjoint sets of primes in the weights. The incidence and message
sizes are unchanged, since the phase is specified by the row.
This verifies the induction V, (32)--(37) with complex letters.
Its parameter estimates and the concatenation in V, Corollary 13
give V, (39)--(44).

\subsect{Fitting the rows, V, Theorem 14}
Use the same prefix $b$ and suffix $b'$ of bins. At a row of step
$e$ (a composite $d$ or a top prime $p$), $Y(v)=\phi(e)M_i(x_e)$
in the divided chart. Use the reading $\phi(e)a_i(x_e)$.
For each fixed $e$ the dictionary to fit is $\phi(e)\mathcal W_b$.
The concentration comparisons V, (51)--(53) are for squared pair
distances of dictionary words, which are identical under this
common rotation and belong to $[0,4]$. The first fit in V,
Section 6.4 minimizes the weighted squared distance on a composite
row to the supplied upper word. The second minimizes the squared
distance on a prime row to the fitted composite entries at
intersections. Both take place in the upper coordinates, so even
at intersections of differently rotated rows the same target $Y$
is used for comparison. Minimization, the triangle inequality and
V, (49)--(53) give V, (54)--(55).

For V, Section 6.5 the public data are unchanged. At a hypothetical
record the reconstructed entry for the prescribed residue $v\bmod p$
uses the known $\phi(p)$, independently of the actual top residue.
The pair distances are still in $[0,4]$, and the variance identity
for their unmarked average holds in $\C$. Thus the bounded
differences argument, including the union bound over records, has
the same bounds. The row average $C_b$ lies in the disk. Its
aligned word count is V, (46). Substitution of $D_p$ now gives
the error V, (45) with
$|C_b(D_p x)-\phi(p)M_0(x)|^2$ in place of
$|C_b(D_p x)+M_0(x)|^2$. The selection of one suffix for all
prefixes uses only the averaged squared error.

\subsect{Removing prefix weights, V, Section 7}
Use the prefix divisor $d$, auxiliary weights $U_{b,\mathbf r}$
and $R(z)=\E_{b,\mathbf r}U_{b,\mathbf r}(z)$ of that section.
After replacing the initial weight by the divisor prior and
substituting $D_d$, V, (56) becomes
\[
 \E_{p,b,d_0,\mathbf r}\int_{1\le t\le5}
 U_{b,\mathbf r}(z)\,
 |\overline{\phi(d)}C_b(D_d D_p x)-\phi(p)M_0(x)|^2
             \,d\cM(x)=o(1).
\]
Here the lost mass estimate again uses the bound four. Set
\[
 C_P(y)=\frac{\E_{b,d_0,\mathbf r}
    \overline{\phi(d)}U_{b,\mathbf r}(z(y)) C_b(D_d y)}
            {\max(1,R(z(y)))} .
\]
The auxiliary weights are invariant under multiplication by $p$.
Jensen gives \eqref{eq:cp}, with the additional missing weight
bounded in integral by $(\log5)\int(1-R)_+\,dz=o(1)$ by V, Lemma 11.
All rotations in this formula are fixed by the prefix choices.
No sampled top prime is needed to read the output. The count on
p.~29 of V uses only the prefix residues, the aligned words of
$C_b$ and their offsets, since $D_dS^v=S^{dv}D_d$. It therefore
still gives logarithmic dictionary size $o(P/\log P)=o(m_P)$.
\end{proof}

\subsection{The weighted local estimate}

\begin{lem}\label{lem:markedlaw}
For every fixed nilsequence complexity as in
Theorem~\ref{thm:localr}, as $P\to\infty$ through powers of two,
\begin{equation}\label{eq:lawW}
 \int_{2P\le t\le5P}\sup_w
  \left|\E_{v\in[P]}\nu_P(z+v)X_v w(v)\right|\,d\cM=o(1).
\end{equation}
\end{lem}

\begin{proof}
This is the weighted change of length in V, Sections 8--12
(Proposition 5). We verify its input, uniformity in time and
dilation operators.

For $B>0$, $s>0$ put
$I(B,s)=\{t:|\log_2(t/B)|\le s\}$.
On the law use aligned starts $z=0\bmod h$ and the cost convention
of V, Section 9. Thus on each such start the word of a test
$A$ at its $h$ consecutive shifts lies in the indicated multiple
of the closed convex hull of waves and zero. Put
\[
 \ip AD_W=\int W(z)A\overline D\,d\cM,\qquad
 b_W(B,h,s)=\sup_A\Re\ip{X_0}A_W
\]
where $A$ has cost one and support in $I(B,s)$.
Write $\ip AD$ for $W=1$. The equivalence up to bounded factors
of sliding and aligned maxima uses stationarity, with the
unweighted law of starts and $W$ retained at tested sites as in
V, p.~33.

First we need V, (58), that $b_1(B,h,s)=o(1)$ uniformly in $B$
for fixed $s$ and wave class, as $h\to\infty$.
At fixed $h$ the sliding maximum is continuous in the finite
disk word, being uniformly Lipschitz. For fixed $B$ pass from
the law to the defining sequence and cover the time window by
a bounded number of dyadic intervals, comparing harmonic and
ordinary means. For the required uniformity, if the bound failed
at $h_i\to\infty$, $B_i>0$, approximate the law separately at
each $i$ by a member $X_i$ arbitrarily far along the defining
subsequence. In particular impose $|\log B_i|\le\log\log X_i$
and $h_i\le 2^{-s-2}B_iX_i$. The proof of
Theorem~\ref{thm:localr} is valid on this diagonal. Indeed
$\log(B_iX_i)=\log X_i+O(\log\log X_i)$, all terminal
scales differ from $X_i$ by $\exp(O((\log\log X_i)^2))$,
and all primes extracted are still within \eqref{eq:dilation}.
The constants in \eqref{eq:twist} are those of the original
array. Thus the assumed lower bound contradicts
\eqref{eq:nil}. This gives V, (58) for every fixed wave class
used in the proof, including fixed successive enlargements.

For clarity use $H=P$ for the marked length and write
$W=\E_{r\in\mathcal P} K_r$, using $r$ here only as a prime index.
Suppose $b_W(B,H,1)\ge\delta$ with $\delta>0$ small and fixed.
Use V, Section 10, with $\ell=\lfloor(\log H)^{1/5}\rfloor$,
$H'=2^\ell H$, $B'=2^\ell B$, and two bands of indices $k,k-\ell$
with $(\log H)^{3/10}\le k\log 2\le(\log H)^{1/2}$.
The band at $j$ has primes in $[2^j,2^{j+\eta})$, $\eta=\delta^4$,
weights $\rho_{j,p}$ proportional to $1/p$, and
$\nu_j=\sum_p\rho_{j,p}K_p$. Its primes preserve $W$ under
multiplication. Set
\begin{align*}
 U_j C &=\sum_p\rho_{j,p}\overline{\phi(p)}C\circ D_p,
 & B_p&=\phi(p)K_p A\circ D_p^{-1},\\
 B^*&=\sum_p\rho_{k,p}B_p,& DA&=U_k A ,
\end{align*}
with the inverse used only on the indicated slice.
The estimate V, (59) belongs entirely to Haar residues and
wave nets. In V, Lemma 17 the Gram estimate still uses only
$|X_0|\le1$. The slice identity \eqref{eq:slice} and
$X_0\circ D_p=\phi(p)X_0$ give
\[
 \ip{X_0\nu_{k-\ell}}{U_k C}_W
  =\ip{X_0\nu_k\nu_{k-\ell}}C_W
  =\ip{X_0\nu_k}{U_{k-\ell}C}_W .
\]
Hence the same selection gives V, (60). Likewise V, (62)--(63)
become
\begin{align*}
 \ip A{U_k C}&=\ip{B^*}C,&
 \ip{B_p}{B_q}
    &=\phi(p)\overline{\phi(q)}\ip{A\circ D_q}{A\circ D_p}
                                      &&(p\ne q),\\
 \ip{X_0}{DA}_W&=\ip{X_0\nu_k}A_W,&
 \|DA\|_W^2&=\|DA\|_2^2+o(1).
\end{align*}
For the second identity substitute $D_{pq}$, and for the last
apply V, (59) to $|DA|^2$ at length $H/2^{k+1}$, using the product
class. The off-diagonal sum in the second identity is exactly
that of $\|DA\|_2^2$. As in V, (64), if $\Re\ip{X_0}A_W\ge\delta/2$
then $\|DA\|_2^2\ge\delta^2/54-o(1)$.

In V, Lemma 18 rotate each prime row by $\phi(p)$ in place of
the sign, after rounding the lower test. This changes neither
the label count nor the conditional residue argument of
V, (67)--(68). In the conditional product calculation the conjugate
row has the conjugate phase, yielding the off-diagonal identity just
checked. Thus V, (65)--(66) hold. V, Lemma 15 is a statement on
averages of complex waves on prime progressions and applies to
the rotated rows with the same cost. The resulting approximation
and V, (69) are unchanged.

At the longer length we have $b_W(B',H',3)=o(1)$ since
\[
 \ip{X_0}D_W
   = \E_{r\in\mathcal P}\phi(r)
                   \int X_0\overline{D\circ D_r}\,d\cM .
\]
Each restriction has cost at most two at length
$\lfloor H'/r\rfloor$, uniformly tending to infinity. Use V, (58)
at the divided time, taking absolute values before averaging.
This proves V, (70). The last norm decrement in V, Section 12
therefore applies. More explicitly, with $Z_*=\delta^{-100}$
and $C'$ the approximant of V, (69), the test $B_0=U_k C'$
has $\ip{X_0}{B_0}_W=o(1)$ by comparison with $U_{k-\ell}C'$.
Both $\Re\ip A{B_0}$ and the upper bound for $\|B_0\|_2^2$
are $\|DA\|_2^2+O(K^2 e^{-Z_*})+o(1)$ at current cost $K$,
by V, (65), (69), Jensen and $|B^*|\le K\nu_k$.
In particular the error in replacing $C$ by $C'$ against $B^*$
uses Cauchy--Schwarz in the measure $\nu_k\,d\cM$ on the upper
window. Its mass is bounded, and V, (69) controls the squared
error in this very measure. One cannot simply estimate
$\|B^*\|_2$ by a constant times $K$.
Subtracting $B_0$ preserves the positive pairing up to $o(1)$
and decreases the unweighted squared norm by at least
$\delta^2/100$. The $\lceil600\delta^{-2}\rceil$ steps start
with squared norm at most five, keep logarithmic cost
$O(\delta^{-2})$ and enlarge the support radius by $O(\delta^2)$.
Only finitely many fixed enlargements of the wave lists are needed,
so the common band selection is available as on p.~38 of V.
This contradiction proves $b_W(B,H,1)=o(1)$. The sliding comparison
with $B=3P$ implies \eqref{eq:lawW}.
\end{proof}

\subsection{Deleting the prime divisibility condition}

We recall the elementary deletion argument V, (8).
Let $D(p,v)$ be a bounded array, $|D|\le1$, chosen from a
deterministic list of logarithmic size $o(m_P)$, possibly specified
separately at each time. Then for Haar $z$
\begin{equation}\label{eq:delete}
 \E_z\max_D
 \left|\E_{p\in\mathcal P}\E_{v\in[P]}(K_p(z+v)-1)D(p,v)\right|=o(1).
\end{equation}
For fixed $D$ the inner averages over $v$ are independent centered
variables in $p$, of modulus at most three, since each prime can
hit at most one position. Apply Hoeffding to real and imaginary
parts and take a union bound at every fixed tolerance. This allows
the actual selection to use the whole sample.

On $2P\le t\le5P$ one has $1\le t/p\le5$ for all primes in
the band. By \eqref{eq:cp}, \eqref{eq:equiv}, \eqref{eq:slice}
and stationarity,
\[
 \int_{2P\le t\le5P}\E_{v\in[P]}\nu_P(z+v)
              |C_P(S^v y)-M_v(y)|^2\,d\cM(y)=o(1).
\]
Since $\E[X_v\mid\cA]=M_v$, conditional Jensen in
\eqref{eq:lawW} first gives that bound for $M_v$, the weights
and time being $\cA$-measurable. Use a countable dense list of
waves in the supremum. Cauchy--Schwarz and $\int\nu_P\,dz=1$
give the same bound for $C_P(S^v y)$. For each possible dictionary
word choose a wave attaining the unweighted supremum to within
$1/P$. Use the product of word and wave in \eqref{eq:delete},
identically at every prime. Its list has the same size bound.
We conclude that the unweighted nilsequence supremum has integral
$o(1)$. By the interval inverse theorem, for every fixed $s\ge2$,
\begin{equation}\label{eq:word}
 \int_{2P\le t\le5P}
 \big\|(C_P(S^v y))_{v\in[P]}\big\|_{U^s([P])}\,d\cM(y)=o(1)
\end{equation}
along the sequence of Lemma~\ref{lem:cp}. This is the disk-valued
version of V, Lemma 6.

\subsection{A second moment in the prime step}

\begin{proof}[Proof of Proposition~\ref{prop:analytic}]
Consider the limit integral of a mixed product with integer
indices $h_j$ as in \eqref{eq:moment}, against a time multiplier
$a(t)$ of modulus at most one supported on $[2,5/2]$ and a residue
character $\chi(z)=e(cz/d)$. By stationarity shift all indices
to have $h_1=0$, at the cost of a constant phase. Replace the
letters by $M_{h_j}$ by Lemma~\ref{lem:ext}. By
\eqref{eq:cp} replace each of these by
$\overline{\phi(p)}C_P(D_pS^{h_j}x)$ using the \emph{same} uniform
prime $p$ in all entries before averaging. Telescoping and
Cauchy--Schwarz give error $o(1)$. Substitution of $D_p$ yields
\begin{equation}\label{eq:up}
 \int_{2P\le t\le5P}\E_{p\in\mathcal P}
 \kappa(p) K_p(z) a(t/p)\chi(p^{-1}z)
       \prod_{j=1}^m\conj^{e_j}C_P(S^{p h_j}y)\,d\cM(y),
\end{equation}
where $\kappa(p)=\prod_j\conj^{e_j}(\overline{\phi(p)})$ and
$p^{-1}$ is taken modulo $d$ for large $P$.

Insert a simultaneous shift $S^v$ averaged over $v\in[P]$.
At fixed time the array multiplying $K_p(z+v)$ is determined by
$z\bmod d$ and the word of $C_P$ on an interval of length
$O_{\mathbf h}(P)$ containing every $v+p h_j$. A bounded number
of sliding dictionary words suffices, and $\kappa(p)$ is fixed
in advance. Hence \eqref{eq:delete} permits replacement of $K_p$
by one. Split the primes into unit classes modulo $d$ so the
character of $v$ is $e(\theta v)$ with $\theta$ fixed on each
class. The coefficient $\kappa(p)$ need not be a periodic
function of $p$.

For fixed $y$ put
\[
 A_y(p)=\E_{v\in[P]} e(\theta v)
             \prod_{j=1}^m\conj^{e_j} C_P(S^{v+p h_j}y).
\]
It suffices by Cauchy--Schwarz, discarding the class restriction
after squaring, to show
\begin{equation}\label{eq:second}
 \int_{2P\le t\le5P}\E_{p\in\mathcal P}|A_y(p)|^2\,d\cM(y)=o(1).
\end{equation}
For $m=1$ the linear twist is bounded by a constant times the
interval $U^2$ norm, so use \eqref{eq:word}. Suppose $m\ge2$.
Replace the prime mean by
$P^{-1}\sum_{P\le p<2P}\Lambda(p)|A_y(p)|^2$
with $o(1)$ error by the prime number theorem and the negligible
mass of higher powers. Here $p$ is an integer variable.
For fixed $w\ge2$ put
$\Lambda_w(n)=\prod_{\ell<w,\ \ell\ {\rm prime}}
 \big((1-\ell^{-1})^{-1}\ind_{\ell\nmid n}\big)$. We use \cite[Theorem 1.4]{TTprime}, in
the form V, (10),
\begin{equation}\label{eq:primeuniform}
 \lim_{w\to\infty}\limsup_{P\to\infty}
      \|\Lambda-\Lambda_w\|_{U^{2m}([P,2P))}=0.
\end{equation}
The passage from prefixes to this interval is by subtracting
the zero extensions in a common sufficiently large cyclic group.

To make this replacement, expand $|A_y(p)|^2$ in $v,v'$.
The other $2m$ forms are
$v+p h_j,\ v'+p h_j$. All are nonproportional to $p$.
Put the two starting cutoffs and linear phases on the two forms
with $h_1=0$. Work in a prime field of size between $CP$ and
$2CP$ with $C$ sufficiently large in terms of the shifts and $m$.
Use centered representatives, putting the other letters equal
to zero off their possible ranges. There is no wraparound on the
given boxes or in the supported cubes at order $2m$, and the
normalizations cost bounded factors. For each of the $2m$ other
forms choose a direction annihilating it in which $p$ increases
by one. Average over translations along that direction and apply
Cauchy--Schwarz to eliminate the invariant factor. Retaining
previous step variables and iterating gives a bound
$O_{\mathbf h}(\|\Lambda-\Lambda_w\|_{U^{2m}([P,2P))})$,
since the resulting increments at $p$ are independent uniform
variables. This argument uses no supremum bound on the distinguished
factor.

The remaining weight is nonnegative and $O_w(1)$, so it suffices
for fixed $w$ to bound the unweighted mean of $|A_y(p)|$ over
integer $p$. Insert a phase depending on $p$ to realize that mean.
This time distinguish the form $v$ and eliminate the $m$ other
forms $p$ and $v+p h_j$ for $j>1$. The same Cauchy--Schwarz
argument gives
\[
 \frac1P\sum_{P\le p<2P}|A_y(p)|
       \ll_{\mathbf h} \big\|(C_P(S^v y))_{v\in[P]}\big\|_{U^m([P])}.
\]
The character at $v$ cancels on the supported cubes as $m\ge2$,
even if it is not a character of the prime field. Integrate and
use \eqref{eq:word}, then send $w\to\infty$ in
\eqref{eq:primeuniform}. This proves \eqref{eq:second} and the
vanishing of the original integral.

Finally the time marginal may be rescaled by any fixed positive
constant. The proof applies to the rescaled law, since one can
replace the reference $X$ by a fixed multiple and decrease
$c,\gamma$ slightly in \eqref{eq:dilation}--\eqref{eq:twist}.
Cover compact time intervals by finitely many such multiples of
$[2,5/2]$, using a disjoint partition for the multipliers.
Finite Fourier expansion gives all residue tests. Multiplication by
$t$ recovers ordinary normalization on a compact time interval,
and a segment adjacent to zero can be discarded at arbitrarily
small normalized cost. This proves \eqref{eq:moment} on every
subsequence, as required.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) was used for mathematical exploration,
development and writing of the proofs, source checks, internal
review and preparation of the files. The extension to complex arrays
in Proposition~\ref{prop:analytic}, in particular
Lemma~\ref{lem:terminal}, is a proposed argument.
The Lean developments on Chowla correlations do not verify
this extension. No independent human review is claimed.

\end{document}